\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem,booktabs,array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[nottoc,notlof,notlot]{tocbibind}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\definecolor{ink}{HTML}{183F60}
\newcommand{\step}[1]{\textcolor{ink}{\textbf{#1.}}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\A}{\mathcal A}
\newcommand{\PP}{\mathbb P}
\newcommand{\C}{\mathbb C}
\newcommand{\Normal}{\mathsf N}
\newcommand{\TV}{\mathsf{TV}}
\newcommand{\HH}{\mathsf H}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\poly}{poly}
\newcommand{\dd}{\mathrm d}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\newcommand{\Fn}[1]{\|#1\|_{\rm F}}
\newcommand{\opn}[1]{\|#1\|_{\rm op}}
\newcommand{\coefn}[1]{\|#1\|_{\rm coef}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\eps}{\varepsilon}
\newcommand{\M}{\mathcal M}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cM}{\mathcal M}
\newcommand{\bM}{\overline{\mathcal M}}
\newcommand{\Hcap}{H_{\rm cap}}
\newcommand{\Nrep}{N_{\rm rep}}
\newcommand{\Dmax}{D_{\max}}
\newcommand{\Vg}{\mathcal V_g}

\allowdisplaybreaks
\numberwithin{equation}{section}
\renewcommand{\le}{\leqslant}
\renewcommand{\leq}{\leqslant}
\renewcommand{\ge}{\geqslant}

\definecolor{algframe}{RGB}{30,55,95}
\definecolor{algback}{RGB}{247,249,252}
\definecolor{algcomment}{RGB}{105,115,130}

\usepackage[most]{tcolorbox}
\newenvironment{boxedalg}[1]
  {\par\addvspace{6pt}%
   \begin{tcolorbox}[enhanced jigsaw,breakable,colback=white,colframe=black,
                     boxrule=0.5pt,sharp corners,left=6pt,right=6pt,top=5pt,bottom=5pt]%
   \refstepcounter{theorem}\noindent\textbf{Algorithm~\thetheorem} (#1).\par\smallskip}
  {\end{tcolorbox}\par\addvspace{6pt}}

\definecolor{colA}{HTML}{EAF0F8}\definecolor{colAd}{HTML}{2F5597}
\definecolor{colB}{HTML}{FCF1E4}\definecolor{colBd}{HTML}{B3641E}
\definecolor{colC}{HTML}{EAF4EC}\definecolor{colCd}{HTML}{2E7D32}
\definecolor{gone}{HTML}{3B6FB6}\definecolor{gtwo}{HTML}{C8423B}
\newtcolorbox{layerbox}[2]{enhanced,colback=#1,colframe=#2!55,boxrule=0.5pt,
  arc=1.5pt,left=7pt,right=7pt,top=5pt,bottom=5pt,before skip=10pt,after skip=10pt}
\newtcolorbox{goalbox}[1][black!45]{enhanced,breakable,colback=white,colframe=#1,
  boxrule=0pt,leftrule=2.2pt,arc=0pt,outer arc=0pt,left=9pt,right=4pt,top=3pt,
  bottom=3pt,before skip=8pt,after skip=8pt}

\makeatletter
\renewcommand{\paragraph}{%
  \@startsection{paragraph}{4}%
  {\z@}{1.25ex \@plus 1ex \@minus .2ex}{-1em}%
  {\normalfont\normalsize\bfseries}%
}
\makeatother

\usepackage{times}

\mathtoolsset{showonlyrefs}

\title{Optimal Density Estimation of arbitrary Gaussian Mixtures}
\author{
Sitan Chen\\ Harvard University\\ \textcolor{blue}{\texttt{sitan.chen@seas.harvard.edu}}
\and
Alkis Kalavasis\\ Harvard University\\ 
\textcolor{blue}{
\texttt{alvertos\_kalavasis@seas.harvard.edu}}
}
\date{\today}

\begin{document}
\pagenumbering{roman}
\maketitle

\thispagestyle{empty}

\begin{abstract}
We give an algorithm for density estimation of an arbitrary mixture of $k$ Gaussian components in $d$ dimensions with unknown means and covariances, without any separation
assumptions on the underlying mixture components, that runs in time $(dk)^{O(k)}/\eps^2$ and outputs a density evaluator with total variation distance $\eps$. The runtime matches the known statistical query lower bounds for the problem and has no dependence on the condition numbers of the covariance matrices or the minimum weight of the components.

\paragraph{AI Disclosure.}
The algorithm in this paper was obtained after interactions of the authors with GPT Astra 6.3, using as a starting point our companion paper~\cite{chenkalavasis2026psd} on PSD density fitting for Gaussian mixtures. The authors then simplified various arguments in the analysis and prepared the manuscript (with the assistance of GPT and Claude). 

\end{abstract}

\thispagestyle{empty}

\pagenumbering{arabic}

\section{Introduction}
\label{sec:intro}

Learning mixture models has been a fundamental problem in statistics and theoretical computer science (TCS). The algorithmic goal is to take a sample from a high-dimensional mixture and construct a density that fits the target mixture. This problem dates back to the seminal work of Pearson for estimating single-dimensional Gaussian mixture models (GMMs)~\cite{pearson1894contributions}. From a TCS standpoint, Dasgupta~\cite{dasgupta1999learning} initiated the study of high-dimensional Gaussian mixtures and this question has spurred a long line of works and techniques in learning theory ~(e.g., \cite{kalai2010efficiently,moitra2010settling,belkin2010polynomial,bakshi2022robustly,hopkins2018mixture,kothari_better_2017,vempala2002spectral,kannan2005spectral,achlioptas2005spectral}). A Gaussian mixture model is a probability distribution in $d$ dimensions of the form
\begin{equation}\label{eq:mixture}
    \cM=\sum_{i=1}^k\lambda_iG_i\,,\qquad G_i\triangleq\Normal(\mu_i,Q_i)\,,\qquad\lambda_i>0\,,\qquad\sum_{i=1}^k\lambda_i=1\,.
\end{equation}
The number of components is $k$, the weights of the mixture are $\lambda_1,\dots,\lambda_k$, and $(\mu_i,Q_i)_{i\in[k]}$ are the means and covariances of the components. Throughout, we only assume that every covariance is non-singular, $Q_i\succ0$. In particular, we make no assumption on the separation of the components, on the spectra of the covariances, on the norms of the means, or on the minimum weight.

We are interested in the algorithmic task of density estimation, defined as follows \cite{kearns1994learnability}:
\begin{definition}
[Density Evaluation]
Let $\mathcal P$ be a class of densities on $\R^d$. An algorithm $\mathcal A$ is a density evaluator for $\mathcal P$ if for any $\eps,\delta \in (0,1)$ and $p^\star \in \mathcal P$, the algorithm uses $n$ i.i.d. samples from $p^\star$ and computes an evaluator $\widehat p : \R^d \to [0,\infty)$ such that $\int \widehat p(x) d x = 1$ and $\mathrm{TV}(\widehat p, p^\star) \leq \eps$ with  probability at least $1-\delta$ over the training set and the internal randomness of $\mathcal A$.
\end{definition}
We are interested in the sample complexity $n$ of density estimation for the class of Gaussian mixture model as well as the runtime of the algorithm $\mathcal A$ (which corresponds to the time both in terms of training as well as inference). Our main result is as follows:

\begin{theorem}[Main result]\label{thm:main}
Let $d,k \in \mathbb N$ and $\eps \in (0,1)$.
There is an algorithm that uses
$
n\le (Cdk)^{O(k)}\varepsilon^{-2}
$
i.i.d. samples from the mixture $\mathcal M$ and computes a density $\widehat{\mathcal M}$
with $\mathrm{TV}(\mathcal M,\widehat{ \mathcal M}) \le \varepsilon$ with probability 0.9. The runtime of the algorithm is at most
\[ (Cdk)^{O(k)}\varepsilon^{-2}\log(1/\varepsilon)
\]
where $C$ is an absolute constant.
\end{theorem}

This algorithm builds on the reduction of our companion paper \cite{chenkalavasis2026psd} and on a new routine for computing a short list of  Gaussian densities that coarsely estimate the true components. The end-to-end proof appears in Section \ref{app:full-proof}. Some remarks are in order:
\begin{enumerate}
    \item We note that our algorithm has no dependence on the minimum weight of the mixture components (e.g., as in \cite{chenkalavasis2026psd}) or any dependence on spectral properties (or the maximum norm of the means) (e.g., as in \cite{chen2024learning}). .

    \item The algorithm uses in the second phase the PSD density fitting tool from \cite{chenkalavasis2026psd} and hence also leads to an algorithm for learning to sample arbitrary GMMs (see \cite{chenkalavasis2026psd} for a more detailed discussion). We also find it particularly interesting that the algorithm does not make use of any tools relying on sum-of-squares, a technique that has provided foundational results in this line of work (the approach of \cite{chenkalavasis2026psd} employed SoS to obtain the list of references).

    \item The runtime of our algorithm matches the known statistical query (SQ) lower bounds \cite{diakonikolas2017statistical}.
    In particular, the exponent of $d$ matches, up to a constant factor, the $d^{\Omega(k)}$ statistical query lower bound of~\cite{diakonikolas2017statistical}. To this end, our algorithm gets the optimal running time among SQ algorithms for the problems of density evaluation and learning to sample GMMs. (We mention that SQ lower bounds for density estimation automatically transfer to learning to sample \cite{chewi2025ddpm}.)
\end{enumerate}

\subsection{The main new tool}
The new tool of this paper is an algorithm that finds a short list of Gaussians, which we call \emph{references}, that coarsely approximate the components of the target $\cM$. Such a list is the starting point of the PSD density fitting approach of our companion paper~\cite{chenkalavasis2026psd}. There, each reference $h$ in the list is ''corrected'' by a low-degree polynomial: if a component $G_i$ is close to $h$, then the square root $\sqrt{G_i/h}$ of the density ratio is well approximated in $L^2(h)$ by a low-degree polynomial, and the search for these polynomials can be cast as a convex program over positive semidefinite (PSD) matrices. This is because if $P_D$ is the aforementioned low-degree polynomial, then $G_i \approx h \cdot P_D^2$ (and $P_D^2 = \phi^\top A \phi$, where $\phi$ are Hermite features of order at most $D$ and $A = cc^\top$ encodes the coefficients we are looking for). The closer the references are to the components, the lower the degree $D$ of the required correction. Hence, if the list contains references $h_1,...,h_J$, we can set up the search of the matrices $A_1,...,A_J$ by fitting a density of the form $r_{(A_1,...,A_J)}(x) = \sum_{j=1}^J h_j(x) \cdot \phi_j(x)^\top A_j \phi_j(x)$ with the constraints that $A_j \succeq 0$ and $\sum_{j=1}^J \mathrm{tr}(A_j) =1$ (note that this problem is convex on $A_1,...,A_J$).

The key question is therefore how one finds such a short list of crude estimates. In~\cite{chenkalavasis2026psd}, we used tools from list-decodable learning \cite{kothari_better_2017,ivkov2022list} to get such a list. In this work, we follow a completely different approach, which refines the method of moments of Moitra and Valiant~\cite{moitra2010settling} and ultimately leads to density estimation with the optimal dependence on the accuracy parameter.

We measure the quality of a reference by the Hellinger distance $\HH$ (see Section~\ref{sec:prelims} for a definition). We begin by stating our first main result, which concerns a single weight threshold (i.e., it deals with components whose weight $\lambda_i$ is above a certain input threshold $w)$.

\begin{theorem}[Coarse references at one weight threshold]\label{thm:single}
    There are absolute constants $C,C_*>0$ such that the following holds. Let $\cM$ be as in Eq.~\eqref{eq:mixture} with $Q_i\succ0$, and let $0<w\le1$, $B\ge C_*dk$ and $0<\xi<1/2$. There is an algorithm that takes as input $d$, $k$, $w$, $B$ and
\begin{equation}\label{eq:batch}
        n\ge C\bigl(d^2+\log(1/\xi)\bigr)\,w^{-2}B^{6120k}
    \end{equation}
    i.i.d.\ samples from $\cM$, draws at most $\tilde{O}(\poly(B)/w)$ additional samples from $\cM$, and returns a list $\mathcal H$ of at most $k$ non-singular Gaussians. With probability at least $1-\xi-Cw^2B^{-7}$, the list satisfies:
    \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
        \item \textbf{Coverage}: for every $i$ with $\lambda_i\ge w$, there is some $h\in\mathcal H$ that satisfies $\HH(G_i,h)\le B^{-5}$;
        \item \textbf{Soundness}: for every $h\in\mathcal H$, there is some $i\in[k]$ that satisfies $\HH(G_i,h)\le B^{-5}$.
    \end{enumerate}
    The runtime of the algorithm is at most
    \begin{equation}
        \widetilde{O}((Cdk)^{O(k)}(n + B^{12}/w))\,.
    \end{equation}
\end{theorem}

Let us explain the guarantees. Coverage says that every component of weight at least $w$ is close to some reference, while components of smaller weight may be missed entirely. Soundness says that every reference is close to some component, so that the list contains no spurious references. Both guarantees are \emph{relative}: Hellinger distance is invariant under invertible affine maps, so by Lemma~\ref{lem:geometry}, $\HH(G_i,h)\le B^{-5}$ for 
$G_i = \Normal(\mu_i, Q_i)$ and reference
$h=\Normal(\nu,S)$ means that
\begin{equation}
    \norm{S^{-1/2}(\mu_i-\nu)}+\Fn{S^{-1/2}Q_iS^{-1/2}-I}\le CB^{-5}\,.
\end{equation}
In other words, after whitening the reference, the component is close to the standard Gaussian. This is exactly the form of guarantee used in~\cite{chenkalavasis2026psd}, where the analogous relative errors were only bounded by $\poly(1/\lambda_{\min})$. Since $B\ge C_*dk$, every reference is accurate to within $(C_*dk)^{-5}$, and larger values of $B$ give more accurate references at a cost of $B^{O(k)}$.

The above result focuses on a fixed weight threshold $w$. However, since we care about estimating the density of the mixture, the error of each component is discounted by its weight and hence, we would like to follow the rule-of-thumb that light components only need coarse references,
while heavy components need more accurate one. The reason for this will be explained after the statement of the result.

\begin{theorem}[Weight-adaptive coarse references]\label{thm:adaptive}
    There is an absolute constant $C_*>0$ such that the following holds. Let $\cM$ be as in Eq.~\eqref{eq:mixture} with $Q_i\succ0$, and let $0<\tau\le1/k$, $L\ge10^4k$ and $B_0\ge C_*dk$. There is an algorithm that, given $d$, $k$, $\tau$, $L$, $B_0$ and sample access to $\cM$, returns a list $\mathcal H$ of at most $k$ non-singular Gaussians. With probability at least $0.97$, the list satisfies:
    \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
        \item \textbf{Soundness}: for every $h\in\mathcal H$, there is some $i\in[k]$ that satisfies $\HH(G_i,h)\le B_0^{-5}$;
        \item \textbf{Weight-adaptive coverage}: $\mathcal H\ne\emptyset$, and every $i$ with $\lambda_i\ge\tau$ satisfies
        \begin{equation}\label{eq:adaptive}
            \min_{h\in\mathcal H}\HH(G_i,h)\le3B_0^{-5}\Bigl(\frac{2\tau}{\lambda_i}\Bigr)^{5/L}\,.
        \end{equation}
    \end{enumerate}
    The algorithm uses at most $\tau^{-2}B_0^{O(k)}$ samples and $B_0^{O(k)}\tau^{-2}\log(2/\tau)$ operations.
\end{theorem}

The guarantee~\eqref{eq:adaptive} improves as the weight grows: a component of weight $\lambda_i$ is approximated to within the base accuracy $3B_0^{-5}$ times $(2\tau/\lambda_i)^{5/L}$. Since $L\ge10^4k$, this improvement is slow, but it suffices for density estimation, and it comes at no extra cost: the total number of samples is dominated by the lightest weight threshold $\tau$. A few remarks are in order:
\begin{itemize}
    \item There is no dependence on the minimum weight. Components of weight below $w$ (respectively $\tau$) are allowed, and are simply not required to be covered.  Also, there is no dependence on the spectra of the covariance matrices, nor on the norms of the means.
    \item The list has at most $k$ elements, and none of them is ''spurious''. In particular, the list can be used as the input of~\cite{chenkalavasis2026psd} without any enumeration over assignments of components to references.

    \item The adaptive error guarantee of the above Theorem is a key reason that leads to an improvement in the dependence of $\eps$, compared to the companion paper \cite{chenkalavasis2026psd}, as we discuss below.
\end{itemize}

\paragraph{Towards the proof of Theorem \ref{thm:main}}
Theorem~\ref{thm:adaptive} is tailored to the PSD density fitting of~\cite{chenkalavasis2026psd}. For a list $\mathcal H=(h_1,\dots,h_J)$ of non-singular Gaussians, let us write
    \begin{equation}
        \rho_i\triangleq\min_{j\in[J]}\HH(G_i,h_j)\,,\qquad
        \mathcal E_L(\mathcal H)\triangleq\sum_{i=1}^k\lambda_i\min\bigl\{1,(C_0\rho_i)^L\bigr\}\,,
    \end{equation}
    where $C_0$ is a sufficiently large absolute constant. The term $\min\{1,(C_0\rho_i)^L\}$ is the error of the best degree-$O(L)$ correction of the closest reference to $G_i$ that~\cite{chenkalavasis2026psd} can guarantee. 
    This follows from the fact that
    \[
    \inf_{P \neq 0, \mathrm{deg}(P) \leq 2L-1} \mathrm{TV}\left(G_i, \frac{h_i P^2}{\E_{h_i}[P^2]}\right) \leq 
    \min\{1, (C_0 \rho_i)^L\}\,.
    \]
    where the infimum runs over all low-degree polynomials; this is based on the structural result of \cite{chenkalavasis2026psd} that guarantees the existence of a polynomial of degree at most $2L-1$ with 
    \[
    \E_{h_i}[(P- \sqrt{G_i/h_i})^2] \leq (C_0 \rho_i)^{2L}\,.
    \]
    Hence, the error decays geometrically in $L$ as soon as $\rho_i<1/C_0$. 
    
    A key observation underlying our approach is that the polynomial
approximation guarantee of~\cite{chenkalavasis2026psd} admits a
trade-off between the degree of the polynomial correction and the
accuracy of the reference Gaussian. Specifically, a reference at
Hellinger distance $\rho$ admits a degree-$O(L)$ correction with
approximation error at most $(C\rho)^L$. Starting from a
constant-accuracy reference, achieving error $\varepsilon$ via
this guarantee requires taking $L=O(\log(1/\varepsilon))$,
introducing a dependence on $\log(1/\varepsilon)$ in the
exponent of the running time.

Hence, the crucial aspect of Theorem \ref{thm:adaptive} is that \emph{each component contributes this error in proportion to its weight}, so that a component without any good reference costs at most its weight $\lambda_i$. If $B_0^5\ge6C_0$, Theorem~\ref{thm:adaptive} gives, for every $i$ with $\lambda_i\ge\tau$,
    \begin{equation}
        \lambda_i(C_0\rho_i)^L\le\lambda_i\bigl(3C_0B_0^{-5}\bigr)^L\Bigl(\frac{2\tau}{\lambda_i}\Bigr)^5\le32\cdot2^{-L}\tau\le\tau\,,
    \end{equation}
    while the components of weight below $\tau$ contribute at most $k\tau$ in total. Hence $\mathcal E_L(\mathcal H)\le2k\tau$. In~\cite{chenkalavasis2026psd}, a list with $J\le k$ and $\mathcal E_L(\mathcal H)\le\eta$ is turned into a density within total variation distance $O(r\eta)$ of $\cM$ using $(CdkL)^{O(L)}\eta^{-2}$ samples, where $r\le(CdkL)^{O(L)}$ is the number of real parameters of the PSD program. Taking $L=10^4k$ and $\tau=\varepsilon B_0^{-20L}$ therefore gives density estimation within total variation distance $\varepsilon$ using $(Cdk)^{O(k)}\varepsilon^{-2}$ samples and $(Cdk)^{O(k)}\varepsilon^{-2}\log(2/\varepsilon)$ operations, for an arbitrary mixture. The complete argument appears in Section \ref{app:full-proof}.

\paragraph{Comparison with prior work.}
Previously,~\cite{chenkalavasis2026psd} obtained a list of references using tools from the list-decodable learning line of works. The list-decodable covariance estimation of~\cite{ivkov2022list} has a  running time that depends on the minimum weight $\lambda_{\min}$ of the mixture: the relative parameter errors are at most $\poly(1/\lambda_{\min})$, and the running time is $d^{\poly(1/\lambda_{\min})}$. In contrast, Theorem~\ref{thm:single} with $B=C_*dk$ returns at most $k$ references with relative errors $O((dk)^{-5})$ in time $(Cdk)^{O(k)}w^{-2}\log(2/w)$, and it has no dependence on the minimum weight beyond the threshold $w$. Our approach is inspired by the foundational works of Kalai, Moitra, and Valiant~\cite{kalai2010efficiently} and Moitra and Valiant \cite{moitra2010settling}, who learn the parameters of a mixture by fitting univariate mixtures to projections in nearby directions and matching the fitted components across directions.

For context, the sample complexity of estimating the density of $k$ Gaussians in $d$ dimensions was settled by~\cite{ashtiani2018nearly}, which showed that $\widetilde\Theta(kd^2/\varepsilon^2)$ samples are both necessary and sufficient. The computational complexity of the problem is less well understood. When $k$ is constant, the breakthrough results of~\cite{kalai2010efficiently,moitra2010settling,belkin2010polynomial} provided polynomial-time algorithms, and the state of the art for general $k$ was the $(d/\varepsilon)^k(1/\varepsilon)^{k^{k^2}}$-time algorithm of~\cite{bakshi2022robustly}, which has a doubly exponential dependence on $k$. On the other hand,~\cite{diakonikolas2017statistical} showed that any statistical query algorithm for density estimation requires $d^{\Omega(k)}$ queries to an oracle of precision $d^{-O(k)}$, and~\cite{bruna2021continuous,gupte2022continuous} proved cryptographic hardness based on lattice problems.

\section{Preliminaries}
\label{sec:prelims}

\subsection{Notation}

\paragraph{Mixtures and references.}
We write $\cM=\sum_{i=1}^k\lambda_iG_i$ with $G_i=\Normal(\mu_i,Q_i)$ as in Eq.~\eqref{eq:mixture}, with $\lambda_i>0$ and $Q_i\succ0$. A \emph{reference} is a nonsingular Gaussian $h=\Normal(\nu,S)$, $S\succ0$. Let $\Sym_d$ denote the space of real symmetric $d\times d$ matrices. For $m,m'\in\R^d$ and $S,S'\in\Sym_d$, we use the parameter distance
\begin{equation}
    D\bigl((m,S),(m',S')\bigr)\triangleq\norm{m-m'}+\Fn{S-S'}\,,
\end{equation}
also for indefinite estimates $S$. For a finite set $\mathcal C$ of pairs, $D(z,\mathcal C)\triangleq\min_{z'\in\mathcal C}D(z,z')$.

\paragraph{Divergences and norms.}
For probability measures $\mathsf P,\mathsf Q$ with densities $p,q$ relative to a common dominating measure, $\TV(\mathsf P,\mathsf Q)\triangleq\frac12\int\abs{p-q}$ and
\begin{equation}
    \HH^2(\mathsf P,\mathsf Q)\triangleq\int\bigl(\sqrt p-\sqrt q\bigr)^2\,.
\end{equation}
We use $\TV\le\HH\le\sqrt{2\TV}$, and the fact that $\int\sqrt{pq}$ equals $1-\HH^2/2$. Hellinger distance is invariant under applying the same invertible affine map to both measures. $\norm{\cdot}$, $\Fn{\cdot}$ and $\opn{\cdot}$ denote the Euclidean, Frobenius and operator norms.



\subsection{Local Gaussian geometry}

We first record the relation between Hellinger distance and the parameter error in coordinates whitening a reference, using $\TV\le\HH\le\sqrt{2\TV}$.

\begin{lemma}[Local Gaussian geometry \cite{devroye2018total,arbas2023polynomial}]\label{lem:geometry}
    For $m\in\R^d$ and $S\succ0$, whenever either side is sufficiently small,
    \begin{equation}\label{eq:geometry}
        \HH\bigl(\Normal(m,S),\Normal(0,I)\bigr)\asymp\norm{m}+\Fn{S-I}\,.
    \end{equation}
\end{lemma}

\section{Technical overview}
\label{sec:overview}

In this section we present the main technical ingredients behind the proofs of Theorems~\ref{thm:single} and~\ref{thm:adaptive}. We will first give a high-level overview of our algorithm. Let $\mathcal M$ be the target Gaussian mixture model. During our algorithm, we use two types of data:
\begin{enumerate}
    \item The ''shared'' dataset $\mathcal X = \{x_1,...,x_n\}$ which will be used to estimate some particular moments. Here, $n = (dk)^{O(k)}/w^2$, where $w$ is some weight threshold.

    \item The ''pilot'' dataset that is much smaller (of size $N = \poly(d,k)/w$), which will be re-drawn in any ''recursive'' call of our algorithm. 
\end{enumerate}

\subsection{Challenges and structure of the algorithm}
\label{sec:overview-structure}
The algorithm that constructs the list has four layers, which are shown in Figure~\ref{fig:structure}. 
The general strategy in order to get a list of reference Gaussians is inspired by \cite{kalai2010efficiently,moitra2010settling}: we will use 1D projections in some particular directions; in each projection, the GMM becomes an 1D GMM which we can fit using the first $4k-2$ moments. The next challenge is how to combine the 1D fitted values to extract the high-dimensional values. To this end, we have to find an one-dimensional statistic that allows us to order the parameters and so that the ordering is preserved over different projections (e.g., \cite{kalai2010efficiently,moitra2010settling,hardt2015tight,wu2020optimal}). This leads to the first standard challenge: 
\smallskip

\noindent \textbf{Components can be arbitrarily close and difficult to match across projections.} Approximate moments (even in different projections) do not pin down the individual components of a mixture when some of them are close (see Figure \ref{fig:matching}). We therefore never identify individual fitted components, and instead we have to couple the fits in different directions using a carefully chosen scalar statistic (that we  will explain in more detail later but is inspired by prior works such as \cite{kalai2010efficiently,moitra2010settling,wu2020optimal}). This statistic will allow us to order the different parameters in a way that the ordering is preserved along different projections and so we can combine the one-dimensional estimates to extract high-dimensional parameters. Our approach for handling this is the routine \textsc{CrudeList} (Algorithm~\ref{alg:crude}, Proposition~\ref{prop:crude}). This is the key subroutine that  uses approximate moments of a (re-weighted mixture by a Gaussian window) mixture in order to construct a short list of estimates with additive guarantees. 

\providecolor{gone}{HTML}{3B6FB6}
\providecolor{gtwo}{HTML}{C8423B}
\providecolor{gthree}{HTML}{7B4BA0}
\providecolor{fitc}{HTML}{2E8B57}
\begin{figure}[tbp]
\centering

\caption{Close components are hard to match across projections. (a)~A
Gaussian mixture $\sum_{i=1}^3\lambda_i\Normal(\mu_i,\Sigma_i)$ in $\R^2$ with
weights $\lambda=(0.40,\,0.32,\,0.28)$, where $G_1$ and $G_2$ are close
(ellipses are $2\sigma$ level sets), and two directions $v=e_1$ and
$v'\perp\mu_2-\mu_1$. (b)~The projection onto a unit vector $u$ is the 1-D
mixture $\sum_i\lambda_i\Normal(u^\top\mu_i,\,u^\top\Sigma_iu)$ (green); dashed
curves show its components, colored as in~(a). 
Onto $v$, the close components $G_1$ and $G_2$ are slightly shifted and merge
into one wide, flat-topped bump.
Onto $v'$, they project to the same mean with nearly equal variances, so the
projection is almost indistinguishable from a mixture with a single component
of weight $0.72$ there.}
\label{fig:matching}
\end{figure}

It is useful to note that the algorithm does not use the moments of the target GMM but of a GMM rescaled using a Gaussian window. This is due to the following challenge:

\smallskip

\noindent \textbf{Irrelevant components can have large moments.} During some stage of the algorithm, some components of the mixture will be of interest, while other components may be irrelevant. The problem is that a component with a large mean or ill-conditioned covariance can dominate every moment of the mixture, even though it is irrelevant at a given stage. We therefore never work with the moments of $\cM$, but with the moments of $\cM$ multiplied by a Gaussian window (performing the ''moment inversion'' on the ''windowed moments'', we can later remove the window effect from the parameters). We refer to Figure~\ref{fig:window-moments} for an illustration of this phenomenon.
Gaussian windows in GMM are a classical tool for ''localization'' that goes back to \cite{brubaker2008isotropic} and more recently e.g., used in \cite{liu2022robust,diakonikolas2026quasi}.
Hence, to make moment estimation possible, we work with
\[
M_j(v) = \E_{X \sim \mathcal M}[~\underbrace{e^{-\|X\|^2/(2R^2)}}_{\mathrm{Gaussian~window}} \cdot  (v^\top X)^j]
\]
for $j \leq 4k-2$. These quantities are uniformly bounded and hence can be estimated using uniform convergence (using the ''shared'' sample). 

However, we are still not done. Since we ultimately do not want additive guarantees in the parameters but instead relative guarantees (i.e., closeness in Hellinger distance), our goal is to apply some particular invertible affine transformations $T$ in order to 
make the component of interest well-scaled. To put it differently, while we know that we have to apply the Gaussian window, since the target mixture is unknown, we need to position it using data.  
To this end, we actually deal with moments
computed in the following  space transformed by $T$:
 \[
M_j(T,v) = \E_{X \sim \mathcal M}[\underbrace{e^{-\|T(X)\|^2/(2R^2)}}_{\mathrm{Gaussian~window}} \cdot (v^\top T(X))^j]
\]
for $j \leq 4k-2$. 

\providecolor{gone}{HTML}{3B6FB6}
\providecolor{gfar}{HTML}{D9822B}
\begin{figure}[!ht]
\centering

\caption{On a one-dimensional mixture
$p=0.7\,\Normal(0.3,\,0.36)+0.3\,\Normal(20,\,1)$, where
$G_1$ is the component of interest and $G_2$ is far from the origin.
(a)--(b)~Although $G_2$ is just a bump in the density, its contribution
$\lambda_2\E X_2^j$ to the $j$th moment exceeds that of $G_1$ by a factor
$2\cdot10^{7}$ at $j=6$. Empirical moments then fluctuate on the scale of $G_2$
and carry almost no information about $G_1$. (c)--(d)~Multiplying the density
by the window $\mathcal B$ with $R=2.5$ (dashed in~(a)) gives again a Gaussian
mixture (Lemma~\ref{lem:window}): $\bar G_1=0.68\,\Normal(0.28,\,0.34)$
is almost unchanged, while $\bar G_2$ keeps a mass of only $3\cdot10^{-13}$. The
windowed moments are now carried by $G_1$ and can be estimated accurately. In
the algorithm, the window acts in $\R^d$ after the change of coordinates, and
the moments are taken along directions $v$.}
\label{fig:window-moments}
\end{figure}

While the Gaussian window idea seems to resolve the moment estimation problem for arbitrary GMMs, we still do not have a way to convert additive to relative errors.

\smallskip

\noindent \textbf{Components can have arbitrarily different scales.} An estimate with a fixed additive error carries no information about a component whose covariance is much smaller than this error, as already pointed out by \cite{moitra2010settling}. We need guarantees relative to the scale of each component. This is the main guarantee of Theorem \ref{thm:single} which provides guarantees in relative error (via Hellinger distance). In terms of algorithmic ideas, the main challenge is to use samples from $\mathcal M$ to compute transformations $T$ in an adaptive way that make the components well-scaled.
This step is heavily inspired by the elegant algorithm of \cite{brubaker2008isotropic} (see Algorithm 1 in \cite{brubaker2008isotropic}) and the follow-up recursive hierarchical clustering algorithm by \cite{moitra2010settling}. At a high level, our strategy (whose variants are appearing in multiple works \cite{brubaker2008isotropic,moitra2010settling,bakshi2022robustly,ivkov2022list}) is to keep a tree of regions $\mathcal R \subseteq \R^d$ and at each node of the tree:
\begin{enumerate}
    \item Use samples (drawn from $\mathcal M$) that fall into $\mathcal R$ to compute an affine transformation that makes the distribution approximately isotropic.
    \item Obtain additive estimates of the component parameters (e.g., using windowed moments).
    \item Detect components with very small covariance eigenvalues. The parameters without small eigenvalues (relative to our estimation quality) can be put in the list.
    \item Use corresponding eigenvectors witnessing the small eigenvalues to reshape the region $\mathcal R$ creating new children in the tree.
    \item Repeat on the new nodes with refined (smaller) regions that allow us to ''zoom'' in the components of interest.
\end{enumerate}

 This is roughly what our algorithm 
\textsc{Coarse References} (Algorithm~\ref{alg:tree}) is doing as well in order to convert additive parameter
    estimates into relative ones, for a fixed weight threshold
    $w$ and precision parameter $B$.. This is the algorithm behind Theorem~\ref{thm:single}. There are many technical challenges one has to resolve in order to argue about the correctness of the tree search method: (i) Why does the iterative algorithm never lose a ''heavy'' Gaussian component? (ii) Why does the tree never become too wide? (iii) Why does the recursion eventually terminate? These are technical details that we discuss in Section \ref{sec:single-proof}.
    
    \begin{remark}
    We mention that even if we knew exactly the right affine map $T$ to make the target component isotropic, we still need Gaussian windows. Consider the two-component mixture
$
    \mathcal M = \frac12\mathcal N(0,1)
    + \frac12\mathcal N(0,\sigma^2),
$
where $\sigma>0$ is arbitrarily small. Suppose that we are interested
in recovering the second component and that we are even given the
ideal affine transformation $T(x)=x/\sigma$ that puts this component
in isotropic position, i.e.,
$
    T_\#\mathcal M = \frac12\mathcal N(0,\sigma^{-2})
    + \frac12\mathcal N(0,1).
$
Although the component of interest is now perfectly well-conditioned,
the other component has an arbitrarily large variance and dominates
the moments of the mixture. Even estimating
the second moment to constant additive accuracy would introduce an
undesirable dependence on $\sigma$ in the sample complexity.

To circumvent this issue, we multiply the transformed density by a
Gaussian window $B(y)=\exp(-y^2/(2R^2))$. For $1\ll R\ll 1/\sigma$,
the component of interest is essentially unaffected, while the
variance of the other component is reduced to at most $R^2$ and its
mass is reduced by a factor of order $R\sigma$. Crucially, Gaussian
windowing preserves the Gaussian mixture structure, allowing us to
apply our moment inversion procedure and subsequently undo the
effect of the window on the components of interest.
\end{remark}
  
    Finally, we have to work with different weight scales $w$. Our \textsc{AdaptiveReferences} Algorithm~\ref{alg:adaptive} operates on a particular weight schedule, that at each round calls \textsc{CoarseReferences} and its guarantee gives the central Theorem~\ref{thm:adaptive}.
     The goal of this layer is to adapt the accuracy of the
    references to the unknown mixing weights. To this end,
    we call the coarse reference finder at a geometric sequence
    of weight thresholds $w_j=2^j\tau$, increasing the precision
    as $B_j\asymp B_0 2^{j/L}$. The key observation is that
    heavier components are easier to detect, allowing us to
    afford more accurate estimates of their parameters.
    We then pool the resulting lists and prune redundant
    references, giving priority to the more accurate ones.
    This yields a list of at most $k$ references satisfying
    the weight-adaptive guarantees of Theorem~\ref{thm:adaptive},
    at a sample cost dominated by the smallest weight threshold.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  node distance=8mm,
  blk/.style={draw=algframe,fill=algback,rounded corners=2pt,
              inner sep=4pt,font=\small,align=center,minimum width=58mm},
  arr/.style={-{Stealth[length=2mm]},draw=algframe,thick},
  lab/.style={font=\footnotesize,color=algcomment}]
 \node[blk] (adapt)
   {\textsc{AdaptiveReferences}\\[-1pt]{\footnotesize Algorithm~\ref{alg:adaptive}, Theorem~\ref{thm:adaptive}}};
 \node[blk,below=of adapt] (tree)
   {\textsc{CoarseReferences}\\[-1pt]{\footnotesize Algorithm~\ref{alg:tree}, Theorem~\ref{thm:single}}};
 \node[blk,below=of tree] (local)
   {\textsc{LocalList}\\[-1pt]{\footnotesize Algorithm~\ref{alg:local}, Lemma~\ref{lem:local}}};
 \node[blk,below=of local] (crude)
   {\textsc{CrudeList}\\[-1pt]{\footnotesize Algorithm~\ref{alg:crude}, Proposition~\ref{prop:crude}}};
 \draw[arr] (adapt) -- node[lab,right]{each weight scale $j$} (tree);
 \draw[arr] (tree) -- node[lab,right]{each node of the tree} (local);
 \draw[arr] (local) -- node[lab,right]{$\Nrep=O(1+\log(1/w))$ runs} (crude);
\end{tikzpicture}
\caption{The structure of the GMM density estimation algorithm.}
\label{fig:structure}
\end{figure}

\subsection{The high-level approach}
\label{sec:overview-highlevel}

Before describing the subroutines in detail, we explain how the three inner
layers of Figure~\ref{fig:structure} fit together and why each of them is
needed. The cleanest way to understand the algorithm is through three nested
problems, each of which treats the next one as a black box
(Figure~\ref{fig:roadmap}). For now, we forget about the adaptive references step that tries a sequence of weight thresholds and zoom in on a particular weight scale $w$ (as in Theorem \ref{thm:single}).
\begin{itemize}[leftmargin=1.4em]
  \item \textbf{Coarse references} (\textsc{CoarseReferences},
  Theorem~\ref{thm:single}): The algorithmic idea of this routine is a tree search over shrinking regions of space in order to choose, at
  each node of the tree, a coordinate system (i.e., an invertible affine transformation $T$) in which additive accuracy does imply
  Hellinger accuracy. 
  
  \item \textbf{Local lists} (\textsc{LocalList}, Lemma~\ref{lem:local}): 
  Our approach is to use empirical moments of order $O(k)$ in order to construct the list. However, 
  in any fixed
  coordinate system, components with large means or covariances can dominate
  the empirical moments. The standard trick to localize the GMM is to re-weight the data by a Gaussian window preserves
  the mixture structure while taming these nuisance components. This routine takes uses the ''windowed moments'', constructs a list via Proposition \ref{prop:crude}, and then ''removes the window''.
  
  \item \textbf{Crude lists} (\textsc{CrudeList}, Proposition~\ref{prop:crude}): This routine fits
  univariate mixtures along a family of nearby projections, couples the fits
  through a particular scalar statistic, and hence recovers multivariate
  parameters by finite differences. This algorithm will be applied to ''windowed moments'' (and this why we place the seemingly unnatural assumptions on Proposition~\ref{prop:crude}).
\end{itemize}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  layer/.style={rounded corners=2pt,align=center,text width=3.45cm,
    minimum height=2.45cm,inner sep=5pt,font=\small},
  arr/.style={-{Stealth[length=2.2mm]},semithick,black!75},
  lab/.style={font=\footnotesize,align=center,text width=2.05cm,inner sep=2pt}]
  \node[layer,fill=colA,draw=colAd!60] (A) at (0,0)
    {{\footnotesize\bfseries\textsc{CoarseReferences}}\\[1pt]{\footnotesize Theorem~\ref{thm:single}}\\[5pt]
     Tree search\\[4pt]{\footnotesize\itshape output: Hellinger-accurate references}};
  \node[layer,fill=colB,draw=colBd!60] (B) at (6,0)
    {{\footnotesize\bfseries\textsc{LocalList}}\\[1pt]{\footnotesize Lemma~\ref{lem:local}}\\[5pt]
     Gaussian windowing\\[4pt]{\footnotesize\itshape output: additive estimates of visible components}};
  \node[layer,fill=colC,draw=colCd!60] (C) at (12,0)
    {{\footnotesize\bfseries\textsc{CrudeList}}\\[1pt]{\footnotesize Proposition~\ref{prop:crude}}\\[5pt]
     Moment inversion\\[4pt]{\footnotesize\itshape output: additive estimates of windowed components}};
  \draw[arr] ([yshift=6mm]A.east) -- node[lab,above] {coordinates $T$} ([yshift=6mm]B.west);
  \draw[arr] ([yshift=-6mm]B.west) -- node[lab,below] {additive estimates} ([yshift=-6mm]A.east);
  \draw[arr] ([yshift=6mm]B.east) -- node[lab,above] {windowed moments} ([yshift=6mm]C.west);
  \draw[arr] ([yshift=-6mm]C.west) -- node[lab,below] {windowed parameters} ([yshift=-6mm]B.east);
\end{tikzpicture}
\caption{The three nested problems. Each layer hands the next one a problem
in a more convenient form (upper arrows) and receives additive estimates in
return (lower arrows).}
\label{fig:roadmap}
\end{figure}


We are now ready to discuss each one of our algorithms in more detail. 
\subsubsection{Coarse references: the tree search}
\label{sec:hl-tree}

We start with the ''outer loop'' algorithm that has the goal to obtain Hellinger approximation guarantees for the list.
\begin{layerbox}{colA}{colAd}
\textbf{Theorem~\ref{thm:single} (Informal).} \itshape Fix a weight
threshold $w\in(0,1]$ and a precision parameter $B\ge C_*dk$. The algorithm 
\textup{\textsc{CoarseReferences}}
uses $n = w^{-2}B^{O(k)}$ samples of an arbitrary mixture $\cM$
and 
returns a list $\mathcal H$ of at most $k$
Gaussians such that
\begin{align*}
  &\text{\upshape(coverage)}  && \min_{h\in\mathcal H}\HH(G_i,h)\le B^{-5}
     \quad\text{for every $i$ with $\lambda_i\ge w$, and}\\
  &\text{\upshape(soundness)} && \min_{i\in[k]}\HH(G_i,h)\le B^{-5}
     \quad\text{for every $h\in\mathcal H$,}
\end{align*}
The algorithm runs in time
$(Cdk)^{O(k)}\bigl(n(1+\log(B/w))+B^{12}w^{-1}(1+\log(B/w))^C\bigr)$.
\end{layerbox}

To get a sense of the algorithm, we will assume access to the following routine: For an invertible affine map $T$, write $z_i(T)=(m_i(T),S_i(T))$ for the
mean and covariance of $T(X)$ under $X\sim G_i$. We will call component $i$
\emph{visible under $T$} if
\[
  \lambda_i\ge w
  \qquad\text{and}\qquad
  \E_{X\sim G_i}\norm{T(X)}^2\le 8d\,.
\]
We assume for now access to  a routine $\textsc{LocalList}(T)$ (Lemma~\ref{lem:local}) that returns
an estimate of $z_i(T)$ within $D$-distance $7\nu$ for every component
visible under $T$, and every estimate it returns is within $3\nu$ of some
$z_i(T)$, where $\nu=B^{-300}$.

The issue with the above black-box algorithm is its
additive accuracy. Whenever a covariance has a very small
eigenvalue (say much smaller than $\nu)$, an additively accurate estimate need not be close to the true
component in Hellinger distance.
The objective of our tree search algorithm is to adaptively discover coordinate systems $T$
in which additive accuracy implies Hellinger accuracy.

\subsubsection{A motivating example}
\label{sec:hl-example}

Before describing the search in general, we run it by hand on the simplest
instance in which additive accuracy fails. We use the terminology of
Section~\ref{sec:hl-node} informally. Consider two Gaussians in the plane
with equal weights,
\[
  \cM=\tfrac12G_1+\tfrac12G_2\,,
  \qquad
  G_1=\Normal(0,I)\,,
  \qquad
  G_2=\Normal\left(0,\begin{pmatrix}1&0\\0&\sigma^2\end{pmatrix}\right),
\]
where $\sigma$ is arbitrarily small. Geometrically, $G_1$ is a spherical Gaussian
and $G_2$ is a very thin one lying inside it (Figure~\ref{fig:example}a).
The two components have exactly the same mean, so there is no separation
between means to exploit. The algorithm knows neither the means nor the
covariances. The goal is to output two Hellinger-accurate
references.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.95cm,y=0.95cm,
  dotA/.style={fill=gone},
  dotB/.style={fill=gtwo},
  plab/.style={font=\scriptsize,fill=white,fill opacity=0.85,text opacity=1,inner sep=1.2pt},
  ptitle/.style={font=\small,align=center}]
\begin{scope}
  \begin{scope}
    \clip (-2.3,-2.3) rectangle (2.3,2.3);
    \foreach \x/\y in {0.00/0.30,-0.27/-0.89,-0.45/-0.99,0.06/1.34,-0.49/-0.62,0.49/0.36,0.11/-0.93,-0.03/0.70,-1.34/-0.46,-1.90/-1.29,-1.84/-0.24,-1.27/0.27,0.16/-0.19,-0.05/0.11,-1.53/-0.48,-0.98/-0.81,1.06/-0.81,-0.03/0.88,-0.58/-0.11,0.11/0.06,-1.23/0.08,1.36/-1.55,0.86/0.12,-0.64/2.00,0.76/-1.20,0.07/0.58,-0.19/0.68,-0.07/0.67,1.44/-0.68,0.20/-0.46,0.13/-1.19,-0.58/-0.20,0.90/1.15,-1.32/-0.79,0.65/-1.99,-0.46/-0.10,1.26/0.69,-0.33/-0.37,-0.25/1.52,-0.43/-0.30,0.35/-0.12,-0.20/-1.11,-0.01/-0.44,1.17/0.65,-0.02/0.67,-0.34/1.05,-0.01/0.58,-1.29/0.35,-1.69/-2.04,-0.30/-0.90,-0.83/-0.62,0.21/0.49,-0.18/-0.21,0.70/0.52,-1.03/-0.08,0.04/-1.05,0.26/-0.86,0.97/0.19,0.09/-0.59,-0.12/-2.00,-1.13/0.36,-2.13/0.85,-1.75/0.76,-0.85/0.78,0.13/-1.54,1.25/1.44,-0.07/-0.27,-0.16/-0.98,1.10/-0.54,-0.05/-0.79,-0.63/-1.28,1.26/-0.15,0.97/0.01,-0.69/-0.33,-0.56/0.01,-0.38/-0.30,-1.38/-0.81,1.65/-0.67,-1.05/0.34,1.41/-1.45,-0.21/-0.63,-1.76/0.73,-0.02/0.07} \fill[dotA] (\x,\y) circle (0.9pt);
    \foreach \x/\y in {-0.75/-0.03,0.45/0.05,-0.54/-0.01,-0.14/0.01,-1.11/-0.02,-1.22/0.08,1.34/-0.00,-0.51/-0.15,0.29/-0.05,-0.03/-0.14,-0.44/-0.23,-0.51/-0.04,0.63/0.09,-0.30/0.00,-0.15/-0.08,0.02/-0.07,1.18/0.08,0.68/0.01,0.38/0.00,-0.56/-0.00,-1.38/0.00,0.95/0.06,0.97/0.04,-0.14/0.02,0.54/-0.07,0.78/0.04,0.83/-0.05,0.92/0.08,-0.46/-0.09,1.51/-0.01,-1.25/-0.00,0.86/-0.09,0.49/0.12,0.87/0.10,1.88/-0.03,1.48/0.05,-1.15/0.03,-1.69/-0.18,0.82/0.02,-1.02/-0.00,-0.01/0.01,0.84/-0.08,-1.64/-0.02,-2.11/-0.01,0.26/0.08,0.04/0.02,-0.25/-0.00,0.04/0.11,-0.86/-0.04,-1.51/-0.03,-0.17/-0.13,-0.97/0.11,-1.64/0.07,0.51/0.06,-0.06/0.05,0.41/0.01,-0.99/0.02,-0.66/-0.02,-1.00/-0.01,-0.89/0.00,0.20/0.11,-0.78/0.04,0.36/-0.00,0.34/-0.04,2.03/-0.04,-1.39/0.11,0.89/0.04,-0.09/0.00,-0.01/-0.02,-1.45/-0.08} \fill[dotB] (\x,\y) circle (0.9pt);
    \draw[gone!70!black,densely dashed,thick] (0,0) circle (2);
    \draw[gtwo!70!black,densely dashed,very thick] (-2.05,0) -- (2.05,0);
  \end{scope}
  \draw[black!30,rounded corners=2pt] (-2.3,-2.3) rectangle (2.3,2.3);
  \node[plab,text=gone!70!black,anchor=north east] at (2.25,2.25) {$\widehat S_1\approx I$};
  \node[plab,text=gtwo!70!black,anchor=north east] at (2.25,-0.12) {$\widehat S_2\approx\mathrm{diag}(1,0)$};
  \node[ptitle] at (0,-2.75) {(a) Root, coordinates $T_0$};
\end{scope}
\begin{scope}[xshift=5.2cm]
  \begin{scope}
    \clip (-2.3,-2.3) rectangle (2.3,2.3);
    \fill[colAd!18] (-2.3,-0.25) rectangle (2.3,0.25);
    \draw[colAd,semithick] (-2.3,-0.25) -- (2.3,-0.25) (-2.3,0.25) -- (2.3,0.25);
    \foreach \x/\y in {0.00/0.30,-0.27/-0.89,-0.45/-0.99,0.06/1.34,-0.49/-0.62,0.49/0.36,0.11/-0.93,-0.03/0.70,-1.34/-0.46,-1.90/-1.29,-1.27/0.27,-1.53/-0.48,-0.98/-0.81,1.06/-0.81,-0.03/0.88,1.36/-1.55,-0.64/2.00,0.76/-1.20,0.07/0.58,-0.19/0.68,-0.07/0.67,1.44/-0.68,0.20/-0.46,0.13/-1.19,0.90/1.15,-1.32/-0.79,0.65/-1.99,1.26/0.69,-0.33/-0.37,-0.25/1.52,-0.43/-0.30,-0.20/-1.11,-0.01/-0.44,1.17/0.65,-0.02/0.67,-0.34/1.05,-0.01/0.58,-1.29/0.35,-1.69/-2.04,-0.30/-0.90,-0.83/-0.62,0.21/0.49,0.70/0.52,0.04/-1.05,0.26/-0.86,0.09/-0.59,-0.12/-2.00,-1.13/0.36,-2.13/0.85,-1.75/0.76,-0.85/0.78,0.13/-1.54,1.25/1.44,-0.07/-0.27,-0.16/-0.98,1.10/-0.54,-0.05/-0.79,-0.63/-1.28,-0.69/-0.33,-0.38/-0.30,-1.38/-0.81,1.65/-0.67,-1.05/0.34,1.41/-1.45,-0.21/-0.63,-1.76/0.73} \fill[dotA,opacity=0.16] (\x,\y) circle (0.9pt);
    \foreach \x/\y in {} \fill[dotB,opacity=0.16] (\x,\y) circle (0.9pt);
    \foreach \x/\y in {-1.84/-0.24,0.16/-0.19,-0.05/0.11,-0.58/-0.11,0.11/0.06,-1.23/0.08,0.86/0.12,-0.58/-0.20,-0.46/-0.10,0.35/-0.12,-0.18/-0.21,-1.03/-0.08,0.97/0.19,1.26/-0.15,0.97/0.01,-0.56/0.01,-0.02/0.07} \fill[dotA] (\x,\y) circle (0.9pt);
    \foreach \x/\y in {-0.75/-0.03,0.45/0.05,-0.54/-0.01,-0.14/0.01,-1.11/-0.02,-1.22/0.08,1.34/-0.00,-0.51/-0.15,0.29/-0.05,-0.03/-0.14,-0.44/-0.23,-0.51/-0.04,0.63/0.09,-0.30/0.00,-0.15/-0.08,0.02/-0.07,1.18/0.08,0.68/0.01,0.38/0.00,-0.56/-0.00,-1.38/0.00,0.95/0.06,0.97/0.04,-0.14/0.02,0.54/-0.07,0.78/0.04,0.83/-0.05,0.92/0.08,-0.46/-0.09,1.51/-0.01,-1.25/-0.00,0.86/-0.09,0.49/0.12,0.87/0.10,1.88/-0.03,1.48/0.05,-1.15/0.03,-1.69/-0.18,0.82/0.02,-1.02/-0.00,-0.01/0.01,0.84/-0.08,-1.64/-0.02,-2.11/-0.01,0.26/0.08,0.04/0.02,-0.25/-0.00,0.04/0.11,-0.86/-0.04,-1.51/-0.03,-0.17/-0.13,-0.97/0.11,-1.64/0.07,0.51/0.06,-0.06/0.05,0.41/0.01,-0.99/0.02,-0.66/-0.02,-1.00/-0.01,-0.89/0.00,0.20/0.11,-0.78/0.04,0.36/-0.00,0.34/-0.04,2.03/-0.04,-1.39/0.11,0.89/0.04,-0.09/0.00,-0.01/-0.02,-1.45/-0.08} \fill[dotB] (\x,\y) circle (0.9pt);
  \end{scope}
  \draw[black!30,rounded corners=2pt] (-2.3,-2.3) rectangle (2.3,2.3);
  \draw[-{Stealth[length=1.8mm]},thick] (-1.85,-1.75) -- (-1.85,-0.95) node[left,font=\small] {$v$};
  \node[plab,text=colAd,anchor=south east] at (2.25,0.25) {slab $\mathcal R_1$};
  \node[ptitle] at (0,-2.75) {(b) Child region $\mathcal R_1$};
\end{scope}
\begin{scope}[xshift=10.4cm]
  \begin{scope}
    \clip (-2.3,-2.3) rectangle (2.3,2.3);
    \shade[inner color=black!18,outer color=white] (0,0) circle (2.2);
    \foreach \x/\y/\o in {-0.03/-1.35/0.58,-0.11/-1.77/0.40,-0.80/-0.23/0.81,0.76/1.62/0.40,1.01/2.03/0.25,-0.45/-0.94/0.72,-0.68/1.57/0.43,-0.10/1.42/0.55,0.25/1.70/0.42,-0.97/1.28/0.47,-0.07/-0.67/0.87,0.32/-0.37/0.93,1.13/-0.91/0.53,0.26/1.18/0.64,-0.87/-0.73/0.68,-0.39/-1.43/0.52,0.09/0.61/0.89,0.20/1.25/0.62,0.51/-0.23/0.91,-0.47/1.85/0.36,0.23/1.34/0.58,0.67/-0.41/0.82,1.27/1.30/0.39,-0.32/1.58/0.47,-0.84/2.05/0.26,-0.19/1.84/0.37,0.17/0.20/0.98,-0.52/-1.57/0.45,0.44/-1.50/0.48,-0.76/1.99/0.29,0.75/0.44/0.79,-0.02/1.30/0.60,-0.02/-1.55/0.49,-0.76/2.18/0.24,0.93/-2.02/0.26,-0.51/1.07/0.65,-0.54/-0.15/0.91,-0.75/-1.27/0.52,0.41/0.66/0.83,-0.44/-1.17/0.62,-0.95/-0.78/0.63,-0.04/-0.32/0.97,0.93/-1.99/0.27,-0.38/0.84/0.77,-0.37/1.61/0.45,0.12/2.08/0.30,-0.00/2.00/0.33,0.05/-1.03/0.72,-0.08/0.72/0.85,0.19/1.21/0.64,-0.33/-1.53/0.48,-0.13/0.73/0.84,-0.76/1.59/0.41,0.58/0.57/0.81,-0.78/1.85/0.32,-0.65/-0.44/0.83,-0.63/2.02/0.29,-0.35/-0.71/0.82,0.50/-0.25/0.91,-0.39/-1.23/0.61,-0.50/-1.41/0.51,-0.30/-1.77/0.39,0.57/-1.04/0.65,0.16/1.07/0.70,-0.08/-0.65/0.87,0.39/-0.82/0.78,-0.46/1.19/0.61,-0.33/-1.44/0.52,0.52/0.84/0.74,-0.46/-0.77/0.78,0.10/-0.04/1.00,0.46/0.85/0.75,1.12/-0.49/0.64,0.11/0.01/1.00,0.77/0.36/0.80,-0.06/-0.83/0.81,0.23/0.05/0.98,-0.38/-1.01/0.70,0.11/0.18/0.99,-0.01/0.15/0.99,-0.19/0.54/0.90,1.27/-1.21/0.41,-0.06/-1.27/0.62,0.36/-2.08/0.29,0.61/-0.29/0.87,0.25/0.75/0.83,0.85/-1.64/0.37,0.22/-2.18/0.27,0.34/1.62/0.45,-1.15/2.21/0.20,0.13/0.90/0.78,0.01/0.96/0.76,-0.25/-0.48/0.91,-1.00/1.98/0.26,0.15/-1.53/0.50,-0.04/1.37/0.57,0.35/-1.18/0.63,0.72/1.35/0.50,-0.03/1.53/0.50,0.05/1.98/0.33,-0.54/-0.91/0.71,-0.19/-0.49/0.92,1.14/-1.74/0.30,-0.56/-1.82/0.35,-0.10/-1.63/0.46,0.78/2.08/0.26,-0.34/1.04/0.69,-0.98/-0.42/0.71,-0.19/0.71/0.85,-0.46/-0.09/0.93,-0.73/0.96/0.64,0.10/-0.71/0.85,0.82/1.18/0.54,0.05/0.62/0.89,-0.85/-2.06/0.26,-0.32/1.98/0.32,-0.36/-0.74/0.81,1.29/0.65/0.54,-0.01/-1.69/0.43,0.07/-1.98/0.33,-0.40/-1.20/0.61,-0.30/0.53/0.89,0.01/1.00/0.74,0.41/2.12/0.28,-0.55/0.78/0.75,-0.07/-2.19/0.27,1.16/-0.53/0.61,0.06/1.77/0.40,0.05/1.43/0.54,0.02/0.78/0.83,-0.35/1.26/0.60,-0.09/0.10/0.99,0.63/-1.95/0.31,-0.05/2.19/0.27,0.47/-1.29/0.57,0.18/0.46/0.93,0.03/-2.12/0.29,-0.21/2.21/0.26,0.11/0.08/0.99,0.40/1.66/0.42,-0.16/1.61/0.46,-0.48/-0.76/0.78,0.39/-0.64/0.84,0.37/-1.76/0.39,0.23/-2.21/0.26,0.32/1.48/0.51,-0.78/2.16/0.24,0.25/-0.14/0.98,0.51/-1.88/0.34,-0.17/1.90/0.35,0.51/-1.72/0.39,-0.20/-0.45/0.93,0.23/-0.61/0.88,-0.41/-0.01/0.95,0.20/0.88/0.78,-0.21/-1.10/0.68,1.01/-1.98/0.26,-0.33/-0.37/0.93,0.22/-0.85/0.79,-0.11/-0.38/0.95,-0.36/-0.62/0.85,-0.36/2.17/0.27,-0.11/2.19/0.27,-0.72/-0.14/0.85,0.33/-0.42/0.92,0.88/0.98/0.59,0.10/-0.72/0.85,-0.99/-0.83/0.60,-0.40/-1.05/0.68,0.06/0.71/0.85,1.22/-1.15/0.44,-0.55/-1.76/0.38,0.50/2.06/0.29,-0.41/-1.10/0.66,0.93/0.22/0.75,-0.37/-0.51/0.88,0.74/0.32/0.82,0.08/0.03/1.00,-0.36/-0.64/0.85,0.11/1.78/0.40,-0.46/1.08/0.66,0.40/0.70/0.82,1.02/0.80/0.60,0.39/-1.18/0.63,-0.60/-0.51/0.83,-0.09/1.71/0.42,0.18/1.68/0.43,-0.54/2.12/0.27,-0.37/-1.35/0.55,-0.24/0.01/0.98,0.32/1.11/0.67,0.89/0.99/0.59,0.00/0.72/0.85,0.05/-0.14/0.99,-0.06/-1.82/0.38,-0.82/0.04/0.81,-0.51/0.43/0.87,0.02/0.79/0.82,0.25/0.15/0.97,-0.04/-2.13/0.29,0.59/-0.90/0.70,0.57/-1.00/0.67,-0.09/-0.09/1.00,0.10/-0.45/0.94,-0.87/-2.12/0.25,-0.45/0.55/0.86,-0.01/0.20/0.99} \fill[dotA,opacity=\o] (\x,\y) circle (0.9pt);
    \foreach \x/\y/\o in {-0.38/-0.23/0.94,0.23/0.37/0.94,-0.27/-0.04/0.98,-0.07/0.04/1.00,-0.55/-0.15/0.90,-0.61/0.58/0.81,0.67/-0.01/0.87,-0.25/-1.10/0.68,0.15/-0.35/0.96,-0.02/-0.98/0.74,-0.22/-1.63/0.45,-0.25/-0.27/0.96,0.32/0.67/0.85,-0.15/0.02/0.99,-0.08/-0.59/0.90,0.01/-0.47/0.93,0.59/0.57/0.81,0.34/0.08/0.96,0.19/0.02/0.99,-0.28/-0.03/0.98,-0.69/0.02/0.86,0.47/0.40/0.89,0.48/0.28/0.91,-0.07/0.11/0.99,0.27/-0.52/0.90,0.39/0.26/0.93,0.42/-0.34/0.91,0.46/0.55/0.85,-0.23/-0.64/0.87,0.76/-0.07/0.84,-0.62/-0.00/0.89,0.43/-0.66/0.82,0.25/0.86/0.78,0.44/0.73/0.80,0.94/-0.23/0.75,0.74/0.39/0.81,-0.57/0.19/0.89,-0.84/-1.31/0.49,0.41/0.13/0.94,-0.51/-0.03/0.92,-0.01/0.04/1.00,0.42/-0.54/0.87,-0.82/-0.13/0.81,-1.05/-0.09/0.71,0.13/0.59/0.89,0.02/0.17/0.99,-0.12/-0.00/1.00,0.02/0.76/0.83,-0.43/-0.28/0.92,-0.76/-0.19/0.83,-0.08/-0.91/0.77,-0.49/0.78/0.77,-0.82/0.48/0.76,0.25/0.46/0.92,-0.03/0.33/0.97,0.20/0.06/0.99,-0.49/0.11/0.92,-0.33/-0.13/0.96,-0.50/-0.10/0.92,-0.44/0.03/0.94,0.10/0.76/0.84,-0.39/0.28/0.93,0.18/-0.03/0.99,0.17/-0.29/0.97,1.01/-0.32/0.71,-0.70/0.80/0.71,0.44/0.25/0.92,-0.04/0.03/1.00,-0.01/-0.17/0.99,-0.72/-0.55/0.77} \fill[dotB,opacity=\o] (\x,\y) circle (0.9pt);
    \draw[gtwo!70!black,densely dashed,thick] (0,0) circle (1.0);
    \draw[gone!70!black,densely dashed,thick] (-1,-2.4) -- (-1,2.4) (1,-2.4) -- (1,2.4);
  \end{scope}
  \draw[black!30,rounded corners=2pt] (-2.3,-2.3) rectangle (2.3,2.3);
  \node[plab,anchor=north east] at (2.25,2.25) {window $\mathcal B\circ T_1$};
  \node[plab,text=gone!70!black,anchor=north west] at (-2.25,2.25) {$G_1'$\,$\updownarrow$};
  \node[plab,text=gtwo!70!black,anchor=south east] at (2.25,-2.25) {$G_2'\approx\Normal(0,I)$};
  \node[ptitle] at (0,-2.75) {(c) Child, coordinates $T_1$};
\end{scope}
\end{tikzpicture}
\caption{Points from $G_1$ are blue and points from $G_2$ are
red; the colors are for the reader only, since the algorithm sees unlabeled
observations. (a)~At the root of the tree, the pilot dataset spreads in both directions. After computing $T_0$, the routine
$\textsc{LocalList}(T_0)$ returns $\widehat S_1\approx I$ (dashed circle),
which yields $h_1$, and $\widehat S_2\approx\mathrm{diag}(1,0)$ (dashed
segment), whose vanishing eigenvalue triggers a refinement. (b)~The child
region is a thin slab normal to $v\approx e_2$. A fresh pilot dataset restricted to
it consists mostly of points from $G_2$; discarded points are faded. Using these retained samples, we compute $T_1$.
(c)~The child's coordinates $T_1$ (drawn zoomed out) magnify the thin
direction: $G_2$ becomes round (dashed circle), and $G_1$ becomes enormously
elongated (dashed band, extending far beyond the panel). The Gaussian window
$\mathcal B(T_1(\cdot))$ (shaded; points are drawn more opaque where the
window weight is larger) suppresses $G_1'$ and keeps $G_2'$, so
\textsc{LocalList} recovers $\widehat S_2'\approx I$.}
\label{fig:example}
\end{figure}

\paragraph{Iteration 1: the root.}
The tree starts with a single root node $u_0$. The node is associated with a region of the space $\R^d (d=2$ in the example) and some records keeping track of previous choices. For node $u_0$, the region is the whole plane and
the records are empty. The algorithm works as follows.
\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=1.6em]
  \item \emph{Coordinates.} We draw a fresh set of samples $\{x_0,...,x_N\}$ and construct $T_0(x)=V_0^{-1}(x-x_0)$ (Lemma~\ref{lem:frame}) for some choice of $V_0$.
  The goal of the invertible map $T_0$ is to (i) map all the samples to $[-2,2]^d$ and (ii) its image with input the drawn set of points should contain $0,e_1,...,e_d$. The map $T_0$ is related to the notion of a \emph{barycentric spanner} \cite{awerbuch2004adaptive}.
  The sample contains
  observations from the round component $G_1$, so it has substantial spread
  in both directions: $T_0$ normalizes the data as a whole, while $G_2$
  remains extremely thin relative to $G_1$. Both components are visible,
  $\E_{G_j}\norm{T_0(X)}^2\le 8d$ for $j=1,2$.

  \item \emph{Additive estimates.} $\textsc{LocalList}(T_0)$ applies the
  Gaussian window, estimates windowed moments through order $4k-2=6$, calls
  \textsc{CrudeList}, removes the window, and takes a majority vote over
  repeated runs. To simplify notation, suppose that $T_0$ approximately
  preserves the original geometry. The two returned estimates then satisfy
  \[
    \widehat S_1\approx\begin{pmatrix}1&0\\0&1\end{pmatrix},
    \qquad
    \widehat S_2\approx\begin{pmatrix}1&0\\0&0\end{pmatrix}.
  \]
  The second estimate is reasonable, since $\sigma^2$ can be much
  smaller than the additive estimation error. The algorithm has discovered
  that there are two substantially different covariance structures, but
  \emph{not} the actual scale of the small variance of $G_2$. The clustering step produces two singleton clusters
  \[
    C_1=\{(\widehat m_1,\widehat S_1)\},
    \qquad
    C_2=\{(\widehat m_2,\widehat S_2)\}.
  \]

  \item \emph{Output or refine.} 
 Since $\widehat S_1\succ b_0I$ with
  $b_0=B^{-100}$, the algorithm outputs the law of $T_0^{-1}(Y)$,
  $Y\sim\Normal(\widehat m_1,\widehat S_1)$: the first component is done.
  The estimate $\widehat S_2$ has an eigenvalue below $b_0$, so no reference
  can be output yet. The corresponding eigenvector is $v\approx e_2$, so
  $G_2$ is concentrated around a horizontal line. With
  $\alpha=v^\top\widehat m_2$, the algorithm creates a child $u_1$ with
  records $((T_0,C_2))$ and region
  \[
    \mathcal R_1=\bigl\{x:\norm{T_0(x)}\le B^5,\ \abs{v^\top T_0(x)-\alpha}\le s_0B^3\bigr\}\,,
    \qquad s_0B^3=B^{-37}\,,
  \]
  a thin slab around that line (Figure~\ref{fig:example}b). The records
  state that $u_1$ was created to investigate $C_2$.
\end{enumerate}
After the first iteration, the algorithm holds one reference $h_1$ and one
unexplored child $u_1$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  tnode/.style={draw=black!55,rounded corners=2pt,align=center,font=\small,
    inner sep=4pt,fill=white},
  leaf/.style={tnode,fill=colA,draw=colAd!60},
  lost/.style={tnode,draw=black!35,text=black!50,densely dashed},
  arr/.style={-{Stealth[length=2mm]},semithick,black!70},
  elab/.style={font=\scriptsize,inner sep=3pt}]
  \node[tnode] (u0) at (0,0)
    {$u_0=(\R^2,\varnothing)$\\[1pt]{\footnotesize $T_0$: overall normalization}};
  \node[leaf] (h1) at (-3.6,-2.0) {output $h_1$};
  \node[tnode] (u1) at (3.2,-2.0)
    {$u_1=\big(\mathcal R_1,((T_0,C_2))\big)$\\[1pt]{\footnotesize $T_1$: magnifies the thin direction}};
  \node[leaf] (h2) at (0.9,-4.1) {output $h_2$};
  \node[lost] (g1) at (5.6,-4.1) {candidate for $G_1$};
  \draw[arr] (u0.south) -- node[elab,above left]  {$C_1$: Case I}  (h1.north);
  \draw[arr] (u0.south) -- node[elab,above right] {$C_2$: Case II} (u1.north);
  \draw[arr] (u1.south) -- node[elab,above left] {Case I} (h2.north);
  \draw[arr,densely dashed,black!40] (u1.south) -- node[elab,above right,text=black!55] {discarded} (g1.north);
\end{tikzpicture}
\caption{The search tree for the motivating example. At the root, $C_1$ is
well conditioned and yields $h_1$ at once, while $C_2$ has a vanishing
eigenvalue and spawns the slab child $u_1$, whose records contain
$(T_0,C_2)$. At $u_1$, the estimate for $G_2$ is consistent with $C_2$ and
now well conditioned, so it yields $h_2$; a candidate for $G_1$, if
returned, fails the consistency check.}
\label{fig:example-tree}
\end{figure}

\paragraph{Iteration 2: the child.}
This is where the main idea of the algorithm becomes apparent.
\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=1.6em]
  \item \emph{Coordinates.} A fresh set of samples is drawn from the {original}
  mixture $\cM$, and only the observations inside $\mathcal R_1$ are
  retained. Almost all observations from $G_2$ survive, because $G_2$ is
  extremely concentrated inside the slab; only a very small fraction of
  those from $G_1$ survive, because $G_1$ has substantial variance across
  it. The retained pilot is therefore dominated by $G_2$, although the
  algorithm knows no component labels. Its spread is substantial
  horizontally and extremely small vertically. Suppose, for intuition, that
  it contains only observations from $G_2$. Then the new coordinates behave
  approximately like
  \[
    T_1(x)\approx\begin{pmatrix}1&0\\0&1/\sigma\end{pmatrix}x\,,
  \]
  up to translation, rotation, and sample-dependent normalization factors.
  The algorithm discovers this scaling directly from the retained
  observations; it never needs to know $\sigma$. In these idealized
  coordinates, the components become
  \[
    G_1'=\Normal\left(0,\begin{pmatrix}1&0\\0&\sigma^{-2}\end{pmatrix}\right),
    \qquad
    G_2'=\Normal(0,I)\,.
  \]
  The second component is now well conditioned. However, the first now has
  an enormous covariance (Figure~\ref{fig:example}c).

  \item \emph{Additive estimates.} This is exactly why the Gaussian window
  is needed. $\textsc{LocalList}(T_1)$ uses the original shared batch, which
  contains observations from both $G_1$ and $G_2$, with the window
  $\mathcal B(T_1(\cdot))$. The window controls the enormous covariance of
  $G_1'$ while preserving most of the mass of $G_2'$, so
  Proposition~\ref{prop:crude} applies again, and \textsc{LocalList} returns
  an additive estimate $\widehat S_2'\approx I$.

  \item \emph{Consistency.} Writing $T_0\circ T_1^{-1}(y)=Ay+c$, each
  candidate $(\widehat m,\widehat S)$ is mapped back to the root coordinates
  as $(A\widehat m+c,\,A\widehat SA^\top)$ and compared with $C_2$. The
  candidate for $G_2$ passes. If a candidate for $G_1$ is also returned, it
  is inconsistent with $C_2$ and is discarded; this prevents the first
  component from being recovered again along a different branch.

  \item \emph{Output.} Now $\widehat S_2'\succ b_0I$, so the algorithm
  outputs the law of $T_1^{-1}(Y)$, $Y\sim\Normal(\widehat m_2',\widehat S_2')$,
  which is close to $G_2$ in Hellinger distance. No node is left, and the
  search terminates (Figure~\ref{fig:example-tree}).
\end{enumerate}

\noindent The tree search automates this process for an arbitrary number of
components with potentially very different covariance geometries.

\subsubsection{Processing a node}
\label{sec:hl-node}

We now make the above example more abstract.
A node $u$ represents a region of the original space in which we examine the
mixture at a finer scale. It carries
\begin{itemize}[leftmargin=1.4em]
  \item a \emph{region} $\mathcal R_u\subseteq\R^d$, given by an intersection
  of ellipsoids and slabs; and
  \item \emph{records} $\mathcal P_u=\bigl((T_{u_0},C_{u_0}),\dots,(T_{u_{\ell-1}},C_{u_{\ell-1}})\bigr)$,
  where $u_0,\dots,u_{\ell-1}$ are the ancestors of $u$, $T_{u_j}$ is the
  coordinate system constructed at $u_j$, and $C_{u_j}$ is the cluster of
  parameter estimates that generated the corresponding child.
\end{itemize}
The root has region $\R^d$ and no records. Algorithm~\ref{alg:tree} processes a node $u$ by four operations.

\paragraph{Operation 1: construct local coordinates.}
Draw $N$ fresh pilot samples from $\cM$ and retain those that lie in
$\mathcal R_u$. Lemma~\ref{lem:frame} constructs an invertible affine map
$T_u(x)=V_u^{-1}(x-x_u)$ that sends all retained observations into
$[-2,2]^d$ and has $0,e_1,\dots,e_d$ among their images. The purpose of this
normalization is the following property. For each component, fix
$L_iL_i^\top=Q_i$ and define its \emph{central region}
\[
  \mathcal C_i=\bigl\{\mu_i+L_iz:\ \norm{z}\le B^2\bigr\}\,.
\]
By Lemma~\ref{lem:pilot}(i), with high probability,
\[
  \lambda_i\ge w\ \ \text{and}\ \ \mathcal C_i\subseteq\mathcal R_u
  \quad\Longrightarrow\quad
  i\text{ is visible under }T_u\,.
\]
Thus every heavy component whose central region lies inside the current node
becomes accessible to \textsc{LocalList}. In the example of
Section~\ref{sec:hl-example}, this is the step that magnifies the thin
direction once the pilot has been localized to the slab.

\paragraph{Operation 2: recover additive estimates.}
Call $\mathcal L_u\gets\textsc{LocalList}(T_u)$. By Lemma~\ref{lem:local},
every heavy component whose central region is contained in $\mathcal R_u$
has an accurate additive estimate in $\mathcal L_u$. At this point the
algorithm holds a collection of approximate means and covariances, expressed
in the coordinates defined by $T_u$.

\paragraph{Operation 3: check consistency and form clusters.}
\textsc{LocalList} may also return estimates of components that are
irrelevant to the current branch, and the records are used to eliminate
them. For each record $(T_a,C_a)$, write $T_a\circ T_u^{-1}(y)=A_ay+c_a$, so
that a candidate $z=(m,S)$ in the current coordinates corresponds to
$\Psi_a(z)=(A_am+c_a,\,A_aSA_a^\top)$ in the coordinates of ancestor $a$.
The candidate is kept only if $D(\Psi_a(z),C_a)\le g_0/4$ for \emph{every}
ancestor, as in~\eqref{eq:consistency}. The surviving estimates are then
clustered: estimates at $D$-distance at most $g_0=B^{-120}$ are joined by an
edge, and the clusters are the connected components of the resulting graph.
Each cluster represents a group of components that the current coordinate
system has not yet resolved individually. In the example, ancestor
consistency is what discards a candidate for $G_1$ at the child.

\paragraph{Operation 4: output a reference or create a child.}
For each cluster $C$, choose a representative $(\widehat m,\widehat S)\in C$.
There are two cases.

\smallskip
\noindent\emph{Termination: the covariance is well conditioned from below,
$\widehat S\succ b_0I$ with $b_0=B^{-100}$.} Output the law of $T_u^{-1}(Y)$,
$Y\sim\Normal(\widehat m,\widehat S)$. The additive error is now small
relative to the smallest variance. Consequently, whitening by $\widehat S$
gives a small \emph{relative} parameter error, which implies small Hellinger
distance by Lemma~\ref{lem:geometry}.\footnote{Concretely, in the proof of
Lemma~\ref{lem:preserve} the representative is within
$\vartheta=7\nu+kg_0\le B^{-115}$ of the true pair, so whitening by
$\widehat S\succ b_0I$ multiplies the mean error by at most $b_0^{-1/2}$ and
the covariance error by at most $b_0^{-1}$, giving errors at most $B^{-65}$
and $B^{-15}$. Bounds relating the total variation distance between
Gaussians to such whitened parameter errors also appear
in~\cite{devroye2018total,arbas2023polynomial}.} This branch requires no
further exploration.

\smallskip
\noindent\emph{Refinement: the covariance has a small eigenvalue.} Find a
unit vector $v$ with $v^\top\widehat Sv\le b_0$; the corresponding component
is highly concentrated along $v$. With $\alpha=v^\top\widehat m$, create a
child whose records extend those of $u$ by $(T_u,C)$, and whose region is,
as in~\eqref{eq:region},
\[
  \mathcal R_{u'}
  =\mathcal R_u
  \ \cap\ \underbrace{\bigl\{x:\norm{T_u(x)}\le B^5\bigr\}}_{\text{ball}}
  \ \cap\ \underbrace{\bigl\{x:\abs{v^\top T_u(x)-\alpha}\le s_0B^3\bigr\}}_{\text{slab}}\,,
  \qquad s_0B^3=B^{-37}\,.
\]
The slab localizes the region along a direction of small
variance,\footnote{In the proof of Lemma~\ref{lem:preserve}, every point of
the central region $\mathcal C_i$ of the tracked component satisfies
$\abs{v^\top T_u(x)-\alpha}\le\vartheta+B^2\sqrt{b_0+\vartheta}<s_0B^3$,
since $v^\top S_i(T_u)v\le b_0+\vartheta$. The slab is therefore wide enough
to keep $\mathcal C_i$.} while the ball controls how much the coordinate
transformations can change between ancestors and descendants
(Figure~\ref{fig:refine}). When the child is processed, its fresh pilot
sample determines a new coordinate system adapted to the smaller region. This
is the recursive step. In the example, it is precisely the step from
Figure~\ref{fig:example}a to Figure~\ref{fig:example}c.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.2,
  lbl/.style={font=\small,text=black},
  pinline/.style={black!55,thin}]
  \fill[black!4] (0.9,-0.25) ellipse (2.7 and 1.85);
  \draw[densely dashed,black!55,thick] (0.9,-0.25) ellipse (2.7 and 1.85);
  \draw[black!65] (0,0) circle (2.2);
  \begin{scope}
    \clip (0.9,-0.25) ellipse (2.7 and 1.85);
    \clip (0,0) circle (2.2);
    \fill[colAd!28] (-3,0.14) rectangle (4,0.58);
  \end{scope}
  \draw[colAd,semithick] (-3.0,0.14) -- (3.95,0.14);
  \draw[colAd,semithick] (-3.0,0.58) -- (3.95,0.58);
  \filldraw[fill=colAd!75,draw=colAd] (0.45,0.36) ellipse (1.15 and 0.06);
  \fill (0.45,0.36) circle (1.4pt);
  \draw[-{Stealth[length=2.2mm]},thick] (-2.95,-1.55) -- (-2.95,-0.65)
    node[left,lbl] {$v$};
  \node[lbl,text=black!65] at (3.35,1.2) {$\mathcal R_u$};
  \node[lbl,black!70,anchor=north east] at (-1.6,-1.6) {ball};
  \node[lbl,colAd,anchor=west] at (4.0,0.36) {slab};
  \draw[pinline] (-1.15,0.40) -- (-1.45,1.35) node[above,lbl] {$\mathcal R_{u'}$};
  \draw[pinline] (0.45,0.40) -- (0.75,1.35) node[above,lbl] {$\widehat m$};
  \draw[pinline] (1.55,0.32) -- (4.0,-0.85)
    node[right,lbl,align=left] {central ellipsoid of the\\concentrated component};
\end{tikzpicture}
\caption{A refinement, drawn in the coordinates $y=T_u(x)$ (schematic, not
to scale). The child region $\mathcal R_{u'}$ (shaded) intersects the
current region $\mathcal R_u$ (dashed) with the ball $\{\norm{y}\le B^5\}$
and the slab $\{\abs{v^\top y-\alpha}\le s_0B^3\}$ normal to the
low-variance direction $v$. The slab is wide enough to contain the central
region of the concentrated component.}
\label{fig:refine}
\end{figure}



\subsubsection{Local lists: Gaussian windowing}
\label{sec:hl-window}

In this step, we focus on a particular invertible map $T$ and want to get an additive approximation guarantee for the visible under $T$ components.
\begin{layerbox}{colA}{colA}
\textbf{Lemma~\ref{lem:local} ( Informal).} \itshape On the event that the
windowed empirical moments are uniformly accurate
(Lemma~\ref{lem:uniform}), for any adaptively chosen invertible affine map
$T$, \textup{\textsc{LocalList}} returns at most $k$ parameter pairs such that, except
with probability $w^3B^{-15}$,
\begin{itemize}[leftmargin=1.4em]
  \item {\upshape(coverage)} every component visible under $T$ is recovered
  to $D$-distance $7\nu$, and
  \item {\upshape(soundness)} every returned pair is within $D$-distance
  $3\nu$ of some $z_i(T)$,
\end{itemize}
where $\nu=B^{-300}$. A call costs $n(Cdk)^{O(k)}$ operations for the pass
over the sample batch, plus $(Cdk)^{O(k)}(1+\log(B/w))^{O(1)}$ operations for
the $\Nrep=3+2\lceil\log_2(1/w)\rceil$ runs of \textup{\textsc{CrudeList}}.
\end{layerbox}

Fix $T$, and write $Y=T(X)$, so that $Y$ is distributed as
$\sum_i\lambda_i\Normal(m_i,S_i)$ with $(m_i,S_i)=z_i(T)$.
Proposition~\ref{prop:crude} recovers parameters from approximate moments of
a Gaussian measure whose components satisfy~\eqref{eq:crude-hyp}, namely
\[
  \bar S_i\preceq R^2I
  \qquad\text{and}\qquad
  \bar\lambda_i\le\exp\Bigl(-\frac{\norm{\bar m_i}^2}{2R^2}\Bigr)\,,
\]
that is, bounded covariances and weights that decay with the distance of the
mean from the origin. The law of $Y$ may violate both conditions. The key idea to to re-weight the measure with a Gaussian window. Multiplying a Gaussian mixture by a Gaussian to localize it, using the fact
that the product of two Gaussian densities is again a scaled Gaussian, is
used by Liu, Li, and Moitra~\cite{liu2022robust}: they apply such multipliers
to univariate mixtures, so that the localized mixture is well conditioned,
before reconstructing it. Similar reweighting goes back to the work of Brubaker and Vempala~\cite{brubaker2008isotropic}. 

\paragraph{Operation 1: apply a Gaussian window.}
Multiply the law of $Y$ by the window
\[
  \mathcal B(y)=\exp\Bigl(-\frac{\norm{y}^2}{2R^2}\Bigr)\,,\qquad R=B^{10}\,,
\]
which gives the measure $\bM_T$. By Lemma~\ref{lem:window}, with $A_i=(I+S_i/R^2)^{-1}$,
\[
  \bM_T=\sum_{i=1}^k\bar\lambda_i\Normal(\bar m_i,\bar S_i)\,,
  \qquad
  \bar m_i=A_im_i\,,\quad
  \bar S_i=S_iA_i\,,\quad
  \bar\lambda_i=\lambda_i\det(A_i)^{1/2}\exp\Bigl(-\frac{m_i^\top A_im_i}{2R^2}\Bigr)\,.
\]
The window achieves two things simultaneously:
\begin{itemize}[leftmargin=1.4em]
  \item \emph{Every} component of $\bM_T$ satisfies the hypotheses of
  Proposition~\ref{prop:crude}. Indeed, $0\prec A_i\preceq I$ gives
  $\bar S_i\preceq R^2I$, and $A_i\succeq A_i^2$ gives
  $\bar\lambda_i\le\exp(-\norm{\bar m_i}^2/(2R^2))$.
  \item Every \emph{visible} component retains at least half of its original
  weight and has second moment at most $16d$.
\end{itemize}

\paragraph{Operation 2: estimate moments and call \textsc{CrudeList}.}
Using the dataset $\mathcal X = \{x_1,...,x_n\}$, we can compute the windowed moments
\[
  \widehat M_j(T,v)=\frac1n\sum_{s=1}^n\mathcal B(T(x_s))\,(v^\top T(x_s))^j\,,
\]
which estimate the moments of $\bM_T$. The window makes the summands
uniformly bounded, so the estimates are accurate even when the original
mixture has arbitrarily large parameters, and Lemma~\ref{lem:uniform} shows
that they are accurate simultaneously for all affine maps $T$. Calling
\textsc{CrudeList} on these moments returns estimates
$(\widetilde m,\widetilde S)$ of the windowed parameters.

\paragraph{Operation 3: remove the window.}
The windowing transformation has the explicit inverse
\[
  m_i=(I-\bar S_i/R^2)^{-1}\bar m_i\,,
  \qquad
  S_i=\bar S_i(I-\bar S_i/R^2)^{-1}\,,
\]
since $I-\bar S_i/R^2=A_i$. It is applied to the candidates that pass the
checks $\norm{\widetilde m},\Fn{\widetilde S}\le B^{40}$ and
$I-\widetilde S/R^2\succeq I/2$, under which the inversion is stable. Note that every
visible component passes them.

\paragraph{Operation 4: amplify and prune.}
\textsc{CrudeList} is randomized, so it is run $\Nrep$ times with fresh
randomness on the same estimated moments. A majority vote keeps the
estimates that appear, within $2\nu$, in a strict majority of the runs, and
a greedy separation argument at distance $6\nu$ removes nearby duplicates. This gives
a list of at most $k$ parameter pairs that the algorithm returns.

\subsubsection{Crude lists: from moments to parameters}
\label{sec:hl-crude}

As a last step, we need a routine to convert windowed moments into a list of references, a step inspired by the classical works of \cite{kalai2010efficiently,moitra2010settling,hardt2015tight,wu2020optimal}.
\begin{layerbox}{colA}{colA}
\textbf{Proposition~\ref{prop:crude}(Informal).} \itshape Let $\bM$ be a
Gaussian mixture measure of mass at most one whose components
satisfy~\eqref{eq:crude-hyp}. Given estimates of its directional moments
through order $p=4k-2$ with additive error $\beta/20$, the randomized
algorithm \textup{\textsc{CrudeList}} queries $O(d^2)$ directions and returns at most
$J_0=10kd^2$ parameter pairs that, with probability at least $1-B^{-12}$,
satisfy soundness and coverage at $D$-distance $B^{-370}$. Coverage holds
for components of mass at least $w/2$ and second moment at most $16d$. The
algorithm uses $(Cdk)^{O(k)}(1+\log(B/w))^{O(1)}$ operations.
\end{layerbox}

Note here that the output guarantee is in parameter (additive) distance. We need all the tools developed in the previous sections to make this guarantee relative.

\begin{remark}
It is important to distinguish the different lists used by the algorithms in different parts. The above proposition returns a list of length $O(k d^2)$. However, our main result of Theorem \ref{thm:adaptive} promises a list of Gaussian references of length at most $k$. The difference is that the above proposition provides \emph{additive estimates of windowed components}. Then, the algorithm \textsc{LocalList} for a particular $T$, (after removing the window) performs multiple times the above algorithm and uses majority votes to keep at most $k$ tuples of parameters. The analysis guarantees that every surviving estimate \(z\) gives $D(z, z_i(T)) \leq 3\nu$ for some true component $i$. Then we perform this \textsc{LocalList} process at any node of the tree with the invariant that at any node, the number of reference outputs plus the number of children created are at most $k$. Then the width lemma (Lemma \ref{lem:width}) gives us a bound $k$ on the length of the final list.
\end{remark}

\paragraph{The difficulty.}
We have now reduced the problem to recovering parameters from approximate
moments. The main difficulty is that different components may be
arbitrarily close, so moment matching along different one-dimensional
projections may merge or split them differently. The algorithm therefore
needs a consistent way to associate components across projections.

\paragraph{Operation 1: choose nearby projections.}
Draw a random anchor direction $g$, uniformly on $[-1,1]^d$, and consider
the $O(d^2)$ directions
\[
  \Vg=\{g\}\cup\{g\pm\varsigma e_i\}_{i\in[d]}\cup\{g+\varsigma(e_i+e_j)\}_{i<j}\,,
  \qquad\varsigma=B^{-65}\,,
\]
as in~\eqref{eq:directions}. For every $v\in\Vg$, the projection of $\bM$
onto $v$ is a univariate Gaussian mixture. The directions are chosen close
to one another because the relative ordering of an appropriate component
statistic is then the same across all of them, with high probability
(Lemma~\ref{lem:order}).

\paragraph{Operation 2: fit each univariate mixture.}
For every $v\in\Vg$, find a univariate Gaussian subprobability
\[
  \widehat U_v=\sum_{\ell=1}^k\gamma_\ell^{(v)}\,\delta_{(a_\ell^{(v)},b_\ell^{(v)})}
\]
whose mixture $\sum_\ell\gamma_\ell^{(v)}\Normal(a_\ell^{(v)},b_\ell^{(v)})$
approximately matches the supplied moments in direction $v$ through order
$4k-2$. This is a feasibility problem for polynomial inequalities in $3k$
variables (the weights, means, and variances), solved in
Lemma~\ref{lem:scalar}. We now have a collection of univariate fits; the
question is how to combine them into multivariate estimates.

\paragraph{Operation 3: associate components across projections.}
To each univariate Gaussian $\Normal(a,b)$ attach the clipped statistic
\[
  \kappa(a,b)=\min\bigl\{\Hcap,\ (1+a)^2+b\bigr\}\,,
\]
that is, the second moment of $1+X$ for $X\sim\Normal(a,b)$, truncated at
$\Hcap=B^{100}$. In each direction, the stack $\widehat Q_v$ of $\widehat U_v$
(Definition~\ref{def:stack}) sorts the fitted components by $\kappa$,
records their cumulative weights, places the missing mass at the cap
(recall that $\bM$ is only a subprobability measure), and returns the
statistic at each cumulative mass position $t\in(0,1)$. Collect the
breakpoints of all these quantile functions and partition $(0,1)$
accordingly. On each resulting interval $I$, the tuple
\[
  \bigl(\widehat Q_v(t)\bigr)_{v\in\Vg}\,,\qquad t\in I\,,
\]
is constant. Each interval that is long enough, $\abs{I}\ge w/(20J_0)$, and
whose values stay below $B^{90}$ provides a candidate collection of
projected statistics for a single component (Figure~\ref{fig:quantiles}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=10cm,y=0.78cm,
  lbl/.style={font=\footnotesize}]
  \foreach \x in {0.25,0.5,0.55,0.85}
    \draw[black!30,densely dotted] (\x,0) -- (\x,4.45);
  \draw[black!35,densely dashed] (0,4) -- (1,4);
  \node[left,lbl] at (0,4) {$\Hcap$};
  \draw[-{Stealth[length=2mm]}] (0,0) -- (1.06,0) node[right,lbl] {$t$};
  \draw[-{Stealth[length=2mm]}] (0,0) -- (0,4.75);
  \node[below,lbl] at (0,0) {$0$};
  \node[below,lbl] at (1,0) {$1$};
  \draw[colAd,very thick] (0,1.0) -- (0.25,1.0) (0.25,2.1) -- (0.55,2.1)
                          (0.55,2.8) -- (0.85,2.8) (0.85,4.0) -- (1,4.0);
  \draw[colBd,very thick,densely dashed] (0,1.35) -- (0.25,1.35) (0.25,1.75) -- (0.5,1.75)
                          (0.5,3.2) -- (0.85,3.2) (0.85,4.0) -- (1,4.0);
  \foreach \a/\b/\c/\t in {0/0.25/colCd/{$I_1$},0.25/0.5/colCd/{$I_2$},
                           0.55/0.85/colCd/{$I_3$}}{
    \draw[\c,line width=2.4pt] (\a+0.006,-0.75) -- (\b-0.006,-0.75);
    \node[lbl,\c] at ({(\a+\b)/2},-1.2) {\t};
  }
  \draw[black!45,line width=2.4pt] (0.506,-0.75) -- (0.544,-0.75);
  \node[lbl,black!55] at (0.525,-1.2) {short};
  \draw[black!45,line width=2.4pt] (0.856,-0.75) -- (0.994,-0.75);
  \node[lbl,black!55] at (0.925,-1.2) {at cap};
  \draw[colAd,very thick] (1.10,2.9) -- (1.17,2.9) node[right,lbl,black] {$\widehat Q_v$};
  \draw[colBd,very thick,densely dashed] (1.10,2.3) -- (1.17,2.3) node[right,lbl,black] {$\widehat Q_{v'}$};
\end{tikzpicture}
\caption{Quantile matching (schematic). Stacking the components of each
univariate fit in order of $\kappa$ yields a step function $\widehat Q_v$;
two directions $v,v'\in\Vg$ are shown. Refining $(0,1)$ at all breakpoints
gives intervals on which every $\widehat Q_v$ is constant. Long intervals
($I_1,I_2,I_3$) supply candidate tuples of projected statistics, one per
component. Very short intervals, created by slightly misaligned breakpoints,
are discarded, and so is the last interval, which holds the missing mass
placed at $\Hcap>B^{90}$.}
\label{fig:quantiles}
\end{figure}

\paragraph{Operation 4: recover the multivariate parameters.}
For a true component with parameters $(\bar m,\bar S)$, the unclipped
projected statistic is the quadratic polynomial
\[
  u(v)=(1+v^\top\bar m)^2+v^\top\bar Sv=1+2v^\top\bar m+v^\top Kv\,,
  \qquad K=\bar S+\bar m\bar m^\top\,,
\]
as in~\eqref{eq:u}. Consequently, its values on the nearby directions $\Vg$
determine its linear and quadratic coefficients through the finite
differences~\eqref{eq:fd}: we first reconstruct $K$, then recover $\bar m$,
and finally set $\bar S=K-\bar m\bar m^\top$. The algorithm evaluates these
expressions with $u(v)$ replaced by the common-quantile values of the fitted
stacks on each retained interval.

\paragraph{Where heat interpolation enters.}
The quantitative interpolation estimate for the heat equation
(Lemma~\ref{lem:cut}) is the analytic ingredient that justifies
Operation~3 and goes back to \cite{kalai2010efficiently}. It yields Lemma~\ref{lem:transport}: if $Q_v$ denotes the stack
of the true projection of $\bM$ onto $v$, and the moments are accurate to
within $\beta$, then
\[
  \int_0^1\bigl|Q_v(t)-\widehat Q_v(t)\bigr|^{4k-2}\,\dd t\ \le\ (Ck)^{40k}(8\Hcap)^{4k-2}\,\beta\,.
\]
Consequently, the total length of inaccurate quantiles is small: by
Markov's inequality, for every $\eps>0$,
\[
  \Bigl|\bigl\{t\in(0,1):\ \abs{Q_v(t)-\widehat Q_v(t)}>\eps\bigr\}\Bigr|
  \ \le\ \eps^{-(4k-2)}(Ck)^{40k}(8\Hcap)^{4k-2}\,\beta\,,
\]
and Lemma~\ref{lem:quantiles} makes this simultaneous over all directions of
$\Vg$. This gives both guarantees of Proposition~\ref{prop:crude}.
\begin{itemize}[leftmargin=1.4em]
  \item \textbf{Soundness.} Every retained interval contains an accurate
  quantile, certifying that its reconstructed parameters correspond to a
  true component.
  \item \textbf{Coverage.} Every sufficiently heavy component occupies enough
  quantile mass to contain an accurate, retained quantile.
\end{itemize}

\section{The algorithms in more detail}
 In Section~\ref{sec:overview-crude}, we describe the key subroutine \textsc{CrudeList} which constructs a crude list with additive guarantees from (windowed) moments of order at most $4k-2$.
 In Section~\ref{sec:window-remove}, we study the rountine \textsc{LocalList} which passes the windowed moments to multiple copies of \textsc{CrudeList} and then performs majority vote to prune the list candidates that get additive guarantees.
 In Section~\ref{sec:overview-tree} we describe \textsc{CoarseReferences} that uses tree search in order to convert these additive guarantees into relative ones, which gives Theorem~\ref{thm:single}. Finally, in Section~\ref{sec:overview-adaptive} we explain how to combine weight thresholds to obtain Theorem~\ref{thm:adaptive}.

\subsection{\textsc{CrudeList}: a coarse list from moments}
\label{sec:overview-crude}

Our main result for this part is the following, which states that from sufficiently accurate moments of a Gaussian mixture (of order at most $p = 4k-2$), we can efficiently construct a short list of approximate component parameters that satisfy soundness (i.e., each member of the list is close to some true component) and coverage (i.e., any heavy true component near the origin has a representative in the list).

The mixture models for which this algorithm will apply will satisfy some conditions that at first sight may look weird. In particular, we will assume that the weights of the components are upper bounded by a particular quantity as in \eqref{eq:constants}. However, this will become clear in the next section where we will apply this subroutine to get actual algorithm. In that part, we will employ this Proposition to a Gaussian mixture model whose density is multiplied by a Gaussian window $y \mapsto \exp(-\|y\|^2/2R^2)$ for some parameter $R$.

To set up the stage, let us fix a weight threshold $w\in(0,1]$ and a precision parameter $B\ge C_*dk$, where $C_*$ is a sufficiently large absolute constant. Throughout Sections~\ref{sec:overview}--\ref{sec:single}, we set
\begin{equation}\label{eq:constants}
    p\triangleq4k-2\,,\qquad R\triangleq B^{10}\,,\qquad\Hcap\triangleq B^{100}\,,\qquad\beta\triangleq wB^{-3000k}\,,\qquad\nu\triangleq B^{-300}\,.
\end{equation}
Here $p$ is the highest order of the moments that we use, $R$ will be the radius of the Gaussian window, $\Hcap$ is a clipping level, $\beta$ is the required accuracy of the moments, and $\nu$ is the accuracy of the estimates obtained at a single node of the tree search. All parameters are collected in Table~\ref{tab:params}.

\begin{proposition}[Crude list from $4k-2$ (windowed) moment estimates]\label{prop:crude}
    Let $\bM=\sum_{i=1}^k\bar\lambda_i\Normal(\bar m_i,\bar S_i)$ be a nonnegative measure on $\R^d$ of mass at most one such that, for each $i$,
    \begin{equation}\label{eq:crude-hyp}
        0\preceq\bar S_i\preceq R^2I\,,\qquad\bar\lambda_i\le\exp\Bigl(-\frac{\norm{\bar m_i}^2}{2R^2}\Bigr)\,.
    \end{equation}
    Suppose that for every $\norm{v}\le3\sqrt d$ and $0\le j\le p$ we have access to an estimate of $\int(v^\top y)^j\,\dd\bM(y)$ with additive error at most $\beta/20$. Then there is a randomized algorithm (Algorithm~\ref{alg:crude}) that queries $O(d^2)$ directions and returns a list $\mathcal L$ of at most $J_0\triangleq10kd^2$ parameter pairs. With probability at least $1-B^{-12}$, the following hold simultaneously:
    \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
        \item \textbf{Soundness}: for every $z\in\mathcal L$ there is an $i$ with $\bar\lambda_i>0$ and $D(z,(\bar m_i,\bar S_i))\le B^{-370}$;
        \item \textbf{Coverage}: for every $i$ with $\bar\lambda_i\ge w/2$ and $\norm{\bar m_i}^2+\tr(\bar S_i)\le16d$, there is a $z\in\mathcal L$ with $D(z,(\bar m_i,\bar S_i))\le B^{-370}$.
    \end{enumerate}
    The number of operations is at most $(Cdk)^{O(k)}(1+\log(B/w))^{O(1)}$.
\end{proposition}

Let us explain the statement in more detail. The reader should think of $\bM$ as the unknown mixture multiplied by the Gaussian window $\exp(-\norm{y}^2/(2R^2))$ (in some coordinate system $T$). This is exactly how the proposition is used in Section~\ref{sec:single} (see Lemma~\ref{lem:window}), and this is the reason why we work with measures of mass at most one. The two conditions on the components come from this window: the window caps every covariance at $R^2I$, and it damps the mass of a component exponentially in the squared norm of its mean. Apart from these two conditions, the components are arbitrary. The algorithm accesses $\bM$ only through its moments of order at most $p=4k-2$ in directions $v$ of norm at most $3\sqrt d$. In other words, this result shows that efficient moment estimation can be used to obtain a short crude list of estimates.

The list $\mathcal L$ has at most $J_0=10kd^2$ candidate pairs with the properties that (i) every candidate is within $B^{-370}$ of a component of positive weight (soundness), and (ii) every component with heavy weight (i.e., an important component for density estimation) is approximated by some member of the list (coverage). Both guarantees are additive in the parameter metric $D$. Note that an additive error of $B^{-370}$ carries little information about a component whose covariance has eigenvalues much smaller than $B^{-370}$. Converting the additive guarantee into a relative one is the purpose of the tree search of Section~\ref{sec:overview-tree}. We now describe the algorithm behind Proposition~\ref{prop:crude}, and justify its main design decisions.

\paragraph{Reading off parameters from projections.}
Fix a component with parameters $(\bar m,\bar S)$ and a direction $v\in\R^d$. If $Y\sim\Normal(\bar m,\bar S)$, the projection $v^\top Y$ is the scalar Gaussian $\Normal(v^\top\bar m,v^\top\bar Sv)$. Let
\begin{equation}\label{eq:u}
    K\triangleq\bar S+\bar m\bar m^\top\,,\qquad u(v)\triangleq\E_{Y\sim\Normal(\bar m,\bar S)}(1+v^\top Y)^2=1+2v^\top\bar m+v^\top Kv\,.
\end{equation}
Thus $u$ is a quadratic polynomial in the direction $v$, and its coefficients encode $\bar m$ and $K$, and hence also $\bar S=K-\bar m\bar m^\top$. If we could evaluate $u$ for the same component at a few nearby directions, finite differences would recover its parameters. Our plan is to read off these values while working with projections of the mixture in various directions $v$. This approach is inspired by the foundational work of Moitra and Valiant~\cite{moitra2010settling}, which had to deal with similar challenges: if we fit a univariate mixture in each of several nearby directions, a fitted scalar mixture may split a component into nearby pieces or merge nearby components. Consequently, the second fitted component in one direction need not correspond to the second fitted component in another direction.

\paragraph{Nearby directions.}
The central problem thus becomes to obtain consistent values of the quadratic function $u_i(v)$ of each component $i\in[k]$ at enough nearby directions. Since we want to recover $O(d^2)$ entries for each component, we have to perform $O(d^2)$ projections. The algorithm chooses a random base direction $g\sim\mathrm{Unif}([-1,1]^d)$ and uses the nearby directions
\begin{equation}\label{eq:directions}
    \Vg\triangleq\{g\}\cup\{g\pm\varsigma e_i:1\le i\le d\}\cup\{g+\varsigma(e_i+e_j):1\le i<j\le d\}\,,\qquad\varsigma\triangleq B^{-65}\,.
\end{equation}
Here $\varsigma$ is a very small step. Every $v\in\Vg$ satisfies $\norm{v}\le3\sqrt d$. For any $v\in\Vg$, projecting $\bM$ onto $v$ gives the scalar mixture
\begin{equation}
    \sum_{i=1}^k\bar\lambda_i\,\Normal\bigl(v^\top\bar m_i,\;v^\top\bar S_iv\bigr)\,.
\end{equation}
The algorithm fits a scalar Gaussian mixture with at most $k$ components to the supplied moments, which amounts to solving polynomial inequalities in $3k$ variables of degree $O(k)$ (Lemma~\ref{lem:scalar}).

\paragraph{Ordering the fits by a statistic.}
The question is how to combine the one-dimensional (projected) components that we recover for each $v$ in order to get the high-dimensional objects. Note that if we combine values from different true components, finite differences can produce completely incorrect parameters. The key idea is to use a particular statistic to avoid these problems. In direction $v$, the fitted scalar mixture contains components $\gamma_\ell\,\Normal(a_\ell,b_\ell)$. For each of them, we compute the number $(1+a_\ell)^2+b_\ell$, and we sort the fitted components by this number. Thus for each $v$ we get a natural ordering of the fitted components. More formally, for a scalar Gaussian $\Normal(a,b)$ define the statistic
\begin{equation}
    \kappa(a,b)\triangleq\min\bigl\{\Hcap,(1+a)^2+b\bigr\}\,.
\end{equation}
Before clipping, this is the expectation of $(1+X)^2$ for $X\sim\Normal(a,b)$. In particular, the statistic of the projection of $\Normal(\bar m,\bar S)$ onto $v$ is $\min\{\Hcap,u(v)\}$. We will use the order induced by $u(v)$ to couple the projections, then recover the coefficients of $u$ from the coupled values. Clipping keeps the statistic, and hence the transport bound below, bounded: the true projection may contain light components with huge means, whose statistics would otherwise be huge. It also ensures that the components below any level of the statistic have bounded means, as required by the interpolation argument behind Lemma~\ref{lem:transport}. The ordered fits are encoded as follows.

\begin{definition}[$\kappa$-law and stack]\label{def:stack}
    Let $U=\sum_\ell\gamma_\ell\,\delta_{(a_\ell,b_\ell)}$ be a nonnegative measure on $\R\times[0,\infty)$ with finitely many atoms and total mass $\sum_\ell\gamma_\ell\le1$. The \emph{$\kappa$-law} of $U$ is the probability measure on $[0,\Hcap]$ given by
    \begin{equation}
        P_U\triangleq\sum_\ell\gamma_\ell\,\delta_{\kappa(a_\ell,b_\ell)}+\Bigl(1-\sum_\ell\gamma_\ell\Bigr)\delta_{\Hcap}\,.
    \end{equation}
    The \emph{stack} of $U$ is the quantile function of $P_U$,
    \begin{equation}
        Q_U(t)\triangleq\inf\bigl\{x\in[0,\Hcap]:P_U([0,x])\ge t\bigr\}\,,\qquad t\in(0,1)\,.
    \end{equation}
    The \emph{breakpoints} of $Q_U$ are the values in $(0,1)$ of the distribution function $x\mapsto P_U([0,x])$ at the atoms of $P_U$.
\end{definition}

\noindent In particular, $Q_U$ is a nondecreasing step function, it has at most as many breakpoints as $U$ has atoms, and it is constant on every open interval of $(0,1)$ that avoids its breakpoints.

\begin{remark}
The common ordering lemma guarantees, with high probability, that the order of the true components is identical throughout our collection of nearby directions. Therefore, by fixing the same quantile \(t\) in the evaluation of $Q_U$ across directions, \emph{we obtain evaluations of the same polynomial.} However, we only have access to an approximations of $Q_U$. This is handled in the next lemma.    
\end{remark}

\paragraph{The key estimate.}
The difficulty is that approximate moments do not pin down the individual components of a scalar mixture when some of them are close. We instead order each fit by the statistic $\kappa$ of its components and couple the ordered laws by a common quantile $t\in(0,1)$. Two observations make this work.
\begin{itemize}[leftmargin=*,itemsep=2pt]
    \item For a random base direction $g$, the true components appear in the same order in all directions of a small neighborhood of $g$ (Lemma~\ref{lem:order}). Hence the true component that occupies the quantile $t$ is the same in all these directions.
    \item The key estimate, Lemma~\ref{lem:transport} below, bounds the $p$th moment of the discrepancy in this coupling \emph{linearly} in the moment error. Consequently the mass of inaccurate quantiles is small relative to $w$, even for arbitrarily small $w$.
\end{itemize}

\begin{lemma}[Quantiles are controlled by moments]\label{lem:transport}
    Let $U,V$ be nonnegative measures of mass at most one, each supported on at most $k$ pairs $(a,b)\in\R\times[0,\Hcap]$. Suppose that the raw moments of the corresponding Gaussian mixtures $\int\Normal(a,b)\,\dd U(a,b)$ and $\int\Normal(a,b)\,\dd V(a,b)$ agree to within $\eps_0$ through order $p$, including order zero. Then their stacks satisfy
    \begin{equation}\label{eq:transport}
        \int_0^1\abs{Q_U(t)-Q_V(t)}^p\,\dd t\le(Ck)^{40k}(8\Hcap)^p\,\eps_0\,.
    \end{equation}
\end{lemma}

\noindent We apply Lemma~\ref{lem:transport} with $U$ the fitted scalar mixture and $V$ the true projection of $\bM$, in each direction of $\Vg$. Summing over directions and applying Markov's inequality shows that, outside a set of quantiles of measure much smaller than $w$, all fitted stacks are simultaneously accurate (Lemma~\ref{lem:quantiles}). Thus, for almost every quantile $t$, all the fitted projections are simultaneously accurate. The order $p=4k-2$ is exactly what the proof of Lemma~\ref{lem:transport} requires: the two mixtures have at most $2k$ distinct parameter pairs in total, and Lemma~\ref{lem:cut} interpolates across a cut of $s\le2k$ such pairs with a polynomial of degree $2s-2\le p$. The proof of Lemma~\ref{lem:transport} is given in Section~\ref{sec:crude-transport}.

\paragraph{Reconstruction.}
The main idea is that each quantile $t$ gives us a candidate high-dimensional Gaussian component. Since the fitted quantile functions are piecewise constant, there are only finitely many distinct candidates. In order to compute the parameters, we use the expressions
\begin{equation}\label{eq:fd}
    \begin{aligned}
        K_{aa}&=\frac{u(g+\varsigma e_a)+u(g-\varsigma e_a)-2u(g)}{2\varsigma^2}\,,\\
        K_{ab}&=\frac{u(g+\varsigma(e_a+e_b))-u(g+\varsigma e_a)-u(g+\varsigma e_b)+u(g)}{2\varsigma^2}\qquad(a<b)\,,\\
        (\bar m)_a&=\frac{u(g+\varsigma e_a)-u(g-\varsigma e_a)}{4\varsigma}-(Kg)_a\,,\qquad\bar S=K-\bar m\bar m^\top\,,
    \end{aligned}
\end{equation}
where $a,b\in[d]$ are coordinate indices. Expansion of $u(v)=1+2v^\top\bar m+v^\top Kv$ verifies that these identities hold exactly for the true quadratic $u$. The algorithm evaluates them with $u(v)$ replaced by the common-quantile values of the fitted stacks.

\begin{boxedalg}{\textsc{CrudeList}: crude list from moments, Proposition~\ref{prop:crude}}\label{alg:crude}
\textbf{Input:} estimates $\widehat M_j(v)$ of $\int(v^\top y)^j\,\dd\bM(y)$ for $\norm{v}\le3\sqrt d$ and $0\le j\le p$, with additive error at most $\beta/20$; $w\in(0,1]$ and $B\ge C_*dk$.\\
\textbf{Output:} a list $\mathcal L$ of at most $J_0=10kd^2$ pairs in $\R^d\times\Sym_d$.\\
\textbf{Parameters:} $p,R,\Hcap,\beta$ as in Eq.~\eqref{eq:constants}, and $\varsigma=B^{-65}$.
\begin{enumerate}
    \item \textbf{Directions}: draw $g$ uniformly on $[-1,1]^d$, and form $\Vg$ as in Eq.~\eqref{eq:directions}.
    \item \textbf{Scalar fits}: for each $v\in\Vg$, fit a Gaussian subprobability $\widehat U_v=\sum_\ell\gamma_\ell\,\delta_{(a_\ell,b_\ell)}$ on $\R$, with at most $k$ components and variances at most $9dR^2$, to the estimates $(\widehat M_j(v))_{j\le p}$ (Lemma~\ref{lem:scalar}).
    \item \textbf{Stacks}: for each $v\in\Vg$, let $\widehat Q_v$ be the stack of $\widehat U_v$ (Definition~\ref{def:stack}). That is, push the weights of the fit forward by $\kappa$, add the missing mass at $\Hcap$, and take the quantile function.
    \item \textbf{Common quantiles}: break the interval $(0,1)$ at the union of the breakpoints of the functions $\widehat Q_v$, $v\in\Vg$. On each resulting interval $I$ the tuple $\theta=(\widehat Q_v(t))_{v\in\Vg}$ does not depend on $t\in I$. Discard $I$ if $\abs{I}<w/(20J_0)$ or $\max_v\theta_v>B^{90}$.
    \item \textbf{Finite differences}: on each remaining interval, evaluate the expressions~\eqref{eq:fd} with $u(v)$ replaced by $\theta_v$, and write the results as $\widehat K,\widetilde m,\widetilde S$. Add $(\widetilde m,\widetilde S)$ to $\mathcal L$ if $\max\{\norm{\widetilde m},\Fn{\widetilde S}\}\le B^{40}$.
    \item Return $\mathcal L$.
\end{enumerate}
\end{boxedalg}

\noindent Each fitted law in step 3 has at most $k$ atoms besides the padding, so each $\widehat Q_v$ has at most $k$ breakpoints. Hence step 4 yields at most $1+k\abs{\Vg}\le J_0$ intervals, and the returned list has at most $J_0$ pairs. The queried directions are the $\abs{\Vg}=O(d^2)$ elements of $\Vg$. The proof of Proposition~\ref{prop:crude} is given in Section~\ref{sec:crude}.

\subsection{\textsc{LocalList}: Handling the Gaussian window}
\label{sec:window-remove}
We apply Proposition~\ref{prop:crude} in adaptively chosen affine coordinates $T$. The transformations $T$ are found via tree search and this is discussed in the next section. For now let us focus on an invertible affine map $T$. Let $\bM_T$ be the law of $T(X)$, $X\sim\cM$, multiplied by the Gaussian window
\begin{equation}
    \mathcal B(y)\triangleq\exp\Bigl(-\frac{\norm{y}^2}{2R^2}\Bigr)\,,\qquad\text{that is,}\qquad\int f\,\dd\bM_T=\E_{X\sim\cM}\bigl[\mathcal B(T(X))\,f(T(X))\bigr]\,.
\end{equation}
The window preserves the Gaussian form of each component and produces exactly the hypotheses of Proposition~\ref{prop:crude} (Lemma~\ref{lem:window}), which addresses the second challenge of Section~\ref{sec:overview-structure}. We work throughout with unnormalized moments, including the zeroth moment. This avoids dividing by the mass of a window chosen adaptively. Moreover, the windowed moments can be estimated from a single batch of samples simultaneously for all affine maps $T$ (Lemma~\ref{lem:uniform}), so one batch is reused across the whole search. After applying Proposition~\ref{prop:crude}, we remove the effect of the window on the parameters explicitly.

\begin{boxedalg}{\textsc{LocalList}: estimates at one node, Lemma~\ref{lem:local}}\label{alg:local}
\textbf{Input:} an invertible affine map $T$; the shared batch $\mathcal X=(X_1,\ldots,X_n)$; $w\in(0,1]$ and $B\ge C_*dk$.\\
\textbf{Output:} at most $k$ pairs in $\R^d\times\Sym_d$, estimating the parameters of the components in the coordinates $T$.\\
\textbf{Parameters:} $p,R,\nu$ as in Eq.~\eqref{eq:constants}, the window $\mathcal B$, and the odd number of runs $\Nrep=3+2\lceil\log_2(1/w)\rceil$.
\begin{enumerate}
    \item \textbf{Windowed moments}: compute $\widehat M_j(T,v)=\frac1n\sum_{s=1}^n\mathcal B(T(X_s))\,(v^\top T(X_s))^j$ for $\norm{v}\le3\sqrt d$ and $0\le j\le p$. This takes one pass over $\mathcal X$, which accumulates the windowed monomials of $T(X_s)$ through degree $p$.
    \item \textbf{Repeated crude lists}: for each run $r=1,\ldots,\Nrep$:
    \begin{enumerate}
        \item $\mathcal L_r\gets\textsc{CrudeList}(\widehat M(T,\cdot);w,B)$ (Algorithm~\ref{alg:crude}), with fresh randomness;
        \item keep $(\widetilde m,\widetilde S)\in\mathcal L_r$ only if $\norm{\widetilde m},\Fn{\widetilde S}\le B^{40}$ and $I-\widetilde S/R^2\succeq I/2$;
        \item \textbf{remove the window}: replace each kept $(\widetilde m,\widetilde S)$ by $\bigl((I-\widetilde S/R^2)^{-1}\widetilde m,\;\widetilde S(I-\widetilde S/R^2)^{-1}\bigr)$.
    \end{enumerate}
    \item \textbf{Majority vote}: let $\mathcal K$ be the set of estimates $z$ such that a strict majority of the runs, including the run of $z$, contain an estimate within $D$-distance $2\nu$ of $z$.
    \item \textbf{Separation}: let $\mathcal S$ be a maximal subset of $\mathcal K$ with pairwise $D$-distances greater than $6\nu$, chosen greedily. If $\abs{\mathcal S}>k$, abort. Return $\mathcal S$.
\end{enumerate}
\end{boxedalg}

\subsection{\textsc{CoarseReferences}: From additive to relative accuracy via tree search}
\label{sec:overview-tree}

The big question is how to turn an algorithm that works for bounded mixtures with additive accuracy into an algorithm that works for arbitrary mixtures with Hellinger accuracy.
The algorithm explores a tree of nodes, level by level. Each node carries a convex region $\mathcal R\subseteq\R^d$, initially $\R^d$, and performs the following operations.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*,itemsep=2pt]
    \item It draws a fresh sample, keeps the points that lie in $\mathcal R$, and uses them to choose an affine coordinate system $T$ (Lemma~\ref{lem:frame}).
    \item It applies Proposition~\ref{prop:crude} to the windowed moments of the shared batch in the coordinates $T$ and removes the effect of the window. This gives a short list of estimates of the parameters of the components in these coordinates (Lemma~\ref{lem:local}).
    \item It discards the estimates that are inconsistent with the clusters recorded at its ancestors, and groups the remaining estimates into clusters.
    \item For each cluster with representative $(\widehat m,\widehat S)$: if $\widehat S\succ b_0I$, it outputs the corresponding Gaussian. Otherwise it creates a child whose region is $\mathcal R$ intersected with a ball and with a thin slab orthogonal to a direction in which $\widehat S$ is small.
\end{enumerate}
Three properties of the search drive the proof. First, no heavy component is lost: along a suitable path of the tree, the central region of the component stays inside the region of the node, so the component remains in view (Lemma~\ref{lem:preserve}). Second, the tree is narrow: the consistency checks ensure that distinct clusters at the same level track distinct components, so there are at most $k$ clusters per level (Lemma~\ref{lem:width}). Third, the tree is shallow: every refinement removes more than half of the volume of a convex body in the latent standard Gaussian coordinates of some component, and a body that is charged always has volume at least $\upsilon$ (Lemma~\ref{lem:depth}). When a cluster finally outputs a reference, its covariance estimate exceeds $b_0I$, while the additive error of its representative is much smaller than $b_0$. This is how the additive guarantee becomes a relative one.

\paragraph{Pseudocode.}
Algorithm~\ref{alg:tree} gives the complete tree search.

\begin{boxedalg}{\textsc{CoarseReferences}: tree search, Theorem~\ref{thm:single}}\label{alg:tree}
\textbf{Input:} $w\in(0,1]$ and $B\ge C_*dk$; a shared batch $\mathcal X=(X_1,\ldots,X_n)$ with $n$ as in Eq.~\eqref{eq:batch}; sample access to $\cM$ for additional samples.\\
\textbf{Output:} a list $\mathcal H$ of at most $k$ non-singular Gaussian densities.\\
\textbf{Parameters:} $g_0=B^{-120}$, $b_0=B^{-100}$, $s_0=B^{-40}$, $r_\star=B^3/w$, $\upsilon=w^5B^{-40}$, $N=\lceil B^{12}(1+\lceil\log_2(1/w)\rceil)/w\rceil$, and $\Dmax=1+k\bigl(1+\lceil\log_2((2r_\star)^d/\upsilon)\rceil\bigr)$.
\begin{enumerate}
    \item \textbf{Initialize}: $\mathcal H\gets\emptyset$. Level $1$ consists of the root, with region $\mathcal R=\R^d$ and no records.
    \item For levels $\ell=1,\ldots,\Dmax$, and for each node of level $\ell$, with region $\mathcal R$ and records $(T_a,C_a)_a$:
    \begin{enumerate}
        \item \textbf{Pilot}: draw $N$ fresh samples from $\cM$ and retain those in $\mathcal R$. If the retained points do not span $\R^d$ affinely, discard the node and continue.
        \item \textbf{Coordinates}: let $T$ be an affine map sending the retained points into $[-2,2]^d$, with $0,e_1,\ldots,e_d$ among their images (Lemma~\ref{lem:frame}, computed via \cite{awerbuch2004adaptive}).
        \item \textbf{Local list}: $\mathcal L\gets\textsc{LocalList}(T;\mathcal X,w,B)$ (Algorithm~\ref{alg:local}).
        \item \textbf{Consistency}: keep $z\in\mathcal L$ only if it satisfies Eq.~\eqref{eq:consistency} for every proper ancestor $a$.
        \item \textbf{Clustering}: form the connected components of the graph on the kept estimates with edges at $D$-distance at most $g_0$, and choose a representative $(\widehat m,\widehat S)$ in each cluster $C$.
        \item \textbf{Termination or refinement}: for each cluster $C$, if $\widehat S\succ b_0I$, add the law of $T^{-1}(Y)$, $Y\sim\Normal(\widehat m,\widehat S)$, to $\mathcal H$; the branch ends. Otherwise choose a unit vector $v$ with $v^\top\widehat Sv\le b_0$, put $\alpha\triangleq v^\top\widehat m$, and create a child at level $\ell+1$ with records $(T_a,C_a)_a$ and $(T,C)$, and with region~\eqref{eq:region}.
    \end{enumerate}
    If more than $k$ clusters were formed at level $\ell$, abort.
    \item Return $\mathcal H$ if $\abs{\mathcal H}\le k$, and $\emptyset$ otherwise. Children at level $\Dmax+1$ are discarded, and an aborted call returns $\emptyset$.
\end{enumerate}
\end{boxedalg}

In the consistency step, write $T_a\circ T^{-1}(y)=A_ay+c_a$ and
\begin{equation}
    \Psi_a(m,S)\triangleq(A_am+c_a,\,A_aSA_a^\top)\,.
\end{equation}
Thus $\Psi_a$ translates parameters from the current coordinates into those of the ancestor $a$. An estimate $z\in\mathcal L$ is kept only if
\begin{equation}\label{eq:consistency}
    D\bigl(\Psi_a(z),C_a\bigr)\le g_0/4\qquad\text{for every proper ancestor }a\,.
\end{equation}
The region of the child created from a cluster with representative $(\widehat m,\widehat S)$, unit vector $v$ and $\alpha=v^\top\widehat m$ is
\begin{equation}\label{eq:region}
    \mathcal R'\triangleq\mathcal R\cap\bigl\{x:\norm{T(x)}\le B^5,\ \abs{v^\top T(x)-\alpha}\le s_0B^3\bigr\}\,.
\end{equation}
A unit vector $v$ as in the refinement step is found by symmetric elimination on $\widehat S-b_0I$, by lifting from the Schur complement at the first nonpositive pivot. On the success event of Theorem~\ref{thm:single}, no call aborts.

The precise analysis of the tree search is given in Section~\ref{sec:single}.

\subsection{Combining weight thresholds}
\label{sec:overview-adaptive}

As discussed in the introduction, a component of weight $\lambda_i$ contributes at most $\tau$ to the quantity $\mathcal E_L$ once its closest reference is within Hellinger distance $C_0^{-1}(\tau/\lambda_i)^{1/L}$. Thus light components only need coarse references, while heavy components need more accurate ones. We implement this tradeoff without knowing the weights. For integers $0\le j\le J_\tau\triangleq\lfloor\log_2(1/\tau)\rfloor$ take
\begin{equation}\label{eq:schedule}
    w_j\triangleq2^j\tau\,,\qquad\xi_j\triangleq2^{-j}/400\,,\qquad B_02^{j/L}\le B_j<2B_02^{j/L}\,,\qquad n_j\triangleq\bigl\lceil\tau^{-2}B_0^{7000k}2^{-j}\bigr\rceil\,,
\end{equation}
where $B_j$ is a power of two. We run Theorem~\ref{thm:single} at each $(w_j,B_j,\xi_j)$ with an independent batch of size $n_j$ and fresh pilots. Let us explain this schedule.
\begin{itemize}[leftmargin=*,itemsep=2pt]
    \item The weight thresholds $w_j$ are the powers of two times $\tau$, up to one. Hence every component of weight at least $\tau$ has a scale $j$ with $w_j\le\lambda_i<2w_j$.
    \item The precision $B_j$ is at least $B_0\ge C_*dk$, as required by Theorem~\ref{thm:single}. It grows with the weight, but only like $2^{j/L}$, so that heavier components receive more accurate references.
    \item The failure parameters $\xi_j$ are summable.
    \item The batch sizes $n_j$ decrease geometrically, so the total size of the batches is dominated by the lightest scale $j=0$.
    \item The batch size required by Theorem~\ref{thm:single} at scale $j$ is of order $w_j^{-2}B_j^{6120k}$, up to factors polynomial in $d$ and $j$. Here $w_j^{-2}$ decreases like $2^{-2j}$, while $B_j^{6120k}$ increases like $2^{6120kj/L}$. The condition $L\ge10^4k$ makes $6120k/L<1$, so the required batch size decreases faster than $n_j$. Thus a small weight threshold is never combined with a large precision.
\end{itemize}
The pooled lists may contain several references for the same component. The pruning step keeps one reference per component, preferring references from larger precisions.

\begin{boxedalg}{\textsc{AdaptiveReferences}: weight-adaptive references, Theorem~\ref{thm:adaptive}}\label{alg:adaptive}
\textbf{Input:} sample access to $\cM$; the dimension $d$, the number of components $k$, $\tau\in(0,1/k]$, $L\ge10^4k$ and $B_0\ge C_*dk$.\\
\textbf{Output:} a list $\mathcal H$ of at most $k$ non-singular Gaussians.
\begin{enumerate}
    \item \textbf{Weight scales}: for $j=0,1,\ldots,J_\tau$, with $w_j,B_j,n_j$ as in Eq.~\eqref{eq:schedule}:
    \begin{enumerate}
        \item draw a fresh batch $\mathcal X_j$ of $n_j$ samples;
        \item $\mathcal H_j\gets\textsc{CoarseReferences}(w_j,B_j;\mathcal X_j)$ (Algorithm~\ref{alg:tree});
        \item add each $h\in\mathcal H_j$, tagged with $B_j$, to the pool.
    \end{enumerate}
    \item \textbf{Pruning}: $\mathcal H\gets\emptyset$. For each $(h,B_j)$ in the pool, in decreasing order of $B_j$: if $\HH(h,h')>2B_j^{-5}$ for every $h'\in\mathcal H$, add $h$ to $\mathcal H$.
    \item Return $\mathcal H$ if $\abs{\mathcal H}\le k$, and $\emptyset$ otherwise.
\end{enumerate}
\end{boxedalg}

\noindent The analysis is given in Section~\ref{sec:adaptive}.

\section{\textsc{CrudeList}: Proof of Proposition~\ref{prop:crude}}
\label{sec:crude}

\newcommand{\crudeclaim}[2]{%
  \par\smallskip\noindent\textbf{Claim #1.}\enspace\emph{#2.}\enspace\ignorespaces}

Throughout this section,
$\bM=\sum_{i=1}^k\bar\lambda_i\Normal(\bar m_i,\bar S_i)$ satisfies the
hypotheses of Proposition~\ref{prop:crude}, and $g$, $\Vg$, $\widehat U_v$, $\widehat Q_v$
and $\theta(I)$ are as in Algorithm~\ref{alg:crude}. Component $i$ is called
\emph{positive-weight} if $\bar\lambda_i>0$. As in~\eqref{eq:u}, each
component is associated with the quadratic statistic
\[
    u_i(v)\triangleq\E_{Y\sim\Normal(\bar m_i,\bar S_i)}(1+v^\top Y)^2
          =1+2v^\top\bar m_i+v^\top K_iv\,,
    \qquad K_i\triangleq\bar S_i+\bar m_i\bar m_i^\top\,.
\]
The projection of component $i$ onto $v$ is $\Normal(v^\top\bar m_i,v^\top\bar S_iv)$.
Its statistic is $\min\{\Hcap,u_i(v)\}$, since
$(1+v^\top\bar m_i)^2+v^\top\bar S_iv=u_i(v)$.

\paragraph{What the algorithm computes.}
For each $v\in\Vg$, the algorithm fits a scalar mixture $\widehat U_v$ to the
projected moments and forms its stack $\widehat Q_v$ using the recovered parameters and the statistics. We have already discussed how to create the stack: Recall that, to construct the stack,
we sort the fitted components in increasing order of $\kappa(a_\ell,b_\ell)$
and assign to each component a horizontal block of length $\gamma_\ell$
(its estimated weight) and height $\kappa(a_\ell,b_\ell)$ (its estimated
statistic). Any remaining mass is assigned height $\Hcap$. To visualize the construction, we refer to Figure~\ref{fig:stack-construction}.

The algorithm considers the union of all breakpoints of all  $\widehat Q_v$. These points partition $(0,1)$. We call the resulting open intervals the
\emph{fitted intervals}. On each fitted interval $I$, the tuple
$\theta(I)=(\widehat Q_v(t))_{v\in\Vg}$ does not depend on $t\in I$. The
algorithm treats $\theta(I)$ as the values $(u_i(v))_{v\in\Vg}$ of a single
component. Evaluating the finite differences~\eqref{eq:fd} on these values
gives a candidate pair $(\widetilde m,\widetilde S)$. 
If $\theta(I)$ were \emph{exactly} the tuple $(u_i(v))_{v\in\Vg}$ of a
component $i$, then~\eqref{eq:fd} would return $(\bar m_i,\bar S_i)$ exactly.
The proof shows that this holds approximately.

\providecolor{gone}{HTML}{3B6FB6}
\providecolor{gtwo}{HTML}{C8423B}
\providecolor{gthree}{HTML}{7B4BA0}
\providecolor{fitc}{HTML}{2E8B57}
\begin{figure}[tbp]
\centering

\caption{Construction of the stack. (a)~A fitted scalar mixture $\widehat
U_v=\sum_\ell\gamma_\ell\,\delta_{(a_\ell,b_\ell)}$ with weights, means and
variances $(\gamma_\ell,a_\ell,b_\ell)$ equal to $(0.30,\,-3.0,\,0.6)$, $(0.35,\,0.4,\,0.3)$, $(0.20,\,1.6,\,0.5)$; the green curve is
the Gaussian mixture $\sum_\ell\gamma_\ell\Normal(a_\ell,b_\ell)$ and the dashed
curves are its components. Its total mass is $0.85$. Each component gets
the statistic $\kappa_\ell=\kappa(a_\ell,b_\ell)=(1+a_\ell)^2+b_\ell$, which is
$\E(1+X)^2$ for $X\sim\Normal(a_\ell,b_\ell)$ (none is clipped here).
(b)~The stack $\widehat Q_v$: the components are sorted by $\kappa$, and each
receives a block of width $\gamma_\ell$ and height $\kappa_\ell$; the missing
mass $0.15$ receives height $\Hcap$ (axis broken). The thick line is the
step function $t\mapsto\widehat Q_v(t)$ on $(0,1)$, the quantile function of
the $\kappa$-law of $\widehat U_v$. The order by $\kappa$ need not be the order
by mean: the leftmost component $\ell=1$ has the large value
$\kappa_1=4.60$ because $(1+a_1)^2$ is large, so its block sits in the
middle of the stack.}
\label{fig:stack-construction}
\end{figure}

\subsection{Reduction to quadratic reconstruction}
\label{sec:crude-reconstruction}

Fix a Gaussian $\Normal(\bar m,\bar S)$, and let $K$ and $u$ be as
in~\eqref{eq:u}. For every increment $z\in\R^d$,
\[
    u(g+z)-u(g)=2z^\top(\bar m+Kg)+z^\top Kz\,.
\]
Apply this identity with $z=\pm\varsigma e_a$ and
$z=\varsigma(e_a+e_b)$. The second differences in~\eqref{eq:fd} then return
the entries of $K$, and the centered first differences return the coordinates
of $\bar m+Kg$. Thus~\eqref{eq:fd} is exact for the true quadratic. The
algorithm applies~\eqref{eq:fd} to approximate values instead. Since the
finite differences divide by $\varsigma^2=B^{-130}$, the values must be much
more accurate than the parameters we want. The next lemma quantifies this.

\begin{lemma}[Stability of quadratic reconstruction]\label{lem:lift}
Fix a Gaussian $\Normal(\bar m,\bar S)$, and let $K$ and $u$ be as
in~\eqref{eq:u}.
    Fix $g\in[-1,1]^d$, and let $\theta=(\theta_v)_{v\in\Vg}$ be real numbers
    such that
    \[
        \delta\triangleq\max_{v\in\Vg}\abs{\theta_v-u(v)}\le B^{-550}.
    \]
    Let $\widehat K$, $\widetilde m$ and $\widetilde S=\widehat K-\widetilde m\widetilde m^\top$
    be obtained from~\eqref{eq:fd} with $\theta_v$ in place of $u(v)$. If
    $\min\{\norm{\bar m},\norm{\widetilde m}\}\le B^{40}$, then
    \[
       D\bigl((\widetilde m,\widetilde S),(\bar m,\bar S)\bigr)
       =\norm{\widetilde m-\bar m}+\Fn{\widetilde S-\bar S}\le B^{-370}.
    \]
\end{lemma}

The proof of this lemma follows immediately from the finite-difference formulas: by the expressions for $\widehat K, \widetilde m$ and the value of $\delta$, we can directly control the error in parameter distance.

\begin{proof}
    By~\eqref{eq:fd}, each entry of $\widehat K-K$ has absolute
    value at most $2\delta/\varsigma^2$. Hence, using
    $\norm{g}\le\sqrt d$,
    \[
        \Fn{\widehat K-K}+\norm{\widetilde m-\bar m}
        \le \frac{5d^{3/2}\delta}{\varsigma^2}
        \le B^{-417}.
    \]
    In particular, the assumption on the means implies
    $\norm{\bar m}+\norm{\widetilde m}\le3B^{40}$. Thus,
    \[
        \Fn{\widetilde S-\bar S}
        \le \Fn{\widehat K-K}
        +3B^{40}\norm{\widetilde m-\bar m}.
    \]
    Combining the two bounds proves the claim.
\end{proof}

\subsection{A common ordering of the components }
\label{sec:crude-order}

The above lemma focuses on a single Gaussian. However, in our problem, we have multiple components and the question is how to combine different projections.  
As we have already discussed, the algorithm combines the stacks of different directions through a common
quantile $t$. This makes sense only if, at a given $t$, the true stacks of all
directions in $\Vg$ refer to the same component. The statistic of
component~$i$ in direction $v$ is $\min\{\Hcap,u_i(v)\}$. It therefore suffices
that the values $u_i(v)$ appear in the same order for every $v\in\Vg$.

\begin{lemma}[Common ordering]\label{lem:order}
    Draw $g$ uniformly from $[-1,1]^d$. With probability at least $1-B^{-12}$,
    the following holds. For any two positive-weight components $i,j$ with
    $(\bar m_i,\bar S_i)\ne(\bar m_j,\bar S_j)$, the difference $u_i(v)-u_j(v)$
    is nonzero and has the same sign for all $v\in\Vg$. Consequently, there is
    a total order $\prec$ on the positive-weight components such that
    \[
        i\prec j\quad\Longrightarrow\quad u_i(v)\le u_j(v)\quad\text{for all }v\in\Vg.
    \]
\end{lemma}

The key argument is that $u_i(x)$ is quadratic in $x$ and so we can use anti-concentration tools from \cite{carbery2001distributional} to prove that $|u_i(g) - u_j(g)|$ is far from zero for a random $g \sim [-1,1]^d$. Next, we can show that for any nearby direction $v \in \mathcal V_g$, stability of the polynomial $u_i - u_j$ will guarantee that its value does not change by a lot. Hence, its sign (which controls the order between component $i$ and $j$) will be fixed for all $v \in \mathcal V_g.$

\begin{proof}
    Fix two positive-weight components $i,j$ with distinct parameters, and
    write $\Delta m=\bar m_i-\bar m_j$ and $\Delta K=K_i-K_j$. Since
    $\bar S=K-\bar m\bar m^\top$, the pair $(\bar m,K)$ determines
    $(\bar m,\bar S)$, so $(\Delta m,\Delta K)\ne(0,0)$. We normalize the gap,
    \[
        q(x)\triangleq\frac{u_i(x)-u_j(x)}{2\norm{\Delta m}+\Fn{\Delta K}}
            =b^\top x+x^\top Ax,
        \qquad A=A^\top,\qquad \norm{b}+\Fn{A}=1.
    \]
    The relative order of $i,j$ changes only if this polynomial changes sign since the polynomial $q$ has the sign of $u_i-u_j$.
    The proof establishes two properties:
    \begin{enumerate}
        \item Anti-concentration: At a random point \(g\), the normalized difference is unlikely to be close to zero.

        \item Stability under perturbations: Moving from \(g\) to a nearby direction changes the normalized difference by very little.
    \end{enumerate}
    These would establish that $|g(q)| > B^{-60}$ (w.h.p.) and $|g(v) - g(q)| < B^{-60}/2$. These would imply that \(q(v)\) has the same sign as \(q(g)\) and would conclude the proof.
    
    To get anti-concentration, 
    we first bound
    $\PP\{\abs{q(g)}\le r\}$ for $0<r\le1$.
    Since the uniform distribution on $[-1,1]^d$ is log-concave,
    the Carbery--Wright inequality
    \cite[Theorem~8]{carbery2001distributional} gives
    \[
        \PP\{\abs{q(g)}\le B^{-60}\}
        \le C B^{-30}.
    \]

    There are fewer than $k^2$ pairs, so with probability at least
    $1-16k^2dB^{-30}\ge1-B^{-12}$, every pair has $\abs{q(g)}>r$. Every
    $v\in\Vg$ has the form $g+z$ with $\norm z\le\sqrt2\,\varsigma\le2\varsigma$.
    Since $\norm b\le1$, $\opn A\le\Fn A\le1$ and $\norm g\le\sqrt d$,
    \[
        \abs{q(g+z)-q(g)}
        =\abs{b^\top z+2z^\top Ag+z^\top Az}
        \le\norm z\bigl(1+2\sqrt d+\norm z\bigr)
        \le2\varsigma\bigl(1+2\sqrt d+2\varsigma\bigr)<\frac r2.
    \]
    Hence $\abs{q(v)}>r/2$ and $q(v)$ has the sign of $q(g)$, for every
    $v\in\Vg$.

    It remains to construct the order. On the event above, order the
    positive-weight components by the value $u_i(g)$, breaking ties by index.
    Let $i\prec j$. If their parameters differ, then $u_i(g)<u_j(g)$, since
    equality is excluded. Then we get $u_i(v)<u_j(v)$ for all
    $v\in\Vg$. If their parameters coincide, then $u_i=u_j$.
\end{proof}

\paragraph{The true stacks.}
For a direction $v$, the projection of $\bM$ onto $v$ is the scalar mixture
$\sum_i\bar\lambda_i\Normal(v^\top\bar m_i,v^\top\bar S_iv)$. Its mixing
measure is
\[
    U_v\triangleq\sum_{i=1}^k\bar\lambda_i\,
    \delta_{(v^\top\bar m_i,\,v^\top\bar S_i v)}\,,
\]
and we write $Q_v\triangleq Q_{U_v}$ for its stack (Definition~\ref{def:stack}).
This is the function that the fitted stack $\widehat Q_v$ approximates. On
the event of Lemma~\ref{lem:order}, list the positive-weight components in the
order $\prec$. Starting from $0$, lay out consecutive open intervals
$T_i\subseteq(0,1)$ of lengths $\abs{T_i}=\bar\lambda_i$ in this order. The
remaining mass $1-\sum_i\bar\lambda_i$ forms a last interval $T_{\rm pad}$,
which may be empty. Then, for every $v\in\Vg$,
\begin{equation}\label{eq:true-stack}
    Q_v(t)=
    \begin{cases}
       \min\{\Hcap,u_i(v)\} & \text{if }t\in T_i,\\
       \Hcap & \text{if }t\in T_{\rm pad}.
    \end{cases}
\end{equation}
Indeed, the $\kappa$-law $P_{U_v}$ puts mass $\bar\lambda_i$ at
$\min\{\Hcap,u_i(v)\}$ and the remaining mass at $\Hcap$. Listed in the
order~$\prec$ and followed by the padding, these atoms are nondecreasing. This
is because $x\mapsto\min\{\Hcap,x\}$ is nondecreasing and $\Hcap$ is the
largest possible value. The quantile function of a discrete law whose atoms
are listed in nondecreasing order lays them out consecutively on $(0,1)$. Each
atom occupies an interval of length equal to its mass.

The point of~\eqref{eq:true-stack} is that the intervals $T_i$ do not depend
on $v$. A quantile $t\in T_i$ selects the same component $i$ in every
direction of $\Vg$. Clipping can create ties between values, but it never
reverses their order. The intervals $T_i$ appear only in the analysis. The
algorithm sees the fitted stacks, whose breakpoints can differ from one
direction to another.

\subsection{Scalar fits and accurate quantiles }
\label{sec:crude-fitting}

For a nonnegative measure $U$ on $\R\times[0,\infty)$ with finitely many
atoms, denote by
\[
    M_j(U)\triangleq\int \E_{X\sim\Normal(a,b)} X^j\,\dd U(a,b)
\]
the $j$th raw moment of the Gaussian mixture with mixing measure $U$. In
particular, $M_0(U)$ is the total mass of $U$. Moreover,
$M_j(U_v)=\int(v^\top y)^j\,\dd\bM(y)$ is the quantity estimated by
$\widehat M_j(v)$.

The first step fits a scalar mixture to the estimated moments. The fit must
be a subprobability with at most $k$ atoms, so that its stack is defined, and
it must be computable with finitely many operations. The projected means of
$\bM$ can be arbitrarily large, so a priori the search space is unbounded.
The weight condition in~\eqref{eq:crude-hyp} resolves this. A component
whose mean is far from the origin has exponentially small weight, so dropping
it changes each moment by much less than $\beta$.

\begin{lemma}[Fitting a scalar subprobability]\label{lem:scalar}
    Let $\norm{v}\le3\sqrt d$. Given the estimates $\widehat M_j(v)$ of
    Proposition~\ref{prop:crude}, one can compute a nonnegative mixing measure
    $\widehat U_v$ of mass at most one, supported on at most $k$ pairs
    $(a,b)$ with $0\le b\le9dR^2$, such that
    \[
        \max_{0\le j\le p}\abs{M_j(\widehat U_v)-M_j(U_v)}\le\beta.
    \]
    The computation takes $(Ck)^{O(k)}(1+\log(B/w))$ arithmetic operations and
    comparisons over the reals.
\end{lemma}

\begin{proof}
    We use Renegar's algorithm for solving systems of polynomial
    inequalities~\cite[Fact~5]{li2017robust}. Write $U_v=\sum_{i=1}^k\bar\lambda_i\delta_{(a_i,b_i)}$
    and set $T=B^{30}/w$. By~\eqref{eq:crude-hyp},
    \[
        \bar\lambda_i\le
        \exp\left(-\frac{a_i^2}{18dR^2}\right),
        \qquad b_i\le9dR^2.
    \]
    Thus, by standard Gaussian moment bounds, discarding all atoms
    with $\abs{a_i}>T$ changes each moment of order $j\le p$ by at most
    \[
        k\sup_{s\ge T}(2s)^p
        \exp\left(-\frac{s^2}{18dR^2}\right)
        \le\beta/20.
    \]
    For $U=\sum_{i=1}^k\gamma_i\delta_{(a_i,b_i)}$, consider
    the system
    \[
    \begin{gathered}
        \gamma_i\ge0,\qquad \sum_i\gamma_i\le1,\qquad
        \abs{a_i}\le T,\qquad 0\le b_i\le9dR^2,\\
        \abs{M_j(U)-\widehat M_j(v)}\le\beta/4,
        \qquad 0\le j\le p.
    \end{gathered}
    \]
    The truncated mixture is feasible by the preceding bound
    and the assumed accuracy of the moment estimates.
    Since Gaussian moments are polynomials in the mean and variance,
    this is a system of $O(k)$ polynomial inequalities of degree
    at most $p+1$ in $3k$ variables.

    On the prescribed parameter box, the moment polynomials are
    $L$-Lipschitz in the $\ell_\infty$ norm for
    $L=(B/w)^{Ck}$, as follows directly from the Gaussian moment
    formula. Apply Renegar's algorithm with accuracy
    $\delta=\beta/(8L)$ and radius $3kT$.
    This takes
    \[
        (Ck)^{O(k)}\bigl(1+\log(3kT/\delta)\bigr)
        =(Ck)^{O(k)}\bigl(1+\log(B/w)\bigr)
    \]
    arithmetic operations and comparisons.

    Finally, clip the returned means and variances to their
    prescribed intervals and replace each returned weight
    $\widetilde\gamma_i$ by
    $\max\{0,\widetilde\gamma_i-\delta\}$.
    The resulting weights are coordinatewise bounded by those
    of a feasible solution and hence sum to at most one.
    All parameters remain within $2\delta$ of that solution.
    Consequently,
    \[
        \max_{0\le j\le p}
        \abs{M_j(\widehat U_v)-M_j(U_v)}
        \le 2L\delta+\beta/4+\beta/20
        \le\beta,
    \]
    as desired.
\end{proof}

\paragraph{From moments to stacks.}
Matching moments does not determine the individual atoms of a scalar
mixture. We use Lemma~\ref{lem:transport} to control the stacks in the following form. We prove it
in Section~\ref{sec:crude-transport}.

\smallskip
\noindent\textbf{Lemma~\ref{lem:transport} (restated).}\enspace
\emph{Let $U,V$ be nonnegative measures of mass at most one, each supported
on at most $k$ pairs in $\R\times[0,\Hcap]$. If
$\abs{M_j(U)-M_j(V)}\le\eps_0$ for $0\le j\le p=4k-2$, then}
\[
    \int_0^1\abs{Q_U(t)-Q_V(t)}^p\,\dd t
       \le (Ck)^{40k}(8\Hcap)^p\,\eps_0.
\]

\noindent Two features of this bound are essential. First, the means are
unrestricted. We can therefore compare each fit $\widehat U_v$ directly with
the full projection $U_v$, including the far components that the fit leaves
out. Second, the bound is linear in $\eps_0$. With $\eps_0=\beta=wB^{-3000k}$
the factor $w$ survives, so the exceptional set below is short compared with
$w$, however small $w$ is.

\begin{lemma}[Simultaneous accuracy of the fitted stacks]\label{lem:quantiles}
    Fix $g\in[-1,1]^d$, and let $\widehat Q_v=Q_{\widehat U_v}$ for fits
    $\widehat U_v$ as in Lemma~\ref{lem:scalar}, $v\in\Vg$. Put
    \[
        \mathrm{err}(t)\triangleq\max_{v\in\Vg}\abs{\widehat Q_v(t)-Q_v(t)}
        \qquad\text{and}\qquad
        \mathcal E\triangleq\bigl\{t\in(0,1):\mathrm{err}(t)>B^{-550}\bigr\}.
    \]
    Then
    \begin{equation}\label{eq:bad}
        \abs{\mathcal E}\le wB^{-250k}<\frac{w}{100J_0}.
    \end{equation}
\end{lemma}

\noindent In words, outside the \emph{exceptional set} $\mathcal E$, every
fitted stack is within $B^{-550}$ of the true stack, simultaneously in all
$\abs{\Vg}$ directions.

\begin{proof}
    \crudeclaim{1}{The transport bounds add up over the directions}
    Let $v\in\Vg$. Then $\norm v\le3\sqrt d$, so by~\eqref{eq:crude-hyp} all
    variances of $U_v$ are at most $9dR^2\le\Hcap$. The same bound holds for
    $\widehat U_v$ by construction. Both measures have mass at most one and
    at most $k$ atoms. By Lemma~\ref{lem:scalar}, their moments agree to
    within $\beta$ through order $p$. Hence~\eqref{eq:transport} applies with
    $\eps_0=\beta$. Bounding the $p$th power of the maximum by the sum of the
    $p$th powers gives
    \[
        \int_0^1 \mathrm{err}(t)^p\,\dd t
        \le\sum_{v\in\Vg}\int_0^1\abs{\widehat Q_v(t)-Q_v(t)}^p\,\dd t
        \le\abs{\Vg}(Ck)^{40k}(8\Hcap)^p\beta.
    \]

    \crudeclaim{2}{Markov's inequality gives~\eqref{eq:bad}}
    By Markov's inequality for the Lebesgue measure on $(0,1)$, and since
    $\Hcap=B^{100}$ and $\beta=wB^{-3000k}$,
    \[
        \abs{\mathcal E}
        \le B^{550p}\int_0^1 \mathrm{err}(t)^p\,\dd t
        \le B^{650p}\,\abs{\Vg}\,8^p(Ck)^{40k}\,wB^{-3000k}
        \le wB^{2600k+100k-3000k}.
    \]
    Here we used $650p\le2600k$ and $\abs{\Vg}8^p(Ck)^{40k}\le B^{100k}$. The
    latter holds for sufficiently large $C_*$, as $\abs{\Vg}\le3d^2$ and
    $d,k\le B$. Finally, $wB^{-300k}\le wB^{-250k}<w/(100J_0)$, since
    $100J_0=1000kd^2<B^{250k}$.
\end{proof}

\noindent Lemma~\ref{lem:quantiles} holds for every $g$, and it does not use
Lemma~\ref{lem:order}. The algorithm never samples a quantile and never needs
to know $\mathcal E$. The set $\mathcal E$ appears only in the analysis.

\subsection{Proof of Proposition~\ref{prop:crude}}
\label{sec:crude-proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=11.5cm,y=1cm,every node/.style={font=\small}]
  \def\yT{2.2}\def\yF{1.05}\def\yE{0.15}\def\h{0.44}
  \fill[blue!16]   (0,\yT)    rectangle (0.30,\yT+\h);
  \fill[teal!22]   (0.30,\yT) rectangle (0.55,\yT+\h);
  \fill[orange!24] (0.55,\yT) rectangle (0.80,\yT+\h);
  \fill[black!7]   (0.80,\yT) rectangle (1,\yT+\h);
  \draw (0,\yT) rectangle (1,\yT+\h);
  \foreach \x in {0.30,0.55,0.80} \draw (\x,\yT) -- (\x,\yT+\h);
  \node at (0.15,\yT+\h/2)  {$T_1$};
  \node at (0.425,\yT+\h/2) {$T_2$};
  \node at (0.675,\yT+\h/2) {$T_3$};
  \node at (0.90,\yT+\h/2)  {$T_{\rm pad}$};
  \foreach \a/\b in {0.288/0.300,0.300/0.312,0.542/0.557,0.793/0.808}
    \fill[black!40] (\a,\yF) rectangle (\b,\yF+\h);
  \draw (0,\yF) rectangle (1,\yF+\h);
  \foreach \x in {0.288,0.300,0.312,0.43,0.542,0.557,0.793,0.808}
    \draw (\x,\yF) -- (\x,\yF+\h);
  \draw[very thick,orange!75!black] (0.557,\yF) rectangle (0.793,\yF+\h);
  \node at (0.60,\yF+\h/2) {$I$};
  \node[font=\scriptsize,text=black!65] at (0.904,\yF+\h/2) {fails height test};
  \node[font=\scriptsize,text=black!65,anchor=north] (S) at (0.425,\yF-0.08) {short intervals $\mathcal S$};
  \draw[-{Stealth[length=4pt]},black!55] (S.north west) -- (0.300,\yF-0.02);
  \draw[-{Stealth[length=4pt]},black!55] (S.north east) -- (0.549,\yF-0.02);
  \draw[black!45] (0,\yE) -- (1,\yE);
  \foreach \a/\b in {0.118/0.125,0.295/0.305,0.546/0.553,0.900/0.906}
    \draw[line width=3pt,red!75!black] (\a,\yE) -- (\b,\yE);
  \node[below,font=\scriptsize] at (0,\yE-0.05) {$0$};
  \node[below,font=\scriptsize] at (1,\yE-0.05) {$1$};
  \draw[densely dashed,thick] (0.70,\yE-0.25) -- (0.70,\yT+\h+0.12) node[above] {$t$};
  \node[anchor=east] at (-0.015,\yT+\h/2) {true intervals};
  \node[anchor=east] at (-0.015,\yF+\h/2) {fitted intervals};
  \node[anchor=east] at (-0.015,\yE) {exceptional set $\mathcal E$};
  \node[anchor=north,font=\small] at (0.70,\yE-0.3)
     {$\theta_v(I)=\widehat Q_v(t)\approx Q_v(t)=u_3(v)$ for all $v\in\Vg$};
\end{tikzpicture}
\caption{The two partitions of $(0,1)$ in the proof of
Proposition~\ref{prop:crude} (schematic). Top: the true intervals
of~\eqref{eq:true-stack}, laid out in the common order of
Lemma~\ref{lem:order}. They are the same for every direction $v\in\Vg$.
Middle: the fitted intervals, obtained by cutting $(0,1)$ at the breakpoints
of all fitted stacks. Several fitted intervals can lie in the same true
interval (here $T_2$, when a fit splits a component), and each of them then
estimates the same component. The shaded short intervals form $\mathcal S$
and fail the length test. Bottom: the exceptional set of
Lemma~\ref{lem:quantiles}, where some fitted stack is inaccurate. A quantile
$t$ in $I\cap T_3$ outside $\mathcal E$ links the two partitions
through~\eqref{eq:link}.}
\label{fig:crude-partitions}
\end{figure}

We will first illustrate how the algorithm works. The goal of the algorithm is to recover a list of pairs
\[
\mathcal L=\{(\widetilde m_i,\widetilde S_i)\}
\]
approximating the parameters of the windowed mixture. The main idea is that each common quantile \(t\in(0,1)\) gives us one candidate multivariate Gaussian.

The proof compares two partitions of $(0,1)$, illustrated in
Figure~\ref{fig:crude-partitions}. The true intervals $T_i$ identify
the component at each quantile, simultaneously in all directions.
This is the ideal set that we do not access. The length of the horizontal ''block'' is the (windowed) weight of the component (heavier components consume larger part of the interval $(0,1)$) while the vertical value of $Q_v(t)$ (evaluated at $t$) is the value of the statistic $u$ of the associated component (potentially clipped), namely
\[
    Q_v(t)=\min\{\Hcap,u_i(v)\}
    \qquad\text{for every }t
    \text{ and every }v\in\Vg.
\]

However, in our argument, we will work with the fitted stacks $(\widehat Q_v)_{v \in \mathcal V_g}$. Since these have been obtained using samples, we consider the union of all of their breakpoints. Their breakpoints partition $(0,1)$ into smaller intervals and inside each fitted interval $I$, the stack is constant.

Although the two partitions may have different
boundaries, a single good quantile $t$ in $I\cap T_i$ suffices to
relate $\theta(I) = (\widehat Q_v(t))_{v \in \mathcal V_g}$ to the true component~$i$ since in that point the list $\theta(I)$ contains $O(d^2)$ real numbers capturing the statistic $u_i$ evaluated in the $O(d^2)$ directions. 

Also, in the above, we discard intervals $I$ if their length is very small (i.e., $|I| < w/(200 kd^2)$. The key trick to make the above work is that every interval $|I|$, that survives the deletion, has non-trivial length an so it must contain at least one good quantile \(t^\star\). Note that the algorithm never needs to identify which quantile is good. Its existence certifies the reconstruction for the entire interval.

Since we have $O(d^2)$ directions and each stack gives at most $k$ breakpoints, this means that we solve at most $O(k d^2)$ ''inference'' problems, which justifies the length of the list, since each interval generates at most one candidate Gaussian.. 

\begin{proof}[Proof of Proposition~\ref{prop:crude}]
    Condition on the event of Lemma~\ref{lem:order}, which holds
    with probability at least $1-B^{-12}$. We ignore the finitely
    many endpoints of both partitions throughout.

    Each fitted stack has at most $k+1$ atoms, including the padding
    atom, and hence at most $k$ breakpoints. Thus there are at most
    \[
        1+k\abs{\Vg}
        =1+k\left(1+2d+\binom d2\right)
        \le 10kd^2=J_0
    \]
    fitted intervals (where each interval will provide a candidate Gaussian). In particular, $\abs{\mathcal L}\le J_0$.

    The key observation is that, for any fitted interval $I$ and
    any $t\in I\setminus\mathcal E$, Lemma~\ref{lem:quantiles} gives
    \begin{equation}\label{eq:link}
        \max_{v\in\Vg}\abs{\theta_v(I)-Q_v(t)}
        =\max_{v\in\Vg}\abs{\widehat Q_v(t)-Q_v(t)}
        \le B^{-550}.
    \end{equation}
    Whenever $\max_v Q_v(t)<\Hcap$, the common ordering implies
    that $t\in T_i$ for some positive-weight component $i$ and
    $Q_v(t)=u_i(v)$ for every $v\in\Vg$. Hence
    Lemma~\ref{lem:lift} guarantees
    \[
        D((\widetilde m,\widetilde S),(\bar m_i,\bar S_i))
        \le B^{-370}
    \]
    provided either the true or the reconstructed mean has norm
    at most $B^{40}$.

    \paragraph{Soundness.}
    Let $I$ be an interval yielding a returned pair.
    By the length test and~\eqref{eq:bad},
    \[
        \abs I\ge\frac{w}{20J_0}>\abs{\mathcal E}.
    \]
    Choose $t\in I\setminus\mathcal E$. By~\eqref{eq:link}
    and the height test,
    \[
        \max_{v\in\Vg}Q_v(t)
        \le B^{90}+B^{-550}<\Hcap.
    \]
    Since the size test ensures $\norm{\widetilde m}\le B^{40}$,
    the preceding observation proves soundness.

    \paragraph{Coverage.}
    Fix a component $i$ with $\bar\lambda_i\ge w/2$ and
    $\norm{\bar m_i}^2+\tr(\bar S_i)\le16d$.
    By the pigeonhole principle, some fitted interval $I$ satisfies
    \[
        \abs{I\cap T_i}
        \ge\frac{\abs{T_i}}{J_0}
        \ge\frac{w}{2J_0}
        >\frac{w}{20J_0}
        >\abs{\mathcal E}.
    \]
    Thus $I$ passes the length test, and we may choose
    $t\in(I\cap T_i)\setminus\mathcal E$.

    For every $v\in\Vg$,
    \[
        u_i(v)
        \le 2+2\norm v^2
            \bigl(\norm{\bar m_i}^2+\tr(\bar S_i)\bigr)
        \le 2+288d^2<B^{90}-1.
    \]
    Consequently, $Q_v(t)=u_i(v)$, and~\eqref{eq:link} implies
    that $I$ passes the height test.
    Since $\norm{\bar m_i}\le4\sqrt d\le B^{40}$, the preceding
    observation gives
    \[
        D((\widetilde m,\widetilde S),(\bar m_i,\bar S_i))
        \le B^{-370}.
    \]
    Finally, the size test holds because
    \[
        \norm{\widetilde m}+\Fn{\widetilde S}
        \le \norm{\bar m_i}+\tr(\bar S_i)+B^{-370}
        \le 4\sqrt d+16d+B^{-370}<B^{40}.
    \]
    Hence the algorithm returns a representative of component~$i$.

    \paragraph{Complexity.}
    The algorithm invokes Lemma~\ref{lem:scalar} once in each
    of the $\abs{\Vg}=O(d^2)$ directions. Constructing the stacks,
    merging their breakpoints and reconstructing at most $J_0$
    pairs require $\poly(d,k)$ additional operations.
    The total complexity is therefore
    $(Cdk)^{O(k)}(1+\log(B/w))$.
\end{proof}

\subsection{Proof of the transport lemma}
\label{sec:crude-transport}

\begin{proof}[Proof of Lemma~\ref{lem:transport}]
    Write $H=\Hcap$, and let $F_U(z)\triangleq P_U([0,z])$ be the
    distribution function of the $\kappa$-law of $U$, and similarly for $V$.
    Let $z_0<z_1<\cdots<z_N=H$ be the distinct values of $\kappa$ on the
    supports of $U$ and $V$, together with $H$, which we include even if the
    padding has mass zero. Thus $N\le2k$, and both $\kappa$-laws are
    supported on $\{z_0,\ldots,z_N\}$. If $N=0$, both stacks are identically
    $H$. Otherwise, for $0\le j<N$, put
    \[
        \ell_j\triangleq z_{j+1}-z_j,\qquad
        \eta_j\triangleq\abs{F_U(z_j)-F_V(z_j)}.
    \]

    \crudeclaim{1}{The transport cost is controlled by the gaps}
    Let $A_j$ be the set of $t\in(0,1)$ for which one of $Q_U(t),Q_V(t)$ is at
    most $z_j$ and the other is larger. For a quantile function,
    $Q_U(t)\le z_j$ if and only if $t\le F_U(z_j)$. Hence the sets
    $\{Q_U\le z_j\}$ and $\{Q_V\le z_j\}$ are initial segments of $(0,1)$ of
    lengths $F_U(z_j)$ and $F_V(z_j)$, and their symmetric difference $A_j$
    has length $\eta_j$. Both stacks take values in $\{z_0,\ldots,z_N\}$, so
    their distance is the total length of the gaps between them,
    $\abs{Q_U(t)-Q_V(t)}=\sum_j\ell_j\ind_{A_j}(t)$. By convexity of
    $x\mapsto x^p$,
    \begin{equation}\label{eq:crude-gaps}
       \int_0^1\abs{Q_U(t)-Q_V(t)}^p\,\dd t
       =\int_0^1\Bigl(\sum_{j=0}^{N-1}\ell_j\ind_{A_j}(t)\Bigr)^p\,\dd t
       \le N^{p-1}\sum_{j=0}^{N-1}\ell_j^p\,\eta_j.
    \end{equation}

    Now fix a gap $j$, and write $\ell=\ell_j$. Let $\Pi$ be the set of
    distinct pairs in the supports of $U$ and $V$, so that $s\triangleq\abs\Pi\le2k$.
    Give each $\pi=(a,b)\in\Pi$ the label $c(\pi)\triangleq\ind\{\kappa(a,b)\le z_j\}$.
    Since $z_j<H$, the padding lies above the gap. Hence the mass below the
    gap is the integral of the labels,
    \begin{equation}\label{eq:mass-below}
        F_U(z_j)=\sum_{\pi\in\Pi}c(\pi)\,U(\{\pi\}),
        \qquad
        F_V(z_j)=\sum_{\pi\in\Pi}c(\pi)\,V(\{\pi\}).
    \end{equation}
    In particular, the padding requires no interpolation node.

    \crudeclaim{2}{After rescaling, pairs with opposite labels are at parabolic distance at least $\ell/(8H)$}
    Map each $\pi=(a,b)\in\Pi$ to
    $(x,\tau)\triangleq(a/(2\sqrt H),\,b/(4H))\in\R\times[0,1/4]$. This
    corresponds to dividing the observation by $2\sqrt H$. If
    $X\sim\Normal(a,b)$, then $X/(2\sqrt H)\sim\Normal(x,\tau)$. If
    $c(\pi)=1$, then $(1+a)^2+b=\kappa(a,b)\le z_j<H$. Hence
    $\abs a<1+\sqrt H\le2\sqrt H$, and $\abs x<1$.

    For fixed $b\ge0$, the map $a\mapsto\kappa(a,b)$ is $2\sqrt H$-Lipschitz.
    Where it is not clipped, $(1+a)^2<H$, so its derivative $2(1+a)$ is at
    most $2\sqrt H$ in absolute value. Where it is clipped, it is constant. For
    fixed $a$, the map $b\mapsto\kappa(a,b)$ is $1$-Lipschitz. Now let
    $\pi,\pi'$ map to $(x,\tau),(x',\tau')$, and put
    $\rho\triangleq\rho_*((x,\tau),(x',\tau'))=\max\{\abs{x-x'},\sqrt{\abs{\tau-\tau'}}\}$.
    Then
    \[
        \abs{\kappa(a,b)-\kappa(a',b')}
        \le 2\sqrt H\,\abs{a-a'}+\abs{b-b'}
        =4H\abs{x-x'}+4H\abs{\tau-\tau'}
        \le4H(\rho+\rho^2).
    \]
    If $c(\pi)\ne c(\pi')$, one statistic is at most $z_j$ and the other is at
    least $z_{j+1}$, so the left side is at least $\ell$. If $\rho\le1$, this
    gives $8H\rho\ge\ell$. If $\rho>1$, then $\rho>\ell/(8H)$ anyway, since
    $\ell\le H$.

    \crudeclaim{3}{The mass difference below the gap satisfies $\eta_j\le(Ck)^{32k}(8H/\ell)^p\eps_0$}
    Apply Lemma~\ref{lem:cut} to the rescaled points with their labels and
    $\Delta\triangleq\ell/(8H)\le1$. Its hypotheses hold by Claim~2, since the
    points are distinct and $\tau\in[0,1/4]$. We obtain a polynomial
    $f(y)=\sum_{r=0}^pf_ry^r$ of degree at most $2s-2\le p$ such that, for every
    $\pi\in\Pi$,
    \[
        \E_{Y\sim\Normal(x,\tau)}f(Y)=W_\tau f(x)=c(\pi),
        \qquad
        \sum_{r=0}^p\abs{f_r}
        \le(Cs)^{16s}\Delta^{-(2s-2)}
        \le(Ck)^{32k}(8H/\ell)^p.
    \]
    In the last step we used $s\le2k$ and $\Delta\le1$. If all labels agree,
    the constant polynomial $f\equiv c$ works. Since
    $X/(2\sqrt H)\sim\Normal(x,\tau)$ for $X\sim\Normal(a,b)$, we have
    $\E f(X/(2\sqrt H))=c(\pi)$. Integrate this identity against $U$ and
    against $V$ and use~\eqref{eq:mass-below}. We get
    \[
       F_U(z_j)-F_V(z_j)=\sum_{r=0}^pf_r\,
       \frac{M_r(U)-M_r(V)}{(2\sqrt H)^r}.
    \]
    Since $2\sqrt H\ge1$ and $\abs{M_r(U)-M_r(V)}\le\eps_0$ for $0\le r\le p$,
    it follows that $\eta_j\le\eps_0\sum_r\abs{f_r}$. The term $r=0$ is where
    the hypothesis on the total masses enters. This is how the padding,
    which carries the missing mass, is controlled.

    \crudeclaim{4}{The gap lengths cancel}
    Inserting Claim~3 into~\eqref{eq:crude-gaps}, we obtain
    \[
       \int_0^1\abs{Q_U(t)-Q_V(t)}^p\,\dd t
       \le N^{p-1}\sum_{j=0}^{N-1}
          \ell_j^p(Ck)^{32k}\Bigl(\frac{8H}{\ell_j}\Bigr)^p\eps_0
       =N^p(Ck)^{32k}(8H)^p\eps_0
       \le (Ck)^{40k}(8H)^p\eps_0,
    \]
    since $N\le2k$ and $p=4k-2$ give $N^p\le(2k)^{4k}$. This
    proves~\eqref{eq:transport}.
\end{proof}

\section{\textsc{CoarseReferences}: Proof of Theorem~\ref{thm:single} }
\label{sec:single}

Let us write $G_i=\Normal(\mu_i,Q_i)$, so that $\cM=\sum_{i=1}^k\lambda_iG_i$, with $Q_i\succ0$. We retain the parameter distance $D$ and the choices in Eq.~\eqref{eq:constants}. We first derive an additive guarantee in any affine coordinate system $T$ in which a component has bounded second moment (Section~\ref{sec:single-affine}).
Later we will explain how we find the coordinate system $T$.

\subsection{\textsc{LocalList}: Recovery in an arbitrary affine coordinate system $T$}
\label{sec:single-affine}

For an invertible affine map $T$, write $z_i(T)=(m_i,S_i)$ for the mean and covariance of $T(X)$ under $X\sim G_i$. Hellinger distance is invariant under this change of coordinates. The next lemma shows that the Gaussian window $\mathcal B$ of Section~\ref{sec:overview-tree} preserves the Gaussian form of each component and produces exactly the hypotheses of Proposition~\ref{prop:crude}. Moreover, a heavy component with bounded second moment in the current coordinates satisfies the hypotheses of the coverage guarantee.

\providecolor{gone}{HTML}{3B6FB6}
\providecolor{gfar}{HTML}{D9822B}
\providecolor{ghuge}{HTML}{7B4BA0}
\begin{figure}[!ht]
\centering

\caption{A one-dimensional mixture of three Gaussians before and after the Gaussian
window (computed exactly, with $R=2$). Left: the law of $T(X)$, $X\sim\cM$
(black), with its components: a visible component near the origin, a far
component at distance $3.25R$, and a wide component of variance $9>R^2$. The
dashed curve is the window $\mathcal B(y)=e^{-y^2/(2R^2)}$, on the scale of
the right axis. Right: the windowed measure $\bM_T$, defined by
$\int f\,\dd\bM_T=\E_{X\sim\cM}[\mathcal B(T(X))f(T(X))]$, drawn on the same
axes (dotted: the law of $T(X)$ for comparison). By Lemma~\ref{lem:window},
each component $\lambda\,\Normal(m,s^2)$ becomes
$\bar\lambda\,\Normal(\bar m,\bar s^2)$ with $a=(1+s^2/R^2)^{-1}$,
$\bar m=am$, $\bar s^2=as^2<R^2$, and
$\bar\lambda=\lambda\sqrt a\,e^{-am^2/(2R^2)}$. The visible component keeps
most of its mass, the far component essentially disappears, and the wide
component is narrowed below the window scale with a reduced mass. The result
is a subprobability measure satisfying the hypotheses~\eqref{eq:crude-hyp} of
Proposition~\ref{prop:crude}.}
\label{fig:window-1d}
\end{figure}

For a parameter $R$, recall that $\bM_T$ is the law of $T(X)$, $X\sim\cM$, multiplied by the Gaussian window
\begin{equation}
    \mathcal B(y)\triangleq\exp\Bigl(-\frac{\norm{y}^2}{2R^2}\Bigr)\,,\qquad\text{that is,}\qquad\int f\,\dd\bM_T=\E_{X\sim\cM}\bigl[\mathcal B(T(X))\,f(T(X))\bigr]\,.
\end{equation}

See Figure \ref{fig:window-1d} for an illustration. 
\begin{lemma}[Properties of Gaussian window]\label{lem:window}
    The measure $\bM_T$ satisfies the hypotheses~\eqref{eq:crude-hyp} of Proposition~\ref{prop:crude}. Moreover, if $\lambda_i\ge w$ and $\E_{G_i}\norm{T(X)}^2\le 8d$ (i.e., component $i$ is visible under $T$), then its $i$-th component has mass at least $w/2$ and normalized second moment at most $16d$.
\end{lemma}

\begin{proof}
    Fix a label $i$ and write $(m,S)=z_i(T)$ and $A\triangleq(I+S/R^2)^{-1}$. Multiplying the density of $\Normal(m,S)$ by $\mathcal B$ adds $R^{-2}I$ to its precision matrix. Completing the square yields the contribution $\bar\lambda_i\Normal(\bar m_i,\bar S_i)$ with
    \begin{equation}
        \bar m_i=Am\,,\qquad\bar S_i=SA\,,\qquad\bar\lambda_i=\lambda_i\det(A)^{1/2}\exp\Bigl(-\frac{m^\top Am}{2R^2}\Bigr)\,.
    \end{equation}
    In particular $\bar S_i\preceq R^2I$, and $A\succeq A^2$ gives $\bar\lambda_i\le\exp(-\norm{\bar m_i}^2/(2R^2))$. The total mass is at most one since $\mathcal B\le1$. For a label satisfying the second moment assumption, $e^{-t}\ge1-t$ gives $\bar\lambda_i/\lambda_i=\E_{G_i}\mathcal B(T(X))\ge1-4d/R^2>1/2$. Since $\mathcal B\le1$, the normalized second moment is at most $8d/(1-4d/R^2)\le16d$.
\end{proof}

The above implies that we can apply Proposition \ref{prop:crude} to the sub-probability measure $\overline{\cM}_T$. To this end, we have to compute its empirical moments. Let $\widehat M_j(T,v)$ denote the empirical average  whose expectation is
\begin{equation}
    M_j(T,v)\triangleq\E_{X\sim\cM}\bigl[\mathcal B(T(X))\,(v^\top T(X))^j\bigr]=\int(v^\top y)^j\,\dd\bM_T(y)\,.
\end{equation}
Since the coordinate systems are chosen adaptively, we need these estimates to be accurate simultaneously for all affine maps $T$. The next lemma reduces this uniform convergence statement to a VC bound for the intersections of an ellipsoid and a halfspace.

\begin{lemma}[Uniform estimation of windowed moments]\label{lem:uniform}
    When $ n\ge C\bigl(d^2+\log(1/\xi)\bigr)\,w^{-2}B^{6120k}$ and $\beta = w B^{-3000k}$, with probability at least $1-\xi$,
    \begin{equation}\label{eq:event}
        \sup_{T,\,\norm{v}\le3\sqrt d,\,0\le j\le p}\abs{\widehat M_j(T,v)-M_j(T,v)}\le\beta/20\,,
    \end{equation}
    where the supremum ranges over all invertible affine maps $T$. Here $n$ is the number of samples used to estimate the empirical averages.
\end{lemma}

\begin{proof}
By~\eqref{eq:vc} and the VC dimension bound for intersections of an ellipsoid and a halfspace, with probability at least $1-\xi$ the empirical discrepancy on all such sets is at most $\zeta\triangleq C\sqrt{(d^2+\log(2/\xi))/n}$.
Write
    \begin{equation}
        \mathcal B(y)=\int_0^\infty e^{-t}\,\ind\{\norm{y}\le R\sqrt{2t}\}\,\dd t\,.
    \end{equation}
    For $j\ge1$ use $s^j=(s_+)^j+(-1)^j((-s)_+)^j$ and integrate each nonnegative power over its superlevel sets. These are halfspaces for $s=v^\top T(X)$, and on the ellipsoid $\{\norm{T(x)}\le R\sqrt{2t}\}$ each power is at most $(3\sqrt{2d}\,R\sqrt t)^j$. The moment error is consequently bounded by
    \begin{equation}
        2\zeta\,(3\sqrt{2d}\,R)^j\,\Gamma(1+j/2)\le B^{60k}\zeta\,.
    \end{equation}
    This uses $j\le4k-2$, $R=B^{10}$ and $B\ge C_*dk$. At order zero the ellipsoid bound alone suffices. Finally,~\eqref{eq:batch} gives $B^{60k}\zeta\le wB^{-3000k}/20=\beta/20$ for a large enough constant $C$.
\end{proof}

Combining the previous lemmas with Proposition~\ref{prop:crude} gives the guarantee at a single node of the tree (i.e., additive guarantee for the parameters of the sub-probability mixture). Two additional operations are needed. We must remove the effect of the window on the parameters, and we must boost the success probability $1-B^{-12}$ of Proposition~\ref{prop:crude} to $1-w^3B^{-15}$, which allows a union bound over all nodes.

\begin{lemma}[Recovery after removing the window]\label{lem:local}
    Let us condition on the uniform convergence event of \eqref{eq:event}. For each adaptively chosen $T$, Algorithm~\ref{alg:local}, using fresh internal randomness, returns a list $\mathcal L$ of at most $k$ pairs with the following guarantees, except with probability $w^3B^{-15}$:
    \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
        \item for every $z\in\mathcal L$, some $i$ satisfies $D(z,z_i(T))\le3\nu$;
        \item if $\lambda_i\ge w$ and $\E_{G_i}\norm{T(X)}^2\le8d$, some $z\in\mathcal L$ satisfies $D(z,z_i(T))\le7\nu$.
    \end{enumerate}
\end{lemma}

\begin{proof}
   Let us apply Proposition~\ref{prop:crude} to the windowed moments, justified by Lemmas~\ref{lem:window} and~\ref{lem:uniform}. Keep only pairs $(\widetilde m,\widetilde S)$ with $\norm{\widetilde m},\Fn{\widetilde S}\le B^{40}$ and $I-\widetilde S/R^2\succeq I/2$. Every component required in (ii) has windowed second moment at most $16d$, so its partner passes these checks on success. Invert the transformation using
    \begin{equation}
        S=\bar S(I-\bar S/R^2)^{-1}\,,\qquad m=(I-\bar S/R^2)^{-1}\bar m\,.
    \end{equation}
    These formulas invert the map $(m,S)\mapsto(\bar m_i,\bar S_i)$ of Lemma~\ref{lem:window}, since $I-\bar S_i/R^2=A$. For each retained pair there is a true windowed pair within $B^{-370}$ in $D$. Hence $I-\bar S/R^2\succeq I/3$. The resolvent identity bounds the difference of the two inverse matrices in Frobenius norm by $6\Fn{\widetilde S-\bar S}/R^2$. Together with the norm checks, this gives an error after inversion of at most $CB^{25}B^{-370}\le\nu$.

    Repeat on the same batch with fresh randomness $\Nrep=3+2\lceil\log_2(1/w)\rceil$ times. Each conditional failure probability is at most $B^{-12}$, so a binomial tail bound makes the probability of a failed majority at most $w^3B^{-15}$. Keep an estimate if a strict majority of runs, including its own, have an estimate within $2\nu$ of it. When a majority of runs succeed, each kept estimate is within $3\nu$ of a true pair, and each required component has a kept estimate within $\nu$. A maximal subset of these estimates at pairwise distances greater than $6\nu$ has size at most $k$, since no two can correspond to the same true pair. Greedy selection of this subset increases the coverage error by at most $6\nu$. On this event the size check never aborts.
\end{proof}

\subsection{Selecting coordinate system $T$ from samples}
\label{sec:single-pilot}

It remains to explain how a node chooses its coordinate system $T$. Each node of the search carries a convex region $\mathcal R$, initially $\R^d$. It draws
\begin{equation}
    N=\bigl\lceil B^{12}\bigl(1+\lceil\log_2(1/w)\rceil\bigr)/w\bigr\rceil
\end{equation}
fresh samples from $\cM$ and keeps only those that fall in $\mathcal R$. The node is discarded if the retained points fail to span $\R^d$ affinely. The moment estimates of Lemma~\ref{lem:local} always use all $n$ observations of the shared batch, with the single smooth window $\mathcal B(T(\cdot))$. Consequently every component compared across nodes is a fixed original Gaussian, written in different coordinates.

\providecolor{gone}{HTML}{3B6FB6}
\providecolor{gtwo}{HTML}{C8423B}
\providecolor{gfar}{HTML}{D9822B}
\providecolor{colAd}{HTML}{2F5597}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  tag/.style={font=\scriptsize,fill=white,fill opacity=0.85,text opacity=1,inner sep=1.2pt},
  ttl/.style={font=\small},
  vec/.style={-{Stealth[length=2.2mm]},thick,colAd},
  fmark/.style={circle,draw=black,fill=white,line width=0.6pt,inner sep=0pt,minimum size=4.2pt}]
\begin{scope}
\begin{scope}
\clip (-2.65,-1.7) rectangle (2.65,1.7);
\fill[black!5] (-2.169,-0.993) -- (-2.184,-0.966) -- (-2.198,-0.94) -- (-2.212,-0.912) -- (-2.225,-0.885) -- (-2.238,-0.858) -- (-2.251,-0.83) -- (-2.264,-0.803) -- (-2.276,-0.775) -- (-2.288,-0.747) -- (-2.299,-0.719) -- (-2.31,-0.69) -- (-2.321,-0.662) -- (-2.331,-0.633) -- (-2.341,-0.605) -- (-2.351,-0.576) -- (-2.36,-0.547) -- (-2.369,-0.518) -- (-2.378,-0.489) -- (-2.386,-0.46) -- (-2.394,-0.43) -- (-2.402,-0.401) -- (-2.409,-0.371) -- (-2.416,-0.342) -- (-2.422,-0.312) -- (-2.428,-0.282) -- (-2.434,-0.252) -- (-2.437,-0.237) -- (2.329,1.04) -- (2.331,1.035) -- (2.341,1.006) -- (2.351,0.977) -- (2.36,0.949) -- (2.369,0.92) -- (2.378,0.89) -- (2.386,0.861) -- (2.394,0.832) -- (2.402,0.802) -- (2.409,0.773) -- (2.416,0.743) -- (2.422,0.714) -- (2.428,0.684) -- (2.434,0.654) -- (2.44,0.624) -- (2.445,0.594) -- (2.449,0.564) -- (2.453,0.534) -- (2.457,0.504) -- (2.461,0.474) -- (2.464,0.443) -- (2.467,0.413) -- (2.469,0.383) -- (2.471,0.353) -- (2.473,0.322) -- (2.474,0.292) -- (2.475,0.262) -- (2.476,0.248) -- (-2.167,-0.996) -- cycle;
\draw[black!30] (-2.169,-0.993) -- (-2.184,-0.966) -- (-2.198,-0.94) -- (-2.212,-0.912) -- (-2.225,-0.885) -- (-2.238,-0.858) -- (-2.251,-0.83) -- (-2.264,-0.803) -- (-2.276,-0.775) -- (-2.288,-0.747) -- (-2.299,-0.719) -- (-2.31,-0.69) -- (-2.321,-0.662) -- (-2.331,-0.633) -- (-2.341,-0.605) -- (-2.351,-0.576) -- (-2.36,-0.547) -- (-2.369,-0.518) -- (-2.378,-0.489) -- (-2.386,-0.46) -- (-2.394,-0.43) -- (-2.402,-0.401) -- (-2.409,-0.371) -- (-2.416,-0.342) -- (-2.422,-0.312) -- (-2.428,-0.282) -- (-2.434,-0.252) -- (-2.437,-0.237) -- (2.329,1.04) -- (2.331,1.035) -- (2.341,1.006) -- (2.351,0.977) -- (2.36,0.949) -- (2.369,0.92) -- (2.378,0.89) -- (2.386,0.861) -- (2.394,0.832) -- (2.402,0.802) -- (2.409,0.773) -- (2.416,0.743) -- (2.422,0.714) -- (2.428,0.684) -- (2.434,0.654) -- (2.44,0.624) -- (2.445,0.594) -- (2.449,0.564) -- (2.453,0.534) -- (2.457,0.504) -- (2.461,0.474) -- (2.464,0.443) -- (2.467,0.413) -- (2.469,0.383) -- (2.471,0.353) -- (2.473,0.322) -- (2.474,0.292) -- (2.475,0.262) -- (2.476,0.248) -- (-2.167,-0.996) -- cycle;
\fill[colAd!14] (0.148,0.048) -- (2.253,0.504) -- (1.163,-0.102) -- cycle;
\foreach \x/\y in {0.056/0.054,-0.119/-0.149,-0.255/-0.199,0.067/0.194,-0.297/-0.161,0.433/0.163,0.177/-0.075,0.019/0.097,-0.963/-0.318,-1.368/-0.536,-1.356/-0.394,-0.927/-0.213,0.192/0.027,-1.87/-0.572,0.023/0.021,-1.107/-0.359,-0.668/-0.285,0.914/0.139,0.01/0.119,-0.384/-0.118,0.148/0.048,-0.888/-0.228,1.17/0.11,0.727/0.211,-0.499/0.13,0.695/0.028,0.103/0.104,-0.104/0.062,-0.009/0.085,1.203/0.233,0.237/0.003,0.202/-0.102,-0.378/-0.127,0.724/0.345,-0.936/-0.355,0.632/-0.093,-0.291/-0.091,1.017/0.363,-0.177/-0.096,-0.18/0.152,-0.257/-0.109,0.342/0.076,-0.052/-0.161,0.07/-0.04,0.948/0.34,0.024/0.094,-0.234/0.076,0.041/0.088,-0.948/-0.208,-0.142/-0.156,0.118/0.327,-0.56/-0.232,0.208/0.121,-0.065/-0.045,0.592/0.227,-0.735/-0.207,0.127/-0.105,0.294/-0.034,0.812/0.243,0.153/-0.037,0.038/-0.253,-0.825/-0.173,0.001/0.145,0.216/0.095,0.722/0.107,1.899/0.48,0.605/-0.141,0.207/0.083,0.774/-0.075,0.42/0.203,1.502/0.109,1.664/0.187,0.941/0.521,0.496/0.154,1.475/0.161,2.253/0.504,1.19/0.142,0.273/-0.046,1.163/-0.102} \fill[black!55] (\x,\y) circle (1.05pt);
\draw[vec] (0.148,0.048) -- (2.253,0.504);
\draw[vec] (0.148,0.048) -- (1.163,-0.102);
\node[fmark] at (0.148,0.048) {};
\node[tag,anchor=north] at (0.148,-0.072) {$x_0$};
\node[fmark] at (2.253,0.504) {};
\node[tag,anchor=south] at (2.253,0.624) {$x_1$};
\node[fmark] at (1.163,-0.102) {};
\node[tag,anchor=north] at (1.163,-0.222) {$x_2$};
\end{scope}
\draw[black!35,rounded corners=1.5pt] (-2.65,-1.7) rectangle (2.65,1.7);
\node[tag,text=black!60,anchor=north east] at (2.59,1.64) {$\mathcal R$};
\node[tag,text=colAd,anchor=south east] at (2.59,-1.64) {columns of $V$: $x_j-x_0$};
\node[ttl,anchor=south] at (0,1.76) {(a) retained points};
\end{scope}
\draw[-{Stealth[length=2.2mm]},thick,black!60] (2.77,0) -- (3.48,0) node[midway,above,font=\small] {$T$};
\begin{scope}[xshift=5.3cm]
\begin{scope}
\clip (-1.7,-1.7) rectangle (1.7,1.7);
\draw[black!8] (-1.388,-1.388) -- (-1.388,1.388) (-1.388,-1.388) -- (1.388,-1.388);
\draw[black!8] (-0.694,-1.388) -- (-0.694,1.388) (-1.388,-0.694) -- (1.388,-0.694);
\draw[black!8] (0,-1.388) -- (0,1.388) (-1.388,0) -- (1.388,0);
\draw[black!8] (0.694,-1.388) -- (0.694,1.388) (-1.388,0.694) -- (1.388,0.694);
\draw[black!8] (1.388,-1.388) -- (1.388,1.388) (-1.388,1.388) -- (1.388,1.388);
\draw[black!55,densely dashed,semithick] (-1.388,-1.388) rectangle (1.388,1.388);
\fill[colAd!14] (0,0) -- (0.694,0) -- (0,0.694) -- cycle;
\foreach \x/\y in {-0.007/-0.049,-0.214/0.262,-0.277/0.3,0.121/-0.308,-0.249/0.212,0.142/-0.1,-0.108/0.243,0.027/-0.144,-0.48/0.236,-0.731/0.481,-0.601/0.219,-0.38/0.053,-0.013/0.058,-0.831/0.344,-0.041/0,-0.536/0.255,-0.411/0.294,0.184/0.141,0.046/-0.189,-0.221/0.095,0/0,-0.388/0.097,0.192/0.299,0.224/-0.07,-0.013/-0.416,0.055/0.259,0.044/-0.122,-0.021/-0.129,0.013/-0.134,0.309/0.081,-0.029/0.122,-0.129/0.304,-0.229/0.115,0.345/-0.323,-0.51/0.317,-0.063/0.461,-0.185/0.082,0.401/-0.238,-0.174/0.138,0.05/-0.329,-0.196/0.13,0.051/0.027,-0.215/0.31,-0.09/0.133,0.371/-0.223,0.025/-0.137,-0.026/-0.207,0.022/-0.118,-0.379/0.036,-0.224/0.266,0.248/-0.536,-0.348/0.238,0.073/-0.112,-0.112/0.087,0.221/-0.156,-0.349/0.12,-0.141/0.278,-0.055/0.214,0.265/-0.096,-0.076/0.161,-0.287/0.52,-0.33/0.02,0.068/-0.243,0.051/-0.06,0.13/0.122,0.625/-0.099,-0.11/0.54,0.039/-0.041,-0.027/0.485,0.177/-0.181,0.236/0.436,0.329/0.355,0.534/-0.566,0.142/-0.057,0.279/0.328,0.694/0,0.224/0.248,-0.069/0.228,0/0.694} \fill[black!55] (\x,\y) circle (1.05pt);
\draw[vec] (0,0) -- (0.694,0);
\draw[vec] (0,0) -- (0,0.694);
\node[fmark] at (0,0) {};
\node[tag,anchor=north east] at (0.056,-0.056) {$0$};
\node[fmark] at (0.694,0) {};
\node[tag,anchor=north] at (0.694,-0.069) {$e_1$};
\node[fmark] at (0,0.694) {};
\node[tag,anchor=east] at (-0.069,0.694) {$e_2$};
\end{scope}
\draw[black!35,rounded corners=1.5pt] (-1.7,-1.7) rectangle (1.7,1.7);
\node[tag,anchor=north west] at (-1.367,1.367) {$[-2,2]^d$};
\node[ttl,anchor=south] at (0,1.76) {(b) in the coordinates $T$};
\end{scope}
\end{tikzpicture}
\caption{The coordinates of Lemma~\ref{lem:frame}, computed for a pilot
sample in $\R^2$. (a)~The retained points (those in the region
$\mathcal R$, shaded). The algorithm picks a retained point $x_0$ and, by
pivoting on the largest residual, further retained points $x_1,\ldots,x_d$;
the differences $x_j-x_0$ form the columns of $V$. No single exchange
of one of $x_1,\ldots,x_d$ for another retained point can more than double
the volume of the shaded simplex; this makes the frame an approximate
barycentric spanner~\cite{awerbuch2004adaptive}. (b)~In the coordinates
$T(x)=V^{-1}(x-x_0)$ the frame becomes $0,e_1,\ldots,e_d$, and every retained
point has all coordinates in $[-2,2]$ (dashed box). The thin, tilted cloud becomes a well-spread one.}
\label{fig:frame}
\end{figure}

The first lemma explains how to use barycentric spanners to find $T$ given a set of points $\{x_0,...,x_N\}$ that survived (at every node we use a fresh set of points to compute $T$).

\begin{lemma}[Coordinate system via barycentric spanners \cite{awerbuch2004adaptive}]\label{lem:frame}
    If the retained points span $\R^d$ affinely, one can construct an invertible map $T(x)=V^{-1}(x-x_0)$ sending them into $[-2,2]^d$, with $0,e_1,\ldots,e_d$ among their images, in $N\poly(d)$ operations.
\end{lemma}


\begin{proof}
    Fix any retained point $x_0$ and consider the set
    \[
        S=\{x-x_0:x\text{ is a retained point}\}.
    \]
    By assumption, $S$ spans $\R^d$. By the approximate
    barycentric spanner theorem of Awerbuch and Kleinberg
    \cite[Proposition~2.4]{awerbuch2004adaptive}, we can
    compute a basis $v_1,\ldots,v_d\in S$ such that every
    $y\in S$ can be expressed as
    $y=\sum_{j=1}^d\alpha_jv_j$ with $|\alpha_j|\le2$. Setting $V=[v_1,\ldots,v_d]$ and
    $T(x)=V^{-1}(x-x_0)$ gives the desired properties,
    since $T(x_0)=0$ and $T(x_0+v_j)=e_j$. The construction uses $O(d^2\log(2d))$ linear
    optimization oracle calls, each implementable in
    $O(Nd)$ operations by scanning the retained points.
    Thus the total cost is $N\poly(d)$.
\end{proof}

\subsection{Properties of retained samples at each node}
For the analysis fix $L_iL_i^\top=Q_i$ and represent a sample from component $i$ by $X=\mu_i+L_iZ$ with $Z\sim\Normal(0,I)$.
For every component, define its central ellipsoid
\[
\mathcal C_i=\{\mu_i+L_iz:\|z\|\le B^2\}.
\]
We will think of this as the region containing essentially all the probability mass of \(G_i\).
Our inductive invariant is the following: For every heavy component \(G_i\), there exists a path in the tree along which we either recover \(G_i\) accurately or preserve its entire central ellipsoid.

Also, let us define
\begin{equation}
    \mathcal K_i(\mathcal R)\triangleq\{z:\norm{z}\le r_\star,\ \mu_i+L_iz\in\mathcal R\}\,,\qquad r_\star\triangleq B^3/w\,.
\end{equation}
The sets $\mathcal K_i(\mathcal R)$ are compact and convex, since the regions are intersections of closed ellipsoids and slabs. Write $\vol$ for $d$-dimensional volume and set $\upsilon\triangleq w^5B^{-40}$. We will control the depth of the tree using the volume of the sets $\mathcal K_i$.

The next lemma collects what we need from the pilot sample. Part~(i) says that heavy components remain visible under the computed transformation, which is the hypothesis of Lemma~\ref{lem:local}(ii). Part~(ii) says that no retained pilot point comes from a latent body of tiny volume, which is used in the depth bound.

\begin{lemma}[Pilot concentration]\label{lem:pilot}
    Conditionally on the past, except with probability $O(w^3B^{-14})$, the following hold simultaneously: Assume that the current node has region $\mathcal R$ and let $T$ be the barycentric spanner computed by the retained points:
    \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
        \item if $\lambda_i\ge w$ and $\mathcal C_i\subseteq\mathcal R$, the retained points span $\R^d$ affinely and $\E_{G_i}\norm{T(X)}^2\le8d$;
        \item every retained point from component $j$ satisfies $Z\in\mathcal K_j(\mathcal R)$ and $\vol\mathcal K_j(\mathcal R)\ge\upsilon$.
    \end{enumerate}
\end{lemma}

Property (i) is what we need to use the \textsc{LocalList} algorithm of Lemma~\ref{lem:local}. Property (ii) 
allows us to argue that the tree search will terminate quickly.

\begin{proof}
    \textbf{A lower bound on the empirical second moment.} Let $I_r$ denote the component label of pilot observation $r$ and let $N_i$ count the observations of label $i$ before restriction. By Chernoff's inequality, $N_i\ge Nw/2$ for all heavy labels except with probability $ke^{-Nw/8}$. Condition on the labels. With $\widetilde Z\triangleq(1,Z^\top)^\top$, define for each such $i$
    \begin{equation}
        M_i\triangleq\frac1{N_i}\sum_{r:I_r=i}\widetilde Z_r\widetilde Z_r^\top\,\ind\{\norm{Z_r}\le B^2\}\,.
    \end{equation}
    Before truncation the expected matrix is $I_{d+1}$. Truncation costs at most $1/4$ in operator norm by the Cauchy--Schwarz inequality, the Gaussian tail bound and $\E(u^\top\widetilde Z)^4\le3$ for every unit $u$. Each summand has entries bounded by $2B^4$. Hoeffding's inequality with entrywise tolerance $1/(4(d+1))$ gives $M_i\succeq I_{d+1}/2$ for every heavy label except with probability at most
    \begin{equation}
        2k(d+1)^2\exp\Bigl(-\frac{cNw}{B^8(d+1)^2}\Bigr)=O(w^3B^{-14})\,.
    \end{equation}

    \textbf{Proof of (i).} If $\mathcal C_i\subseteq\mathcal R$, all its central pilot points were retained. The matrix bound implies that they span affinely, since $L_i$ is invertible. For every affine functional $f$ it also gives
    \begin{equation}
        \E_{G_i}f(X)^2\le\frac2{N_i}\sum_{r:I_r=i}f(X_r)^2\,\ind\{\norm{Z_r}\le B^2\}\,.
    \end{equation}
    This holds for the data-dependent coordinates of $T$, each of which has absolute value at most two on the central pilot points. Summing over coordinates proves (i).

    \textbf{Proof of (ii).} A Gaussian tail bound gives $\PP(\max_r\norm{Z_r}>r_\star)\le N2^{d/2}e^{-r_\star^2/4}$. The probability that one observation has latent coordinate in a set $\mathcal K_j(\mathcal R)$ of volume below $\upsilon$ for its own label $j$ is at most $\sum_j\lambda_j\upsilon=\upsilon$, since the standard Gaussian density is bounded by one. A union bound gives failure probability at most $N2^{d/2}e^{-r_\star^2/4}+N\upsilon=O(w^3B^{-14})$.
\end{proof}

\subsection{The recursion and its invariants}
\label{sec:single-recursion}
The goal of this section is to argue about properties of searching over the tree. 
The search is because our ultimate goal is to find an affine transformation that will allow us to transfer additive guarantees to Hellinger accuracy (i.e., we want to find coordinates in which a component is simultaneously bounded enough for the local-list algorithm to find it and sufficiently well-conditioned for additive accuracy to imply Hellinger accuracy.).

Recall that at each node we perform the following steps, inspired by the seminal work of \cite{brubaker2008isotropic}:
\begin{enumerate}
    \item Compute the transformation \(T\).
    \item Run the local-list algorithm to obtain candidate Gaussian parameters.
    \item Apply the consistency test against all ancestors.
    \item Cluster the surviving candidates.
    \item For each cluster, either output a reference or create a child.
\end{enumerate}

 Recall that each node $u$ of the tree stores the following
    information:
    \begin{itemize}
        \item A region $\mathcal R_u\subseteq\R^d$, which determines
        which pilot observations are retained when computing the
        transformation $T_u$.
        \item A sequence of records $(T_a,C_a)$, one for each
        ancestor $a$ of $u$, where $T_a$ is the transformation
        computed at $a$ and $C_a$ is the cluster that generated
        the branch leading to $u$.
    \end{itemize}
    At the root, $\mathcal R_u=\R^d$ and the sequence of records
    is empty.

The width lemma guarantees that the tree search does not branch exponentially and that the final list contains at most \(k\) reference Gaussians. This follows because the local-list algorithm satisfies soundness. 

\begin{lemma}[Width]\label{lem:width}
    At each level there are at most $k$ clusters. Across all levels at most $k$ clusters output a reference.
\end{lemma}
\begin{proof}
     Recall that, at each node, we run the local-list algorithm
    in the coordinates given by $T_u$ and discard all candidates
    that fail the consistency test against any ancestor.
    We then construct a graph whose vertices are the surviving
    candidates, connecting two candidates $z,z'$ whenever
    $D(z,z')\le g_0$. A \emph{cluster} is a connected component
    of this graph. In particular, for any two distinct clusters
    $C,C'$ at the same node,
    \[
        D(z,z')>g_0
        \qquad\text{for every }z\in C,\ z'\in C'\,.
    \]
    Each cluster either outputs a reference or generates a child
    whose sequence of records is obtained by appending $(T_u,C)$
    to the current sequence.

    The key observation is that the consistency test prevents
    the same true Gaussian component from giving rise to clusters
    on different branches of the tree. We formalize this observation
    in three steps.

    \paragraph{Step 1. Associate each cluster with a true component.}
    Consider a node with transformation $T$. By the soundness
    guarantee of Lemma~\ref{lem:local}(i), for every cluster $C$
    there exists a label $i\in[k]$ such that
    \[
        D(z_i(T),C)\le 3\nu\,.
    \]
    We call any such label a \emph{witness} of $C$.

    \paragraph{Step 2. Every witness is consistent with the entire path.}
    Suppose that $i$ witnesses a cluster $C$ at the current node.
    We claim that, for every ancestor $a$ with recorded cluster $C_a$,
    \begin{equation}\label{eq:witness-consistency}
        D(z_i(T_a),C_a)<g_0/3\,.
    \end{equation}
    In words, when expressed in the coordinates of any ancestor,
    the true component $G_i$ must be close to the cluster that
    generated the current branch.

    To see this, let $z\in C$ satisfy $D(z,z_i(T))\le3\nu$.
    Recall that the change of coordinates from the current node
    to ancestor $a$ is given by
    \[
        T_a\circ T^{-1}(y)=A_ay+c_a\,.
    \]
    The retained pilot points mapped by $T$ to $0,e_1,\ldots,e_d$
    satisfy the inherited ball constraint $\norm{T_a(x)}\le B^5$.
    Consequently,
    \[
        \norm{c_a}\le B^5,\qquad
        \norm{A_ae_j}\le 2B^5
        \quad\text{for every }j\in[d]\,.
    \]
    Hence $\opn{A_a}\le2\sqrt d B^5\le B^6$, so the induced
    transformation $\Psi_a$ of Gaussian parameters is
    $B^{12}$-Lipschitz in $D$.

    Since $z$ passed the consistency test against ancestor $a$,
    the triangle inequality gives
    \begin{align*}
        D(z_i(T_a),C_a)
        &\le D\bigl(\Psi_a(z_i(T)),\Psi_a(z)\bigr)
             +D(\Psi_a(z),C_a)\\
        &\le 3B^{12}\nu+g_0/4\\
        &<g_0/3\,,
    \end{align*}
    proving~\eqref{eq:witness-consistency}.

    \paragraph{Step 3. Different branches have distinct witnesses.}
    Consider two clusters on different branches and suppose,
    towards a contradiction, that they share a witness $i$.
    Let $a$ be the node at which their paths first diverge,
    and let $C_a$ and $C_a'$ be the two distinct clusters
    responsible for this divergence.

    By~\eqref{eq:witness-consistency}, we have
    \[
        D(z_i(T_a),C_a)<g_0/3
        \qquad\text{and}\qquad
        D(z_i(T_a),C_a')<g_0/3\,.
    \]
    If one of the two clusters is itself at node $a$, the
    corresponding inequality follows directly from Step~1.
    Thus $C_a$ and $C_a'$ contain two estimates at distance
    less than $2g_0/3$, contradicting the clustering rule.

    \paragraph{Conclusion.}
    At any fixed level, all clusters have distinct witnesses.
    Since there are only $k$ true components, there are at most
    $k$ clusters at that level.

    Finally, whenever a cluster outputs a reference, its branch
    terminates. Therefore, no output cluster can be a descendant
    of another output cluster. The same argument shows that all
    output clusters have distinct witnesses, even across different
    levels. Hence the algorithm outputs at most $k$ references
    in total.
\end{proof}


Next we show that no heavy component is lost, and that every output is accurate in Hellinger distance.

\begin{lemma}[Preservation and accuracy]\label{lem:preserve}
    Each output reference is within Hellinger distance $B^{-5}$ of some $G_i$. Every component $i$ with $\lambda_i\ge w$ admits a path along which, at every node, either such a reference for $G_i$ is output or the next child retains $\mathcal C_i$.
\end{lemma}

\begin{proof}
    Fix a heavy component $G_i$, i.e., $\lambda_i\ge w$. We show
    that there exists a path along which the algorithm preserves
    $G_i$ until it obtains a sufficiently accurate reference for it.

    \paragraph{The inductive invariant.}
    Focus on the central region $\mathcal C_i$ of $G_i$ (this is a region containing essentially all the probability mass of $G_i$). 
    Suppose that we are at a node with region $\mathcal R$,
    transformation $T$, and ancestor records $(T_a,C_a)$.
    We maintain the following two properties:
    \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
        \item The current region contains the entire central
        ellipsoid of $G_i$, i.e., $\mathcal C_i\subseteq\mathcal R$.
        \item Every recorded ancestor cluster contains an accurate
        estimate of $G_i$ in the corresponding coordinates, i.e.,
        \[
            D(z_i(T_a),C_a)\le 7\nu
            \qquad\text{for every ancestor }a.
        \]
    \end{enumerate}
    Both properties hold trivially at the root, where
    $\mathcal R=\R^d$ and there are no ancestor records.
    We show that the algorithm either outputs an accurate reference
    for $G_i$ or creates a child satisfying the same two properties.

    \paragraph{Obtaining an accurate candidate.}
    Write $(m,S)\triangleq z_i(T)$ for the true parameters of $G_i$
    in the current node coordinates. Since
    $\mathcal C_i\subseteq\mathcal R$, Lemma~\ref{lem:pilot}
    guarantees that
    \[
        \E_{G_i}\norm{T(X)}^2\le 8d\,.
    \]
    Hence, by Lemma~\ref{lem:local}(ii), the local list contains
    a candidate $z$ satisfying $D(z,(m,S))\le 7\nu$.

    We first verify that this candidate survives the consistency
    test. Recall from the proof of Lemma~\ref{lem:width} that
    $\Psi_a$ is $B^{12}$-Lipschitz for every ancestor $a$.
    Combining this with the inductive hypothesis gives
    \begin{align*}
        D(\Psi_a(z),C_a)
        &\le D(\Psi_a(z),z_i(T_a))+D(z_i(T_a),C_a)\\
        &\le B^{12}D(z,z_i(T))+7\nu\\
        &\le 7(B^{12}+1)\nu
        <g_0/4\,.
    \end{align*}
    Thus, $z$ passes the consistency test against every ancestor.

    Let $C$ be the cluster containing $z$ and let
    $(\widehat m,\widehat S)$ be its representative.
    Since each cluster contains at most $k$ candidates connected
    by edges of length at most $g_0$, its diameter is at most
    $(k-1)g_0$. Consequently,
    \begin{equation}
        D((\widehat m,\widehat S),(m,S))
        \le 7\nu+kg_0
        \triangleq\vartheta
        \le B^{-115}\,.
    \end{equation}
    We now distinguish the two possible decisions of the algorithm.

    \paragraph{Case 1. The algorithm outputs a reference.}
    Suppose that $\widehat S\succ b_0I$. In this case, the
    smallest eigenvalue of the estimated covariance is sufficiently
    large for our additive approximation to yield a relative
    approximation.

    Indeed, consider the whitening transformation
    \[
        y\mapsto\widehat S^{-1/2}(y-\widehat m)\,,
    \]
    which maps the estimated Gaussian to $\Normal(0,I)$.
    In these coordinates, the mean and covariance errors satisfy
    \begin{align*}
        \norm{\widehat S^{-1/2}(m-\widehat m)}
        &\le b_0^{-1/2}\vartheta
        \le B^{-65}\,,\\
        \Fn{\widehat S^{-1/2}S\widehat S^{-1/2}-I}
        &\le b_0^{-1}\vartheta
        \le B^{-15}\,.
    \end{align*}
    By the affine invariance of Hellinger distance and
    Lemma~\ref{lem:geometry}, the output reference $h$ satisfies
    \[
        \HH(G_i,h)
        \le C(B^{-65}+B^{-15})
        \le B^{-5}\,.
    \]
    Thus, we have successfully recovered $G_i$.

    \paragraph{Case 2. The algorithm creates a child.}
    Otherwise, the algorithm finds a unit vector $v$ satisfying
    \[
        v^\top\widehat S v\le b_0
    \]
    and sets $\alpha=v^\top\widehat m$.
    Although our additive approximation may be insufficient to
    guarantee small Hellinger distance, it is sufficiently accurate
    to identify a thin slab containing the entire central ellipsoid
    of $G_i$.

    Recall that the child region is defined by
    \[
        \mathcal R'
        =\mathcal R
        \cap\{x:\norm{T(x)}\le B^5\}
        \cap\{x:\abs{v^\top T(x)-\alpha}\le s_0B^3\}\,.
    \]
    We verify that every point of $\mathcal C_i$ satisfies both
    new constraints.

    \medskip
    \noindent\emph{The ball constraint.}
    Write
    \[
        T(\mu_i+L_iz)=m+F_iz\,,
        \qquad F_iF_i^\top=S\,.
    \]
    By Lemma~\ref{lem:pilot},
    \[
        \norm{m}^2+\Fn{F_i}^2
        =\E_{G_i}\norm{T(X)}^2
        \le 8d\,.
    \]
    Hence, for every $\norm{z}\le B^2$,
    \[
        \norm{m+F_iz}
        \le \norm{m}+\Fn{F_i}\norm{z}
        \le \sqrt{8d}(1+B^2)
        \le B^5\,.
    \]

    \medskip
    \noindent\emph{The slab constraint.}
    Since our estimates of the mean and covariance are accurate
    up to $\vartheta$, the true projected mean and variance satisfy
    \[
        \abs{v^\top m-\alpha}\le\vartheta\,,
        \qquad
        v^\top Sv\le b_0+\vartheta\,.
    \]
    Consequently, for every $\norm{z}\le B^2$,
    \begin{align*}
        \abs{v^\top(m+F_iz)-\alpha}
        &\le \abs{v^\top m-\alpha}+\abs{v^\top F_iz}\\
        &\le \vartheta+\norm{F_i^\top v}\norm{z}\\
        &\le \vartheta+B^2\sqrt{v^\top Sv}\\
        &\le \vartheta+B^2\sqrt{b_0+\vartheta}\\
        &<s_0B^3\,.
    \end{align*}
    We conclude that $\mathcal C_i\subseteq\mathcal R'$.

    Finally, the child appends the record $(T,C)$ to the sequence
    of ancestor records. Since $C$ contains our original candidate
    $z$, we have $D(z_i(T),C)\le 7\nu$. Thus, both inductive
    properties are preserved, completing the induction.

    \paragraph{Accuracy of every output reference.}
    It remains to verify that every output reference is close to
    some true component, including references produced outside the
    path considered above. By Lemma~\ref{lem:local}(i), every
    cluster representative is within $3\nu$ of the parameters of
    some true component in the current coordinates. Whenever such
    a representative is output, its covariance satisfies
    $\widehat S\succ b_0I$. The whitening argument of Case~1
    therefore gives the desired Hellinger guarantee.
\end{proof}





Finally we show that the search is shallow. 

\begin{lemma}[Depth]\label{lem:depth}
    Every path contains fewer than  
    \[
D_{\max}
=
O\left(kd\log\frac Bw\right)
\]
    refinements.
\end{lemma}

\begin{proof}


 Fix an arbitrary path in the tree. To measure progress along
    this path, we track, for every component $G_i$, the volume
    \[
        V_i(\mathcal R)
        \triangleq\vol\mathcal K_i(\mathcal R)
    \]
    of its remaining region in latent coordinates. Recall that
    \[
        \mathcal K_i(\mathcal R)
        =
        \{z:\norm{z}\le r_\star,\ \mu_i+L_iz\in\mathcal R\}\,.
    \]
    Since the regions along a path are nested, all these volumes
    are nonincreasing.

    The key observation is that every refinement decreases the
    remaining volume of at least one component by a factor of two.
    We say that we \emph{charge} the refinement to this component.
    We will then use Lemma~\ref{lem:pilot}(ii) to bound the number
    of times each component can be charged.

    \paragraph{Step 1. Finding a component to charge.}
    Consider a refinement at a node with region $\mathcal R$
    and transformation $T$. Recall that the child region
    $\mathcal R'$ imposes, in particular, the slab constraint
    \[
        \abs{v^\top T(x)-\alpha}\le s_0B^3\,,
    \]
    where $v$ is a unit vector.

    We first show that some retained pilot point lies far outside
    this slab. Indeed, by the construction of the pilot coordinates,
    the images of the retained pilot points include
    $0,e_1,\ldots,e_d$. Since $v$ is a unit vector, there exists
    some $j\in[d]$ such that
    \[
        \abs{v^\top e_j-v^\top 0}
        =\abs{v_j}\ge\frac1{\sqrt d}\,.
    \]
    Consequently, at least one of these two pilot points must
    satisfy
    \[
        \abs{v^\top T(x)-\alpha}
        \ge\frac1{2\sqrt d}\,.
    \]

    Let $i$ be the label of this observation and charge the
    refinement to component $G_i$. By Lemma~\ref{lem:pilot}(ii),
    its latent coordinate belongs to $\mathcal K_i(\mathcal R)$
    and, moreover,
    \begin{equation}\label{eq:volume-before-charge}
        V_i(\mathcal R)\ge\upsilon\,.
    \end{equation}

    \paragraph{Step 2. A charged component loses at least half
    of its volume.}
    Let $K\triangleq\mathcal K_i(\mathcal R)$ and consider the
    affine functional
    \[
        \ell(z)\triangleq v^\top T(\mu_i+L_iz)\,.
    \]
    In latent coordinates, the refinement restricts $K$ to
    the slab
    \[
        \abs{\ell(z)-\alpha}\le s_0B^3\,.
    \]
    If this slab does not intersect $K$, the remaining volume
    is zero and we are done.

    Otherwise, $K$ contains both a point inside the slab and
    the latent coordinate of the pilot observation identified
    in Step~1. Therefore, the width of $K$ along $\ell$ satisfies
    \begin{align*}
        W
        &\triangleq \max_{z\in K}\ell(z)
                   -\min_{z\in K}\ell(z)\\
        &\ge \frac1{2\sqrt d}-s_0B^3
        \ge \frac1{3\sqrt d}\,.
    \end{align*}

    We now use the following elementary geometric observation.

    \medskip
    \noindent
    \emph{Claim.} Let $K\subseteq\R^d$ be a convex body and
    let $\ell$ be an affine functional of width $W>0$ on $K$.
    Then, for every interval $I$ of length $\delta$,
    \[
        \vol\{z\in K:\ell(z)\in I\}
        \le \frac{d\delta}{W}\vol(K)\,.
    \]

    \medskip
    \noindent
    \emph{Proof of the claim.}
    Consider a cross-section of $K$ perpendicular to
    $\nabla\ell$, with $(d-1)$-dimensional volume $A$.
    By convexity, the two cones obtained by joining this
    cross-section to points minimizing and maximizing $\ell$
    are contained in $K$ and have disjoint interiors.

    The sum of their heights is $W/\norm{\nabla\ell}$.
    Hence,
    \[
        \vol(K)\ge
        \frac{AW}{d\norm{\nabla\ell}}\,.
    \]
    Thus, every such cross-section has volume at most
    \[
        A\le\frac{d\norm{\nabla\ell}}{W}\vol(K)\,.
    \]
    Integrating this bound over a slab of thickness
    $\delta/\norm{\nabla\ell}$ proves the claim.
    For $d=1$, the claim follows immediately by comparing
    interval lengths.
    \hfill$\diamond$

    \medskip
    Applying the claim to our slab, whose projected width is
    $2s_0B^3$, gives
    \begin{align*}
        \frac{V_i(\mathcal R')}{V_i(\mathcal R)}
        &\le \frac{2ds_0B^3}{W}\\
        &\le 6d^{3/2}s_0B^3\\
        &\le B^{-30}<\frac12\,.
    \end{align*}
    Hence, every refinement reduces the remaining volume of
    the charged component by at least a factor of two.

    \paragraph{Step 3. Bounding the number of charges.}
    Fix a component $G_i$. At the root, its latent body is
    contained in the ball of radius $r_\star$, and therefore
    \[
        V_i(\R^d)\le(2r_\star)^d\,.
    \]
    Every time this component is charged, its remaining volume
    decreases by at least a factor of two. All other refinements
    can only decrease its volume further. Consequently, after
    $t$ charges, its remaining volume is at most
    \[
        \frac{(2r_\star)^d}{2^t}\,.
    \]

    On the other hand, by~\eqref{eq:volume-before-charge},
    a component can only be charged if its remaining volume
    is at least $\upsilon$. Thus, each component can be charged
    at most
    \[
        1+\left\lceil
        \log_2\left(\frac{(2r_\star)^d}{\upsilon}\right)
        \right\rceil
    \]
    times along the path.

    Since every refinement is charged to one of the $k$
    components, the total number of refinements is strictly
    smaller than
    \[
        D_{\max}
        \triangleq
        1+k\left(
        1+\left\lceil
        \log_2\left(\frac{(2r_\star)^d}{\upsilon}\right)
        \right\rceil
        \right)
        =O\left(kd\log\frac Bw\right)\,,
    \]
    where we used $r_\star=B^3/w$ and
    $\upsilon=w^5B^{-40}$. The same argument applies to a
    refinement attempted at the last level by considering
    its proposed child region.
\end{proof}

\subsection{Completing the proof}
\label{sec:single-proof}

We now combine the lemmas of the previous sections.

\begin{proof}[Proof of Theorem~\ref{thm:single}]
    \textbf{Correctness.} On the simultaneous success event, Lemmas~\ref{lem:width} and~\ref{lem:depth} show that neither cap interferes with the search, and Lemma~\ref{lem:width} shows that at most $k$ references are output. In particular, by Lemma~\ref{lem:depth}, the path of each heavy label in Lemma~\ref{lem:preserve} must terminate with an output before level $\Dmax+1$. Both Hellinger guarantees now follow from Lemma~\ref{lem:preserve}.

    \textbf{Failure probability.} The caps bound the number of processed nodes on every input by $k\Dmax=O(k^2d\log(2B/w))$. The shared batch satisfies~\eqref{eq:event} except with probability $\xi$ (Lemma~\ref{lem:uniform}). Condition on this batch and the history before each node. The pilot and the randomness used to form the local list are fresh. A union bound up to the first failed node adds at most
    \begin{equation}
        O\bigl(k^2d\log(2B/w)\bigr)\bigl(O(w^3B^{-14})+w^3B^{-15}\bigr)=O(w^2B^{-7})\,,
    \end{equation}
    using $k,d\le B$ and $w\log(1/w)\le1$.

    \textbf{Samples.} Since we use a fresh ''pilot'' datast at each node, we use at most $k\Dmax N\le CB^{14}w^{-1}(1+\log(B/w))^2$ samples, using $k^2d\le B^2$.

    \textbf{Number of operations.} At each node, accumulate the empirical windowed monomials of $T(X)$ through degree $4k-2$ in a single pass costing $n(Cdk)^{O(k)}$ operations. Multinomial expansion supplies all directional moments for all repetitions of Proposition~\ref{prop:crude} without rescanning the shared batch. Over the $O(k^2d\log(2B/w))$ nodes, this costs $(Cdk)^{O(k)}n(1+\log(B/w))$. Selecting the pilot, forming the coordinate system, repeating the scalar fits, and checking the ancestor constraints together cost at most $(Cdk)^{O(k)}(N+(1+\log(B/w))^C)$ operations per node. Substituting the value of $N$ and the number of nodes proves the asserted bounds.
\end{proof}

\section{\textsc{AdaptiveReferences}: Proof of Theorem~\ref{thm:adaptive}}
\label{sec:adaptive}

We have established that \textsc{CoarseReferences}, given a weight
threshold $w$ and a precision parameter $B$, returns at most $k$
references and approximates every component of weight at least $w$
to Hellinger accuracy $B^{-5}$. Our goal in this section is to
strengthen this guarantee by obtaining more accurate references
for heavier components.

The key observation is that increasing the weight threshold reduces
the sample complexity of \textsc{CoarseReferences}. We exploit this
saving to increase the precision parameter. Specifically, we run
\textsc{CoarseReferences} at geometrically increasing weight thresholds
$w_j=2^j\tau$, while simultaneously increasing the precision parameter
as $B_j\asymp B_0 2^{j/L}$.

There are two issues to address. First, we need to ensure that the
total sample complexity of all runs remains comparable to that of
the first run. Second, pooling the output lists may produce several
references for the same component. We show that a simple pruning
procedure reduces the pooled list to at most $k$ references while
preserving the improved approximation guarantees up to a constant
factor.

\begin{proof}[Proof of Theorem~\ref{thm:adaptive}]
Let $J_\tau\triangleq\lfloor\log_2(1/\tau)\rfloor$.
    For each $j=0,\ldots,J_\tau$, let $\mathcal H_j$ denote
    the list returned by \textsc{CoarseReferences} at scale $j$,
    with parameters $(w_j,B_j,\xi_j)$ given by~\eqref{eq:schedule}.
    For convenience, write
    \[
        \delta_j\triangleq B_j^{-5}
    \]
    for the Hellinger accuracy guaranteed at scale $j$.

    \paragraph{Step 1. All calls to \textsc{CoarseReferences} succeed.}
    We first verify that the batch size $n_j$ allocated to each
    scale is sufficient to invoke Theorem~\ref{thm:single}.

    Recall that increasing $B_j$ makes the estimation problem
    more demanding, whereas increasing $w_j$ makes it easier.
    Our choice of parameters ensures that the latter effect
    dominates. Indeed, by~\eqref{eq:batch}, the ratio of the
    required batch size at scale $j$ to the allocated batch
    size $n_j$ is at most
    \[
        C(d^2+j+1)
        \frac{(2B_0)^{6120k}}{B_0^{7000k}}
        2^{-j(1-6120k/L)}\,.
    \]
    Since $L=10^4k$, we have
    \[
        1-\frac{6120k}{L}=0.388>0\,.
    \]
    Thus, the exponential decay in $j$ dominates the factor
    $d^2+j+1$, and the above ratio is at most one simultaneously
    for all $j$, provided that $C_*$ is sufficiently large.

    By Theorem~\ref{thm:single} and a union bound, the probability
    that any of the calls fails is at most
    \[
        \sum_{j=0}^{J_\tau}
        \left(\xi_j+Cw_j^2B_j^{-7}\right)
        <0.03\,,
    \]
    where we used the failure probability schedule
    in~\eqref{eq:schedule}, together with
    \[
        \sum_{j=0}^{J_\tau}w_j^2\le\frac43
        \qquad\text{and}\qquad
        B_j\ge B_0\ge C_*\,.
    \]
 Henceforth, we condition on the simultaneous success of
    all calls. In particular, for every scale $j$, we have
    the following two guarantees:
    \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
        \item \emph{Soundness.} Every $h\in\mathcal H_j$
        satisfies $\HH(G_i,h)\le\delta_j$ for some $i\in[k]$.
        \item \emph{Coverage.} For every $i$ with
        $\lambda_i\ge w_j$, there exists $h\in\mathcal H_j$
        satisfying $\HH(G_i,h)\le\delta_j$.
    \end{enumerate}

\paragraph{Step 2. Pruning the pooled list.}
    Consider the pooled list
    \[
        \mathcal H_{\mathrm{pool}}
        =\bigcup_{j=0}^{J_\tau}\mathcal H_j\,.
    \]
    Although each individual list contains at most $k$ references,
    the pooled list may contain as many as $k(J_\tau+1)$
    references, since the same component may be recovered at
    several different scales.

    To remove redundant references, we process the candidates
    in decreasing order of $B_j$, giving priority to those with
    the strongest accuracy guarantees. Starting with an empty
    list $\mathcal H$, we retain a candidate $h\in\mathcal H_j$
    if and only if
    \[
        \HH(h,h')>2\delta_j
        \qquad\text{for every }h'\in\mathcal H\,.
    \]

    We claim that at most $k$ references survive this procedure.
    To see this, associate each candidate $h\in\mathcal H_j$
    with a true component $G_i$ satisfying
    $\HH(G_i,h)\le\delta_j$, whose existence follows from
    soundness.

    Suppose that two retained references $h\in\mathcal H_j$
    and $h'\in\mathcal H_{j'}$ are associated with the same
    component $G_i$. Without loss of generality, suppose that
    $h'$ was processed first. By the processing order,
    $B_{j'}\ge B_j$, and hence $\delta_{j'}\le\delta_j$.
    The triangle inequality gives
    \begin{align*}
        \HH(h,h')
        &\le \HH(h,G_i)+\HH(G_i,h')\\
        &\le \delta_j+\delta_{j'}\\
        &\le 2\delta_j\,.
    \end{align*}
    Thus, $h$ would have been discarded, a contradiction.

    Consequently, distinct retained references are associated
    with distinct true components, and therefore
    $\abs{\mathcal H}\le k$. Moreover, every retained reference
    is within Hellinger distance $\delta_j\le B_0^{-5}$ of some
    true component. This establishes soundness.

    \paragraph{Step 3. Establishing weight-adaptive coverage.}
    Fix a component $G_i$ with $\lambda_i\ge\tau$.
    Consider the largest scale $j$ at which this component
    is guaranteed to be recovered, namely the unique $j$
    satisfying
    \[
        w_j\le\lambda_i<2w_j\,.
    \]
    Such a scale exists since $w_0=\tau$ and $2w_{J_\tau}>1$.

    By coverage at scale $j$, there exists a candidate
    $h\in\mathcal H_j$ satisfying
    \[
        \HH(G_i,h)\le\delta_j\,.
    \]
    If $h$ survives the pruning procedure, we immediately obtain
    the desired approximation guarantee. Otherwise, $h$ was
    discarded because some previously retained reference
    $h'\in\mathcal H$ satisfied
    \[
        \HH(h,h')\le 2\delta_j\,.
    \]
    In either case, the final list contains a reference within
    Hellinger distance $3\delta_j$ of $G_i$. Hence,
    \begin{align*}
        \rho_i
        &\triangleq\min_{h'\in\mathcal H}\HH(G_i,h')\\
        &\le 3\delta_j\\
        &=3B_j^{-5}\\
        &\le 3B_0^{-5}2^{-5j/L}\\
        &\le 3B_0^{-5}
        \left(\frac{2\tau}{\lambda_i}\right)^{5/L}\,,
    \end{align*}
    where the last inequality follows from
    $2^j=w_j/\tau>\lambda_i/(2\tau)$.

    Finally, since at least one component has weight at least
    $1/k\ge\tau$, the pooled list is nonempty. The first
    candidate processed by the pruning procedure is always
    retained, so $\mathcal H\neq\emptyset$.

    \paragraph{Step 4. Sample complexity.}
    We separately account for the samples used to estimate
    the windowed moments and the fresh pilot samples used
    throughout the tree searches.

    \medskip
    \noindent\emph{Moment estimation.}
    By our choice of the batch sizes in~\eqref{eq:schedule},
    the number of samples allocated to successive scales
    decreases geometrically. Therefore,
    \begin{align*}
        \sum_{j=0}^{J_\tau}n_j
        &\le \tau^{-2}B_0^{7000k}
        \sum_{j=0}^{J_\tau}2^{-j}+J_\tau+1\\
        &\le 2\tau^{-2}B_0^{7000k}+J_\tau+1\,.
    \end{align*}
    In particular, running the algorithm at all scales incurs
    only a constant-factor overhead in the number of samples
    used for moment estimation.

    \medskip
    \noindent\emph{Pilot samples.}
    By Theorem~\ref{thm:single}, the number of pilot samples
    used at scale $j$ is at most
    \[
        CB_j^{14}w_j^{-1}
        \bigl(1+\log(B_j/w_j)\bigr)^2\,.
    \]
    Recall that
    \[
        B_j\le 2B_0 2^{j/L}\,,
        \qquad
        w_j^{-1}=\tau^{-1}2^{-j}\,.
    \]
    Consequently, the total number of pilot samples is at most
    \begin{align*}
        &C\sum_{j=0}^{J_\tau}
        B_j^{14}w_j^{-1}
        \bigl(1+\log(B_j/w_j)\bigr)^2\\
        &\qquad\le
        CB_0^{14}\tau^{-1}
        \log^2(4B_0/\tau)
        \sum_{j\ge0}2^{-j(1-14/L)}\\
        &\qquad\le CB_0^{16}\tau^{-2}\,,
    \end{align*}
    where we used $1-14/L>0$ and the elementary bound
    $\sup_{0<t\le1}t\log^2(2/t)<\infty$.

    Combining the two contributions, the total sample
    complexity is at most
    \[
        \tau^{-2}B_0^{7001k}
    \]
    for sufficiently large $C_*$.

    \paragraph{Step 5. Running time.}
    Set $\Lambda\triangleq1+\log(1/\tau)$.
    We account separately for the cost of scanning the moment
    batches, the remaining tree-search operations, and pruning.

    \medskip
    \noindent\emph{Scanning the moment batches.}
    By Theorem~\ref{thm:single}, the total cost of scanning
    the batches is at most
    \[
        (Cdk)^{O(k)}\log(4B_0)\Lambda
        \sum_{j=0}^{J_\tau}n_j
        \le B_0^{O(k)}\tau^{-2}\Lambda\,.
    \]

    \medskip
    \noindent\emph{Remaining tree-search operations.}
    The cost of drawing the pilot samples and performing the
    remaining search operations is at most
    \begin{align*}
        &(Cdk)^{O(k)}
        \bigl(\log(4B_0)\Lambda\bigr)^C
        \sum_{j=0}^{J_\tau}\frac{B_j^{12}}{w_j}\\
        &\qquad\le
        B_0^{O(k)}\Lambda^C\tau^{-1}
        \sum_{j\ge0}2^{-j(1-12/L)}\\
        &\qquad\le B_0^{O(k)}\tau^{-2}\,,
    \end{align*}
    where the last inequality follows from the convergence
    of the geometric series and
    $\sup_{0<t\le1}t(1+\log(1/t))^C<\infty$.

    \medskip
    \noindent\emph{Pruning.}
    The pooled list contains at most $k(J_\tau+1)$ candidates.
    Since the Hellinger distance between two Gaussians can be
    computed in $\poly(d)$ operations, even comparing all pairs
    of candidates costs at most
    \[
        \poly(d)\,k^2(J_\tau+1)^2
        \le B_0^{O(k)}\tau^{-2}
    \]
    operations.

    Combining these bounds and using
    $\Lambda\le2\log(2/\tau)$, we obtain a total running time of
    \[
        B_0^{O(k)}\tau^{-2}\log(2/\tau)\,,
    \]
    completing the proof.
    
\end{proof}

\section{Proof of the main result}
\label{app:full-proof}

\begin{theorem}\label{thm:mixture}
Let $d,k\ge 1$ be integers, $0<\eps<1$, and
$\M=\sum_{i=1}^k\lambda_i G_i$ be a mixture of $k$ nonsingular Gaussians in $\R^d$.
There is an algorithm that computes a density $\widehat{\M}$ with
$\TV(\M,\widehat{\M})\le\eps$ with probability at least $0.9$, using
\[
 n\le (Cdk)^{O(k)}\eps^{-2}
 \quad\text{i.i.d.\ samples from $\M$ and}\quad
 (Cdk)^{O(k)}\eps^{-2}\log(2/\eps)
 \quad\text{operations},
\]
where $C$ is an absolute constant.
\end{theorem}

\begin{proof}
Set the parameters
\[
 L=10^4 k,\quad D=2L-1,\quad m=\binom{d+D}{D},\quad
 r_0=k\,m(m+1)/2,\quad \eta=\frac{\eps}{12r_0},\quad \tau=\frac{\eta}{2k}.
\]
Let us apply Theorem \ref{thm:adaptive} with $B_0=C_1dk$ for a sufficiently large absolute $C_1$.
With probability at least $0.97$ we obtain $1\le J\le k$ references $h_j$ such that
\[
 \rho_i:=\min_{j\le J}H(G_i,h_j)
 \le 3B_0^{-5}(2\tau/\lambda_i)^{5/L}\qquad(\lambda_i\ge\tau).
\]
Let $v_j$ denote the normalized Hermite polynomials of degree at most $D$ in coordinates whitening $h_j$ (which is a known Gaussian of the list). Following \cite{chenkalavasis2026psd}, we can define the class of densities
\[
 p_A=\sum_{j=1}^J h_j\,v_j^\top A_jv_j,\qquad
 \A=\Big\{(A_j)_{j=1}^J:A_j\succeq0,\ \sum_j\operatorname{tr} A_j=1\Big\}.
\]

\noindent\step{Approximating a component using a nearby reference}
We first show that the closer a reference is to a component, the
more accurately we can approximate that component at a fixed
polynomial degree. Specifically, for any two non-singular Gaussians
$G,h$, we claim that
\begin{equation}\label{eq:local-approximation}
    \inf_{\substack{P\neq 0\\ \deg(P)\le 2L-1}}
    \TV\left(G,\frac{hP^2}{\E_h[P^2]}\right)
    \le \min\{1,(C_0 H(G,h))^L\}
\end{equation}
for a sufficiently large absolute constant $C_0$.

Let $u=H(G,h)$. We may assume that $0<u<1/C_0$, since
otherwise the choice $P=1$ suffices. Working in coordinates
whitening $h$, write $G=N(\mu,Q)$ and define
\[
    B=(Q-I)(Q+I)^{-1},
    \qquad
    b_0=(Q+I)^{-1}\mu.
\]
By Lemma~\ref{lem:geometry}, there exists an absolute constant
$K$ such that $\|B\|_F+\|b_0\|\le Ku$.

Following~\cite{chenkalavasis2026psd}, let $c_\xi$ denote the
Hermite coefficients of $\sqrt{G/h}$ and consider the weighted
sum of their squares
\[
    S_s=\sum_{\xi\in\mathbb N_0^d}s^{|\xi|}c_\xi^2.
\]
The key observation is that the proximity of $G$ and $h$ allows
us to take $s$ inversely proportional to their Hellinger distance.
Indeed, choosing
\[
    s=\frac{1}{2Ku}\ge2,
\]
we have $s\|B\|_{\rm op}\le1/2$. Consequently, by
\cite[Claim~A.3]{chenkalavasis2026psd}, using that the
Gaussian affinity is at most one, we obtain
\[
    \log S_s
    \le s^2\|B\|_F^2+2s\|b_0\|^2
    \le 1.
\]
Let $P_D$ be the degree-$D$ Hermite truncation of $\sqrt{G/h}$.
By \cite[Claim~3.3]{chenkalavasis2026psd} and our choice
$D=2L-1$, we have
\[
    \E_h\left[\left(P_D-\sqrt{G/h}\right)^2\right]
    \le s^{-(D+1)}S_s
    \le e(2Ku)^{2L} \approx  O(H(G,h))^{O(L)}.
\]
Applying \cite[Lemma~3.7]{chenkalavasis2026psd} and using
$\TV\le H$ establishes~\eqref{eq:local-approximation},
upon choosing $C_0$ sufficiently large.

\noindent \step{Combining the componentwise approximations}
For each component $G_i$, choose a closest reference
$h_{j(i)}$, so that $H(G_i,h_{j(i)})=\rho_i$.
By~\eqref{eq:local-approximation}, there exists a polynomial
$P_i$ of degree at most $D$ such that the density
\[
    p_i=\frac{h_{j(i)}P_i^2}{\E_{h_{j(i)}}[P_i^2]}
\]
satisfies $\TV(G_i,p_i)\le\min\{1,(C_0\rho_i)^L\}$.
Combining these densities with weights $\lambda_i$ via the
rank-one matrix construction of
\cite[Section~4.2]{chenkalavasis2026psd} gives $A_*\in\A$ with
\begin{equation}\label{eq:mixture-approximation}
    \TV(\M,p_{A_*})
    \le \sum_{i=1}^k\lambda_i\TV(G_i,p_i)
    \le \sum_{i=1}^k\lambda_i
        \min\{1,(C_0\rho_i)^L\}.
\end{equation}

We now see why the weight-adaptive guarantee of
Theorem~\ref{thm:adaptive} suffices. We claim that every
component contributes at most $\tau$ to the right-hand side
of~\eqref{eq:mixture-approximation}.

Indeed, for a component with $\lambda_i<\tau$, this follows
immediately since its contribution is at most its weight.
For a component with $\lambda_i\ge\tau$, the coverage guarantee
and our choice $B_0^5\ge6C_0$ give
\begin{align*}
    \lambda_i(C_0\rho_i)^L
    &\le \lambda_i(3C_0B_0^{-5})^L
        \left(\frac{2\tau}{\lambda_i}\right)^5 \\
    &\le 2^{5-L}\tau
        \left(\frac{\tau}{\lambda_i}\right)^4
    \le \tau.
\end{align*}
Summing over all components, we conclude that
\[
    \TV(\M,p_{A_*})\le k\tau=\frac{\eta}{2}\le\eta.
\]

Apply Lemma~\ref{lem:fit} on fresh data. Since $r=Jm(m+1)/2\le r_0$, the TV error is at most $12r_0\eta=\eps$.
The total failure probability is at most $0.03+0.05$.
The reference stage uses at most $B_0^{7001k}\tau^{-2}$ samples and
$B_0^{O(k)}\tau^{-2}\log(2/\tau)$ operations.
Since $r_0=(Cdk)^{O(k)}$ and $\tau^{-1}=24kr_0/\eps$, both stages fit the claimed bounds.
\end{proof}

\subsection{Fitting the PSD family in total variation}

We now explain how to efficiently fit the PSD family in total
variation distance. Our approach is based on the observation
that the total variation distance between any two candidate
densities is witnessed by a bounded test, namely the sign of
their difference. Moreover, the expectation of every such test
under a candidate density $p_A$ is a linear function of $A$.

The main challenge is that there are infinitely many such tests.
We show that one can efficiently select at most $r$ of them,
where $r$ is the dimension of the parameter space, such that
matching their expectations suffices to control the total
variation distance up to a factor of $O(r)$. 

\begin{lemma}\label{lem:fit}
Fix the references $h_1,\ldots,h_J$ and the degree $D\ge1$.
Let $R=Jm$ and $r=Jm(m+1)/2$. Suppose that there exists
$A_*\in\A$ such that
\[
    \TV(P,p_{A_*})\le\eta
\]
for some $0<\eta<1$. Then, with probability at least $0.95$,
there is an algorithm that computes $\widehat A\in\A$ satisfying
\[
    \TV(P,p_{\widehat A})\le12r\eta
\]
using $O(\eta^{-2}\log(2r))$ independent samples from $P$ and
$\poly(d,r)\eta^{-2}\log(2/\eta)$ operations.
\end{lemma}

\begin{proof}
We identify the space of symmetric matrix blocks with $\R^r$
using Frobenius-orthonormal coordinates. In particular,
every $A\in\A$ satisfies $\|A\|\le1$.

\noindent \step{Expressing total variation through bounded tests}
Following \cite[Eq.~(5)]{chenkalavasis2026psd}, consider the
reference density $b$ and the associated feature map
$Z:\R^d\to\R^r$ defined by
\[
    b(x)=\frac{1}{R}\sum_{j=1}^J h_j(x)\|v_j(x)\|^2,
    \qquad
    Z(x)=\frac{1}{b(x)}
    \bigl(h_j(x)v_j(x)v_j(x)^\top\bigr)_{j=1}^J.
\]
The advantage of this normalization is that, for every
$A\in\A$ and $x\in\R^d$,
\[
    \frac{p_A(x)}{b(x)}=\ip{A}{Z(x)}
    \qquad\text{and}\qquad
    \|Z(x)\|\le R,
\]
where the second inequality follows since the blocks of
$Z(x)$ are PSD and their traces sum to $R$. 

For every direction $u\in\R^r$, define the bounded test
\[
    s_u(x)\triangleq\operatorname{sign}\ip{u}{Z(x)}
\]
with $\operatorname{sign}(0)=1$, and associate to it the vector
\[
    w(u)\triangleq\E_{X\sim b}[Z(X)s_u(X)].
\]
Observe that the expectation of this test under any candidate
density is linear in its parameters. Indeed,
\[
    \E_{X\sim p_A}[s_u(X)]
    =\E_{X\sim b}\bigl[\ip{A}{Z(X)}s_u(X)\bigr]
    =\ip{A}{w(u)}.
\]
Moreover, for any $A,A'\in\A$, the test $s_{A-A'}$ is precisely
the sign of $p_A-p_{A'}$. Consequently,
\begin{equation}\label{eq:tv-witness}
    2\TV(p_A,p_{A'})
    =\E_{X\sim b}\bigl|\ip{A-A'}{Z(X)}\bigr|
    =\ip{A-A'}{w(A-A')}.
\end{equation}

Our goal is therefore to find a small collection of vectors
that approximately spans all the vectors $w(u)$ with bounded
coefficients (similar type of questions have appeared in low-rank MDPs, e.g., \cite{mhammedi2023efficient}).

\noindent \step{Estimating the test vectors}
Using \cite[Claim~B.2]{chenkalavasis2026psd}, draw
$N=\lceil CR^2r/\eta^2\rceil$ independent samples from the
known density $b$. Let $b_N$ denote their empirical distribution
and define
\[
    \widehat w(u)\triangleq\E_{b_N}[Zs_u].
\]
We claim that, with probability at least $0.98$,
\begin{equation}\label{eq:uniform-test-vectors}
    \sup_{u\in\R^r}\|\widehat w(u)-w(u)\|\le\eta.
\end{equation}

To see this, fix a unit vector $a\in\R^r$ and consider the
function
\[
    f_{u,a}(x)=s_u(x)\ip{a}{Z(x)}.
\]
This function takes values in $[-R,R]$, and each of its
superlevel sets is a union of two intersections of halfspaces
in the feature space. Indeed,
\begin{align*}
    \{f_{u,a}>t\}
    ={}&\{\ip{u}{Z}\ge0,\ \ip{a}{Z}>t\}\\
       &{}\cup\{\ip{u}{Z}<0,\ \ip{a}{Z}<-t\}.
\end{align*}
Thus, the class of these sets, as $u,a,t$ vary, has VC
dimension $O(r)$. Applying~\eqref{eq:vc} and integrating over
$t\in[-R,R]$, we obtain, for sufficiently large $C$,
\[
    \sup_{u,\|a\|=1}
    \left|\E_{b_N}[f_{u,a}]-\E_b[f_{u,a}]\right|
    \le\eta
\]
with probability at least $0.98$.
This proves~\eqref{eq:uniform-test-vectors} by duality of the
Euclidean norm.

\noindent \step{Selecting a small collection of tests}
We adapt the barycentric spanner argument of
Lemma~\ref{lem:frame}. Specifically, we seek a basis
$w_1,\ldots,w_r$ such that every empirical test vector
$\widehat w(u)$ can be written as a linear combination of
the basis vectors with coefficients in $[-2,2]$.

Initialize $w_i=\eta e_i$ for every $i\in[r]$ and let
$u_1,\ldots,u_r$ be the corresponding dual basis, satisfying
\[
    \ip{u_i}{w_j}=\delta_{ij}.
\]
The key observation is that we can efficiently find the test
vector with the largest absolute coefficient along any given
basis vector. Indeed, for every $i\in[r]$,
\begin{equation}\label{eq:max-test}
    \sup_{u\in\R^r}|\ip{u_i}{\widehat w(u)}|
    =\E_{b_N}|\ip{u_i}{Z}|
    =\ip{u_i}{\widehat w(u_i)}.
\end{equation}
The upper bound follows from $|s_u|\le1$, and equality is
attained by choosing $u=u_i$.

This suggests the following iterative procedure. Whenever
there exists $i\in[r]$ such that
\[
    \ip{u_i}{\widehat w(u_i)}>2,
\]
replace $w_i$ by $\widehat w(u_i)$, store the corresponding
test $s_{u_i}$, and recompute the dual basis. The stored test
remains unchanged until its column is replaced again.

To bound the number of iterations, consider the absolute
determinant of the matrix $W=[w_1,\ldots,w_r]$. By
multilinearity of the determinant, each replacement increases
$|\det W|$ by a multiplicative factor of
$\ip{u_i}{\widehat w(u_i)}>2$. On the other hand, the initial
determinant is $\eta^r$ and, by Hadamard's inequality,
$|\det W|\le R^r$ throughout the procedure. Thus, the algorithm
terminates after $O(r\log(2R/\eta))$ iterations.

At termination, by~\eqref{eq:max-test}, every empirical test
vector admits a representation
\begin{equation}\label{eq:test-spanner}
    \widehat w(u)=\sum_{i=1}^r\alpha_i(u)w_i,
    \qquad
    |\alpha_i(u)|\le2.
\end{equation}

\noindent \step{From selected tests to total variation}
We now show that controlling the discrepancies along the
selected basis vectors suffices to control the total variation
distance between any two candidate densities.

Indeed, fix $A,A'\in\A$ and put $u=A-A'$. Since $\|u\|\le2$,
combining~\eqref{eq:tv-witness},
\eqref{eq:uniform-test-vectors} and~\eqref{eq:test-spanner},
we obtain
\begin{align*}
    2\TV(p_A,p_{A'})
    &=\ip{u}{w(u)}\\
    &\le 2\eta+\ip{u}{\widehat w(u)}\\
    &\le 2\eta+2\sum_{i=1}^r|\ip{u}{w_i}|\\
    &\le 2\eta+2r\max_{i\in[r]}|\ip{u}{w_i}|.
\end{align*}
Consequently, simultaneously for all $A,A'\in\A$,
\begin{equation}\label{eq:tv-selected-tests}
    {
    \TV(p_A,p_{A'})
    \le \eta+r\max_{i\in[r]}|\ip{A-A'}{w_i}|.
    }
\end{equation}

\noindent \step{Fitting the selected tests}
We can now formulate the estimation problem as a convex
optimization problem involving only $r$ linear functionals.

For each basis vector obtained through a replacement, let
$s_i$ denote its stored test, so that $w_i=\E_{b_N}[Zs_i]$.
Since the selection procedure depends only on samples from
$b$, we may condition on its output and use a fresh batch of
\[
    n=\left\lceil\frac{2}{\eta^2}\log(100r)\right\rceil
\]
independent samples $X_1,\ldots,X_n$ from $P$ to estimate
\[
    y_i=\frac1n\sum_{\ell=1}^n s_i(X_\ell).
\]
By Hoeffding's inequality and a union bound, with probability
at least $0.98$, simultaneously for all selected tests,
\begin{equation}\label{eq:selected-expectations}
    |y_i-\E_P[s_i]|\le\eta.
\end{equation}
For any initial basis vector $w_i=\eta e_i$ that was never
replaced, set $y_i=0$.

Consider the convex objective
\[
    F(A)\triangleq\max_{i\in[r]}|\ip{A}{w_i}-y_i|,
    \qquad A\in\A.
\]
We first argue that the assumed good solution $A_*$ has small
objective value. Indeed, for every selected test, we have
\begin{align*}
    |\ip{A_*}{w_i}-y_i|
    &\le
    \underbrace{|\ip{A_*}{w_i}-\E_{p_{A_*}}[s_i]|}
        _{\le\eta}\\
    &\quad+
    \underbrace{|\E_{p_{A_*}}[s_i]-\E_P[s_i]|}
        _{\le2\eta}
    +
    \underbrace{|\E_P[s_i]-y_i|}
        _{\le\eta}\\
    &\le4\eta,
\end{align*}
where we used~\eqref{eq:uniform-test-vectors}, the assumption
$\TV(P,p_{A_*})\le\eta$, and~\eqref{eq:selected-expectations},
respectively. For an unreplaced basis vector, the residual is
at most $\eta$ since $\|A_*\|\le1$. Hence $F(A_*)\le4\eta$.

Let $\widehat A$ be an additive $\eta$-approximate minimizer
of $F$ over $\A$. Then
\[
    F(\widehat A)\le F(A_*)+\eta\le5\eta.
\]
Finally, applying~\eqref{eq:tv-selected-tests} and the triangle
inequality, we conclude that
\begin{align*}
    \TV(P,p_{\widehat A})
    &\le \TV(P,p_{A_*})+\TV(p_{A_*},p_{\widehat A})\\
    &\le 2\eta+r\max_{i\in[r]}
        |\ip{\widehat A-A_*}{w_i}|\\
    &\le 2\eta+r\bigl(F(\widehat A)+F(A_*)\bigr)\\
    &\le 2\eta+9r\eta
    \le12r\eta.
\end{align*}

\noindent \step{Optimization and running time}
We use the projected subgradient method, following
\cite[Section~4.3]{chenkalavasis2026psd}. A subgradient of $F$
at $A$ is given by
\[
    g(A)=\operatorname{sign}(\ip{A}{w_i}-y_i)w_i,
    \qquad
    i\in\arg\max_{j\in[r]}|\ip{A}{w_j}-y_j|.
\]
In particular, $\|g(A)\|\le R$. Importantly, each subgradient
can be computed directly from the stored vectors and empirical
expectations, without any additional access to the samples.

We run the method with step size $\alpha$, number of iterations
$T$, and feasible projection accuracy $\delta$ given by
\[
    \alpha=\frac{\eta}{2R^2},
    \qquad
    T=\left\lceil\frac{16R^2}{\eta^2}\right\rceil,
    \qquad
    \delta=\frac{\eta^2}{16R^2}.
\]
Since $\A$ has diameter at most two, each approximate projection
introduces an additive error of at most $4\delta$ in the
squared-distance potential. The standard projected subgradient
analysis therefore gives, for the averaged iterate $\widehat A$,
\[
    F(\widehat A)-\min_{A\in\A}F(A)
    \le
    \frac{4+T\alpha^2R^2+4T\delta}{2\alpha T}
    \le\eta.
\]

For the projection, we use the blockwise diagonalization and
joint simplex projection of
\cite[Remark~1.11]{chenkalavasis2026psd}. To obtain the required
accuracy, we apply Jacobi rotations until the off-diagonal
Frobenius norm is at most $\delta$. Each rotation zeroing a
largest off-diagonal entry removes an $\Omega(1/r)$ fraction
of the squared off-diagonal norm. By nonexpansiveness of the
projection, discarding the remaining off-diagonal entries
introduces an error of at most $\delta$. Thus, each iteration
requires $\poly(r)\log(2R/\eta)$ operations.

Finally, the test selection procedure performs
$O(r\log(2R/\eta))$ scans of the same $N$ auxiliary samples,
each costing $O(Nr^2+r^3)$ operations after computing the
features. The auxiliary samples can be generated in expected
$\poly(d,r)N$ operations by
\cite[Claim~B.2]{chenkalavasis2026psd}. We cap the total
sampling time at $100$ times its expected upper bound,
incurring an additional failure probability of at most $0.01$
by Markov's inequality.

Combining the above bounds, the total number of operations is
\[
    \poly(d,r)\eta^{-2}\log(2/\eta),
\]
and the total failure probability is at most
$0.02+0.02+0.01=0.05$.
\end{proof}

\bibliographystyle{alpha}
\bibliography{coarse}

\appendix

\section{Quantitative interpolation under Gaussian smoothing}
\label{app:interp}

This appendix proves the interpolation estimate behind Lemma~\ref{lem:transport}. Let us first explain why interpolation is the right tool. Pool the parameters of two scalar mixtures. To compare their mixing masses across a cut of this set, it suffices to find a polynomial whose expectation under each component equals its side of the cut, encoded as zero or one. Indeed, the expectation of such a polynomial under either mixture is exactly the mass on the side labeled one. Hence the two masses differ by at most the coefficient norm of the polynomial times the moment error. Its coefficient bound should depend only on the distance between opposite sides, since parameters on the same side can be arbitrarily close.

For a polynomial $f$ of degree $n$, define
\begin{equation}
    \Phi(x,t)\triangleq W_tf(x)\triangleq\sum_{j=0}^{\lfloor n/2\rfloor}\frac{(t/2)^j}{j!}f^{(2j)}(x)\,,\qquad\coefn{f}\triangleq\sum_{j=0}^n\abs{[x^j]f}\,.
\end{equation}
For $t\ge0$, $\Phi(x,t)=\E_{Y\sim\Normal(x,t)}f(Y)$, with $t$ denoting the variance. The finite sum also makes sense for negative $t$. Direct differentiation and the binomial identity give $\Phi_t=\Phi_{xx}/2$ and $W_tW_{t'}=W_{t+t'}$. In other words, $\Phi$ solves the heat equation, and an interpolation condition prescribes the value of $\Phi$ at the point of the space-time plane given by the mean and the variance of a component. A change of variance by $h$ has the spatial scale $\sqrt h$. We therefore use the parabolic distance
\begin{equation}
    \rho_*\bigl((x,t),(y,t')\bigr)\triangleq\max\bigl\{\abs{x-y},\sqrt{\abs{t-t'}}\bigr\}\,.
\end{equation}

\paragraph{The plan.}
Our main tool is a count of real roots. The heat flow can only destroy real roots as time increases (Lemma~\ref{lem:roots}). If a solution vanishes together with its spatial derivative at a node, then the node is a multiple root, and at least two real roots are lost there. Imposing many such conditions would therefore force more real roots at early times than the degree allows. This count already shows that the interpolation problem is uniquely solvable (Lemma~\ref{lem:system}). To obtain a quantitative bound (Lemma~\ref{lem:cut}), we run the same count on a grid of space-time rectangles, each of which contains only one label. The time boundaries of this grid are provided by Lemma~\ref{lem:time}.

We first count the real roots of this flow. The count determines how many interpolation conditions can be imposed.

\begin{lemma}[Loss of real roots]\label{lem:roots}
    For a nonconstant $f$, the number of distinct real roots of $\Phi(\cdot,t)$ is nonincreasing in $t$. At a root of multiplicity $m$, the local counts just before and just after the event differ by $2\lfloor m/2\rfloor$. The same rule applies in a fixed spatial interval as long as neither endpoint is a zero. There are only finitely many multiple-root times.
\end{lemma}

\begin{proof}
    The idea is that, after a parabolic rescaling around a multiple root, the flow looks like the flow of a monomial, which we can analyze explicitly.

    Suppose $a$ is a root of multiplicity $m$ at time $t_\circ$. Taylor expansion at $a$ and the identity $W_{t_\circ\pm h}=W_{\pm h}W_{t_\circ}$ give
    \begin{equation}
        h^{-m/2}\,\Phi(a+\sqrt h\,y,t_\circ\pm h)\longrightarrow\frac{\partial_x^m\Phi(a,t_\circ)}{m!}\,W_{\pm1}(y^m)\qquad(h\downarrow0)
    \end{equation}
    locally uniformly for complex $y$. The polynomial $W_{-1}(y^m)$ is the monic probabilists' Hermite polynomial. Its generating function $\exp(\theta y-\theta^2/2)$ gives orthogonality to every lower-degree polynomial under the standard Gaussian. Hence it has $m$ simple real roots. Otherwise the product of its real sign-change factors would have degree below $m$, and its product with the Hermite polynomial would have a fixed sign, contradicting orthogonality.

    Writing $\mathrm i^2=-1$, the forward polynomial is $\mathrm i^m(W_{-1}y^m)(y/\mathrm i)$. Its roots are the Hermite roots multiplied by $\mathrm i$, so it has precisely $m\bmod2$ real roots by the symmetry of the Hermite roots. By Hurwitz's theorem, small disjoint disks around the limiting roots account for all $m$ nearby roots. Conjugation keeps a simple real limiting root real: since $\Phi$ has real coefficients, its non-real roots come in conjugate pairs, so the single root in a small disk around a simple real limiting root must be real. Thus, just before time $t_\circ$ there are $m$ distinct real roots near $a$, and just after time $t_\circ$ there are $m\bmod2$. At the collision itself the count is one, between the counts on the two sides.

    For $n=\deg f$, the same scaling at large negative times shows that $h^{-n/2}\Phi(\sqrt h\,y,-h)$ converges as $h\to\infty$ to a nonzero multiple of $W_{-1}(y^n)$. Thus the discriminant in $x$ is a nonzero polynomial in $t$, so there are only finitely many multiple-root times. The leading spatial coefficient is constant, so roots cannot escape to infinity over a compact time interval. Between consecutive multiple-root times all real roots are simple, so they move continuously and stay real. Summing the local losses proves the lemma.
\end{proof}

The root count immediately shows that interpolation with zero derivatives is uniquely solvable.

\begin{lemma}[Nonsingularity of the interpolation system]\label{lem:system}
    Fix $s$ distinct nodes $(x_i,t_i)\in\R^2$ and designate one node of largest time as exceptional. Specifying $W_{t_i}f(x_i)$ at every node and $\partial_xW_{t_i}f(x_i)$ at every nonexceptional node uniquely determines a polynomial $f$ of degree at most $2s-2$.
\end{lemma}

\begin{proof}
    The system is square: it consists of $s+(s-1)=2s-1$ linear conditions on the $2s-1$ coefficients of $f$. Hence it suffices to show that the homogeneous system has only the zero solution. Consider a nonzero solution of the homogeneous system. It cannot be constant, since it vanishes at the nodes. Each node strictly before the latest time is a multiple root and costs at least two real roots by Lemma~\ref{lem:roots}. Just before the latest time, each node at that time contributes at least two nearby roots, except the designated node, which contributes at least one. This also handles ties for the latest time. At a sufficiently early time there would be at least $2s-1$ roots, exceeding the degree.
\end{proof}

To bound the coefficients of the interpolant, normalize its coefficient norm to one. For binary labels the two prescribed values become $0$ and $\alpha$, where $\alpha$ is the reciprocal of the original coefficient norm. Our goal is to show that $\alpha$ cannot be too small. If $\alpha$ is small, we can compare the root counts of $\Phi$ and $\Phi-\alpha$ on a suitable partition of space and time. Along a horizontal segment, the number of roots of $\Phi-c$ can change with $c$ only if a root reaches an endpoint of the segment or $\Phi-c$ acquires a multiple root, that is, if $c$ is a critical value of $\Phi$ at that time. We select the time boundaries of this partition using the following lemma, which provides times without small critical values.

\begin{lemma}[A time with no small critical value]\label{lem:time}
    Let $\coefn{f}=1$, $n=\deg f\ge2$, and let $I\subset[-2,2]$ be an interval of length $0<h\le1$. There is an interior time $t$ of $I$, outside any prescribed finite set, such that
    \begin{equation}
        \abs{x}\le2\,,\quad\Phi_x(x,t)=0\quad\Longrightarrow\quad\abs{\Phi(x,t)}>\eta\,,\qquad\eta\triangleq\Bigl(\frac{\sqrt h}{(Cn)^6}\Bigr)^n\,.
    \end{equation}
\end{lemma}

\begin{proof}
    A persistent small critical value would force all coefficients of $f$ to be small. Indeed, if a critical point with a small critical value persists over a time interval, then the heat equation lets us bound all spatial derivatives of $\Phi$ at this critical point, and these derivatives determine $f$. We argue by contradiction.

    \textbf{Following a critical point.} We first cut $I$ into subintervals on which the critical points can be followed smoothly. Write $F\triangleq\Phi_x$. Its leading coefficient in $x$ is constant. By Lemma~\ref{lem:roots} applied to $f'$, its discriminant is nonzero as a polynomial in time. Thus $F$ is square-free over $\C[x,t]$ and has no purely temporal factor. Cut $I$ at the $O(n^2)$ possible multiple-root times of $F$. On each remaining interval the real roots $x(t)$ of $F$ are smooth and ordered. We refine the intervals so that, on each branch, the truth of $\abs{x}\le2$ and $\abs{\Phi}\le\eta$ is fixed, and each of the functions
    \begin{equation}
        x(t)\,,\qquad f_j(t)\triangleq\partial_x^j\Phi(x(t),t)\quad(0\le j\le n)
    \end{equation}
    has monotone first derivative.

    To bound the number of cuts, set $\mathcal D\triangleq F_x\partial_t-F_t\partial_x$. For a polynomial $q$ evaluated on a branch, the first two time derivatives are
    \begin{equation}
        \frac{\mathcal Dq}{F_x}\,,\qquad\frac{F_x\,\mathcal D^2q-(\mathcal Dq)\,\mathcal DF_x}{F_x^3}\,.
    \end{equation}
    Use the second-derivative numerators for $q=x,\partial_x^j\Phi$ and the four polynomials $x\pm2$, $\Phi\pm\eta$. Each of these $O(n)$ tests has total degree $O(n)$. On the irreducible factors of $F$ dividing a test, that test vanishes identically. On the remaining factors, B\'ezout's theorem bounds its intersections by $O(n^2)$. A simple branch cannot switch factors. Cutting at the time coordinates of all intersections therefore takes only $O(n^3)$ cuts in total.

    Suppose now, for contradiction, that every interior time admitted a critical point with $\abs{x}\le2$ and $\abs{\Phi}\le\eta$. Then a longest open interval $J$ of the partition, of length $\ell_J\ge h/(C'n^3)$, would contain one branch satisfying $\abs{x(t)}\le2$, $\abs{f_0(t)}\le\eta$, and $f_1(t)=0$ throughout.

    \textbf{Oscillation of the branch.} We first show that this branch cannot move much. Put $t_0\triangleq\inf J$ and $\psi\triangleq F(\cdot,t_0)$. If $a$ is farther than $2n\sqrt{\ell_J}$ from the real parts of all roots of $\psi$, differentiating its product representation gives $\abs{\psi^{(j)}(a)/\psi(a)}\le(2\sqrt{\ell_J})^{-j}$. Since $F$ also solves the heat equation,
    \begin{equation}
        \Bigl|\frac{F(a,t)}{\psi(a)}-1\Bigr|\le\sum_{j\ge1}\frac{(\ell_J/2)^j}{j!}\,(2\sqrt{\ell_J})^{-2j}=\exp(1/8)-1<1\qquad(t\in J)\,.
    \end{equation}
    In particular $F(a,t)\ne0$ for such $a$ and all $t\in J$. Thus $x(J)$ lies in a union of at most $n-1$ intervals of radius $2n\sqrt{\ell_J}$. It is connected, so its oscillation is at most $4n^2\sqrt{\ell_J}$.

    \textbf{Bounds on the spatial derivatives.} Next we use the heat equation along the branch to bound all the quantities $f_j$. Let $\delta\triangleq\ell_J/(8(n+1))$ and let $J_j$ denote $J$ with length $j\delta$ trimmed from each end. For a function with monotone derivative, the two difference quotients at distance $\delta$ bound its absolute derivative by its oscillation divided by $\delta$ after one trim. Hence $\abs{x'}\le4n^2\sqrt{\ell_J}/\delta$ on $J_1$. Along the branch, the heat equation gives
    \begin{equation}
        f_{j+2}=2(f_j'-x'f_{j+1})\,.
    \end{equation}
    Set $\Lambda\triangleq1000(n+1)^3/\sqrt{\ell_J}$. Inductively $\abs{f_j}\le\eta\Lambda^j$ on $J_j$. The first two bounds hold directly. On $J_{j+1}$, the right-hand side in absolute value is at most
    \begin{equation}
        4\eta\Lambda^j/\delta+8n^2\sqrt{\ell_J}\,\eta\Lambda^{j+1}/\delta\le\eta\Lambda^{j+2}\,.
    \end{equation}
    In particular the bound holds on $J_{j+2}$. All the trimmed intervals contain the midpoint $t$ of $J$.

    \textbf{Recovering the initial polynomial.} Finally, the values $f_j(t)$ determine $f$. Write $x=x(t)$. Taylor expansion at $x$ followed by $W_{-t}$ gives
    \begin{equation}
        f(z)=\sum_{j=0}^nf_j(t)\,W_{-t}\frac{(z-x)^j}{j!}\,,\qquad\sum_{j=0}^n\Bigl\|W_{-t}\frac{(z-x)^j}{j!}\Bigr\|_{\rm coef}\le e^{1+\abs{x}+\abs{t}/2}\le e^4\,.
    \end{equation}
    This follows by summing absolute coefficients in $\exp(\theta(z-x)-t\theta^2/2)$. Hence $1\le e^4\eta\Lambda^n$. But $\Lambda\le C''n^{9/2}/\sqrt h$, a contradiction for large enough $C$ in $\eta$. The set of times satisfying the lemma is relatively open by compactness of $[-2,2]$, so any finite set of times can be avoided.
\end{proof}

We can now prove the quantitative interpolation bound. Note that the hypothesis on the means is one-sided: only the nodes labeled one must lie in a bounded window, while the nodes labeled zero may be arbitrarily far away.

\begin{lemma}[Interpolation across a cut]\label{lem:cut}
    Let $z_i=(x_i,t_i)$, $1\le i\le s$, be distinct points of $\R\times[-1,1]$ with labels $c_i\in\{0,1\}$. Suppose $\rho_*(z_i,z_j)\ge\Delta$ whenever $c_i\ne c_j$, where $0<\Delta\le1$. Assume $\abs{x_i}\le1$ for every $i$ with $c_i=1$. The other means may be arbitrarily large. There is a polynomial $f$ with
    \begin{equation}
        \deg f\le2s-2\,,\qquad W_{t_i}f(x_i)=c_i\,,\qquad\coefn{f}\le(Cs)^{16s}\Delta^{-(2s-2)}\,.
    \end{equation}
    In addition, one may require $\partial_xW_{t_i}f(x_i)=0$ at all nodes except one chosen among those of largest time.
\end{lemma}

\begin{proof}
    Take the interpolant of Lemma~\ref{lem:system}, with values $c_i$ and with zero derivatives at the nonexceptional nodes. Constant labels give a constant solution, which satisfies the bound. Otherwise divide by the coefficient norm and write $f$ for the normalized polynomial, $n$ for its actual degree, $\Phi=W_tf$, and $\alpha$ for the reciprocal of the original norm. Thus $1\le n\le2s-2$ and the new values are $0$ and $\alpha$. Choose
    \begin{equation}
        \rho\triangleq\frac\Delta{100(n+1)}\,,\qquad h\triangleq\frac{\rho^2}{100(n+1)^2}\,,\qquad\eta\triangleq\Bigl(\frac{\sqrt h}{(Cn)^6}\Bigr)^n\,.
    \end{equation}
    Suppose $\alpha\le\eta$. We will show that $\Phi$ then has at least $2s-1$ real roots at an early time, which is impossible. To this end we partition a region of space-time that contains all the nodes into cells. Each bounded cell will contain only one label, and on the horizontal edges of the cells the root count of $\Phi-c$ will not depend on $c\in[0,\eta]$.

    \textbf{Horizontal boundaries.} Cover $[-1,1]$ in time by consecutive bins of length $h$ starting at $-1$, with an extra bin at each end, inside $[-2,2]$. In each bin choose a time from Lemma~\ref{lem:time} avoiding all node times. For $n=1$ the critical-point condition is vacuous. Successive boundaries are at most $2h$ apart. We call the region between two successive horizontal boundaries a \emph{strip}.

    \textbf{Vertical boundaries.} Within a strip, write $t_0$ for its bottom time and $\psi\triangleq\Phi(\cdot,t_0)$. In consecutive spatial bins of length $\Delta/4$ covering $[-1,1]$, with one extra bin at each end, choose a cut $a$ at distance at least $\rho$ from the real parts of the roots of $\psi$. This is possible since $2n\rho<\Delta/4$. The cuts lie in $[-2,2]$, and consecutive cuts are at most $\Delta/2$ apart. Factoring $\psi$ over $\C$ gives
    \begin{equation}
        \abs{\psi(a)}\ge\coefn{\psi}\prod_{\psi(z)=0}\frac{\abs{a-z}}{1+\abs{z}}\ge\coefn{\psi}(\rho/4)^n\,.
    \end{equation}
    Here roots count with multiplicity. The first inequality holds because a polynomial with leading coefficient $c$ and roots $z$ has coefficient norm at most $\abs{c}\prod(1+\abs{z})$. The second inequality uses $\abs{a-z}\ge\rho$ and $1+\abs{z}\le3+\abs{a-z}$. Since $f=W_{-t_0}\psi$ and $\coefn{W_{-t_0}x^j}\le e\,j!$ for $j\le n$, we have $\coefn{\psi}\ge1/(e\,n!)$. The same factorization gives $\abs{\psi^{(j)}(a)/\psi(a)}\le(n/\rho)^j$, so throughout the strip
    \begin{equation}
        \Bigl|\frac{\Phi(a,t)}{\psi(a)}-1\Bigr|\le\exp\Bigl(\frac{n^2\abs{t-t_0}}{2\rho^2}\Bigr)-1<\frac12\,.
    \end{equation}
    Hence $\abs{\Phi(a,t)}\ge(\rho/4)^n/(2e\,n!)>\eta$ for large enough $C$.

    \textbf{Properties of the cells.} No node is on a boundary: the horizontal boundaries avoid all node times, and on the vertical boundaries $\abs{\Phi}>\eta\ge\alpha$, while $\Phi$ takes the values $0$ or $\alpha$ at the nodes. Each bounded rectangle contains only one label, since its width is below $\Delta$ and its height below $\Delta^2$, so that any two of its nodes are at $\rho_*$-distance below $\Delta$. Every node in an unbounded exterior cell has label zero, since the outermost cuts are chosen in the extra bins and every node with label one satisfies $\abs{x_i}\le1$.

    \textbf{Transfer of counts between levels.} On either horizontal edge of a bounded rectangle, the root count of $\Phi-c$ stays fixed as $c$ ranges over $[0,\eta]$. A root can neither become multiple nor reach an endpoint, by the horizontal and vertical boundary properties, respectively. In a rectangle with $m$ nodes and no exceptional node, choose $c$ equal to the common normalized value, or zero in an empty rectangle. Lemma~\ref{lem:roots} gives a loss of at least $2m$ roots for $\Phi-c$ from bottom to top, since each of the $m$ nodes is a multiple root. The same loss holds for $\Phi$, since the counts on both horizontal edges transfer from $\Phi-c$ to $\Phi$. In an exterior cell the argument applies directly at level zero, and roots cannot escape to infinity on a compact time strip.

    In the exceptional cell, the count just before the latest node time, together with the earlier losses in that cell, gives at least $2m-1$ roots at its bottom, as in Lemma~\ref{lem:system}. This bottom count transfers to $\Phi$ as well. The other cells of that strip contribute at least their losses to the bottom count. Across earlier strips the global counts telescope, even though the vertical cuts can differ. We obtain at least $2s-1$ roots at the first time, which is impossible for degree $n\le2s-2$. Hence $\alpha>\eta$, and the original norm is at most
    \begin{equation}
        \eta^{-1}\le\Bigl(\frac{(Cn)^8}\Delta\Bigr)^n\le(Cs)^{16s}\Delta^{-(2s-2)}\,.
    \end{equation}
\end{proof}

\section{Constants and parameters}
\label{app:const}

This appendix collects the parameters and checks the numerical margins used in the proofs.
For $B\ge C_*dk$ with $C_*$ large, we use $d,k\le B$ throughout, and the following inequalities.
\begin{itemize}[leftmargin=2em]
    \item $9dR^2\le\Hcap$ (Lemmas~\ref{lem:scalar} and~\ref{lem:quantiles}).
    \item $\abs{\Vg}B^{550p}(Ck)^{40k}(8\Hcap)^p\beta\le wB^{-250k}<w/(100J_0)$ (Lemma~\ref{lem:quantiles}).
    \item $2\varsigma(1+2\sqrt d+2\varsigma)<B^{-60}/2$ and $Ck^2dB^{-30}\le B^{-12}$ (Lemma~\ref{lem:order}).
    \item $7d^{3/2}\varsigma^{-2}B^{-550}\le B^{-417}$ and $B^{-417}+3B^{40}B^{-417}\le B^{-370}$ (Lemma~\ref{lem:lift}).
    \item $2+32d\norm{v}^2\le2+288d^2<B^{90}-1$ for $\norm{v}\le3\sqrt d$ (proof of Proposition~\ref{prop:crude}).
    \item $B^{60k}\zeta\le\beta/20$ under~\eqref{eq:batch} (Lemma~\ref{lem:uniform}).
    \item $CB^{25}B^{-370}\le\nu$ (Lemma~\ref{lem:local}).
    \item $3B^{12}\nu+g_0/4<g_0/3$ and $6\nu<g_0$ (Lemma~\ref{lem:width}).
    \item $7(B^{12}+1)\nu<g_0/4$ and $\vartheta=7\nu+kg_0\le B^{-115}$; then $b_0^{-1/2}\vartheta\le B^{-65}$ and $b_0^{-1}\vartheta\le B^{-15}$ (Lemma~\ref{lem:preserve}).
    \item $\sqrt{8d}\,(1+B^2)\le B^5$ and $\vartheta+B^2\sqrt{b_0+\vartheta}<s_0B^3$ (Lemma~\ref{lem:preserve}).
    \item $1/(2\sqrt d)-s_0B^3\ge1/(3\sqrt d)$ and $6d^{3/2}s_0B^3\le B^{-30}$ (Lemma~\ref{lem:depth}).
    \item $\log_2((2r_\star)^d/\upsilon)\le Cd\log(2B/w)$, so that $k\Dmax\le Ck^2d\log(2B/w)$ (proof of Theorem~\ref{thm:single}).
\end{itemize}

\paragraph{Parameters.}
The parameters of the algorithm are collected in Table~\ref{tab:params}. The parameters of Theorem~\ref{thm:single} depend on $w\in(0,1]$ and $B\ge C_*dk$; those of Theorem~\ref{thm:adaptive} depend on $\tau\in(0,1/k]$, $L\ge10^4k$ and $B_0\ge C_*dk$.

\begin{table}[h]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Value & Role\\
\midrule
$p$ & $4k-2$ & highest order of the moments\\
$R$ & $B^{10}$ & radius of the Gaussian window $\mathcal B$\\
$\Hcap$ & $B^{100}$ & clipping level of the statistic $\kappa$\\
$\beta$ & $wB^{-3000k}$ & moment accuracy (Proposition~\ref{prop:crude} uses $\beta/20$)\\
$\varsigma$ & $B^{-65}$ & finite-difference step\\
$J_0$ & $10kd^2$ & maximal size of a crude list\\
$\nu$ & $B^{-300}$ & accuracy of the list at one node\\
$\Nrep$ & $3+2\lceil\log_2(1/w)\rceil$ & runs of \textsc{CrudeList} per node\\
$g_0$ & $B^{-120}$ & consistency and clustering radius\\
$b_0$ & $B^{-100}$ & covariance threshold for output\\
$s_0$ & $B^{-40}$ & slab half-width $s_0B^3$\\
$r_\star$ & $B^3/w$ & latent radius\\
$\upsilon$ & $w^5B^{-40}$ & minimal latent volume of a charged body\\
$N$ & $\lceil B^{12}(1+\lceil\log_2(1/w)\rceil)/w\rceil$ & pilot size per node\\
$\Dmax$ & $1+k\bigl(1+\lceil\log_2((2r_\star)^d/\upsilon)\rceil\bigr)$ & maximal number of levels\\
\midrule
$J_\tau$ & $\lfloor\log_2(1/\tau)\rfloor$ & number of weight scales minus one\\
$w_j$ & $2^j\tau$ & weight threshold at scale $j$\\
$\xi_j$ & $2^{-j}/400$ & failure parameter at scale $j$\\
$B_j$ & power of two in $[B_02^{j/L},2B_02^{j/L})$ & precision at scale $j$\\
$n_j$ & $\lceil\tau^{-2}B_0^{7000k}2^{-j}\rceil$ & batch size at scale $j$\\
\bottomrule
\end{tabular}
\caption{Parameters of the algorithm.}\label{tab:params}
\end{table}

\end{document}